\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=26mm,top=24mm,bottom=25mm,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{lmodern,amssymb,microtype,booktabs,xcolor,fancyhdr,titlesec}
\definecolor{ink}{HTML}{153D60}
\definecolor{accent}{HTML}{086D72}
\usepackage[colorlinks,linkcolor=ink,citecolor=accent,urlcolor=accent,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Sharp logarithmic means and quantitative bounds for character sums},pdfauthor={Zikang Dong}}
\titleformat{\section}{\color{ink}\large\bfseries}{\thesection.}{.52em}{}
\titleformat{\subsection}{\color{ink}\normalsize\bfseries}{\thesubsection.}{.52em}{}
\newtheoremstyle{plainblue}{6pt}{6pt}{\itshape}{}{\bfseries\color{ink}}{.}{.5em}{}
\theoremstyle{plainblue}
\newtheorem{thm}{Theorem}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}{Lemma}[section]

\numberwithin{equation}{section}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\D}{\mathbb D}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\av}{\operatorname{av}}
\newcommand{\ee}{\mathrm e}
\newcommand{\ind}{\mathbf 1}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\eps}{\varepsilon}
\newcommand{\ph}{\varphi}

\newcommand{\cL}{\mathcal L}
\newcommand{\cA}{\mathcal A}
\newcommand{\cR}{\mathcal R}
\newcommand{\cP}{\mathcal P}
\newcommand{\cF}{\mathcal F}
\newcommand{\cH}{\mathcal H}

\DeclareMathOperator{\Gal}{Gal}
\makeatletter
\newcommand{\address}[2][]{\gdef\@address{#2}}
\newcommand{\email}[1]{\gdef\@email{#1}}
\newcommand{\printauthorblock}{%
  {\large\bfseries\@author\par}\vspace{4pt}%
  {\small\@address\par}\vspace{2pt}%
  {\small\href{mailto:\@email}{\texttt{\@email}}\par}}
\makeatother
\author{Zikang Dong}
\address[Zikang Dong]{School of Mathematical Sciences, Soochow University, Suzhou 215006, P. R. China}
\email{zikangdong@gmail.com}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\color{ink}\LARGE\bfseries Sharp logarithmic means and quantitative\\[3pt] bounds for character sums\par}
\vspace{12pt}
\printauthorblock
\end{center}
\begin{abstract}
For $1$-bounded multiplicative functions with prime values in a regular polygon, we determine the optimal exponent in a bound for logarithmic sums over smooth numbers. For characters of fixed order and parity we approximate ordered ratios in Goldmakher's conjecture by finite maxima at all lengths, counting each prime conductor once. We invert the estimates for levels approaching the limiting constant from above and determine the counts at every fixed displacement on the scale $1/\log_2 Q$ in the critical range. For every length tending to infinity we obtain a limiting law with a smooth density and an exponential error bound. A finite comparison of multiplicative means, combined with the Burgess bound, gives $|\sum_{n\le x}\chi(n)|\le\eps x$ for $x\ge q^{1/4-\delta}$ with $\delta$ of order $\eps/\log(\ee/\eps)$ for nonprincipal characters modulo sufficiently large primes.
\end{abstract}
{\small\tableofcontents}
\clearpage

\section{Main results}\label{intro}

Let $f$ be multiplicative with $|f|\le1$ and $f(1)=1$. Put $P^+(1)=1$ and let $P^+(n)$ be the largest prime factor of $n>1$. Write
\[
 H_f(x,y)=\sum_{\substack{n\le x\\P^+(n)\le y}}\frac{f(n)}n,\qquad
 H_f(x)=H_f(x,x),\qquad
 D_f(y)=\D(f,1;y)^2=\sum_{p\le y}\frac{1-\re f(p)}p.
\]
Thus $D_f$ already denotes a squared distance. Granville and Mangerel
\cite[Proposition~1.2]{GM} proved
\[
 |H_f(x)|\ll (1+D_f(x))\log x\,\ee^{-\lambda D_f(x)}+\log\log x
\]
and showed that the exponent $\lambda=0.822168\ldots$ is optimal. We remove both the factor $1+D_f(x)$ and the additive term, allow independent cutoffs, and determine how the exponent changes when the prime values are restricted to a regular polygon.

For an integer $g\ge 2$ let $K_g$ be the convex hull of the $g$th roots of unity $\mu_g$. Set $K_\infty=\{z:|z|\le1\}$. Let $\cF_g$ consist of the functions above with $f(p)\in K_g$ at every prime. Define
\[
 h_{g,r}(\theta)=\max_{z\in K_g}\re\{z(\ee^{-i\theta}-r)\},\qquad
 \av h=\frac{1}{2\pi}\int_0^{2\pi}h(\theta)\dd\theta.
\]
Let $\lambda_g\in(0,1]$ be the unique solution of
\begin{equation}\label{root}
 \lambda_g+\av h_{g,\lambda_g}=2.
\end{equation}
In particular $\lambda_\infty=\lambda$ and $\lambda_2=1$.

\begin{thm}\label{thlog}
For $f\in\cF_g$ and all $2\le y\le x$ we have
\begin{equation}\label{logbound}
 |H_f(x,y)|\ll (\log y)\exp\{-\lambda_g D_f(y)\}.
\end{equation}
The implied constant is absolute. For each $g$ the exponent is best possible even when $y=x$ and $f$ is completely multiplicative.
\end{thm}

For functions with real prime values the estimate has no additive term. For comparison, Klurman and Mangerel \cite[Corollary~2.7]{KM} obtain a bound with an additive $(\log x)^{2/\pi-1}$ for real-valued functions. Our hypothesis concerns only the values at primes and our bound is for the modulus. Their one-sided lower bound addresses a different question. Numerical solutions of \eqref{root} are
\[
\begin{array}{c|rrrrrrr}
g&2&3&4&5&6&8&\infty\\ \hline
\lambda_g&1&0.965462&0.907142&0.874606&0.858456&0.842829&0.822168 .
\end{array}
\]
For $3\le g<\infty$, $\lambda<\lambda_g<1$. In particular the shape of the admissible set of prime values matters even among nonreal functions.

Goldmakher's conjecture \cite[Conjecture~2.6 in the preprint]{Gold} allows both cutoffs $2\le y\le x$. Already for $y=x$, Mangerel \cite[Theorems~1.2 and~1.3]{M26} disproved it by showing the unboundedness of the ratio
\[
 \cR_f(x)=\frac{|H_f(x)|}{1+(\log x)\exp\{-D_f(x)\}}.
\]
We determine the growth rate of its upper envelope. In the next theorem $g=\infty$ denotes the disk, with no order restriction.

\begin{thm}\label{thsharp}
For each $3\le g\le\infty$ and all sufficiently large $x$,
\begin{equation}\label{ratio}
 \sup_{f\in\cF_g}\cR_f(x)\asymp_g(\log x)^{1-\lambda_g}.
\end{equation}
The lower bound holds with $D_f(x)=\log\log x+O_g(1)$ and $f$ completely multiplicative, with values on the unit circle. For finite $g$ the same order holds when the supremum is taken only over primitive characters of exact order $g$ and prime conductor $q>x$. For even $g$ either parity can be prescribed.

For each fixed $f\in\cF_g$, $\cR_f(x)=o((\log x)^{1-\lambda_g})$. There is a single completely multiplicative $f\in\cF_g$ for which
\[
 \limsup_{x\to\infty}\frac{\log(1+\cR_f(x))}{\log\log x}=1-\lambda_g.
\]
\end{thm}

Section~\ref{sec:sharp} proves Theorem~\ref{thsharp}. The construction in Section~\ref{sec:realize} is qualitative in the conductor. Sections~\ref{sec:smooth}--\ref{sec:primefreq} give a quantitative form. The distinction between a single function and a supremum over functions is also essential.

\subsection{Short sums and maximal sums}

For a primitive character $\chi$ modulo $q>1$, put
\[
 S_\chi(x)=\sum_{n\le x}\chi(n),\qquad
 M(\chi)=\max_{0\le x\le q}|S_\chi(x)|,\qquad R_\chi=M(\chi)/\sqrt q.
\]
For any completely multiplicative $f$ of modulus at most one let $F(s)=\sum f(n)n^{-s}$ for $\re s>1$. For $x\ge3$ define
\[
 \cA_f(x)=\max_{1/\log x\le \sigma\le 1}|F(1+\sigma)|,\quad
 \cH_f(x)=\max_{1\le v\le x}|H_f(v)|,\quad
 \delta_g=1-\frac{g}{\pi}\sin\frac{\pi}{g}\quad(2\le g<\infty).
\]
For a character, $F$ is its Dirichlet $L$-function. In particular $\cA_\chi$ only uses real arguments strictly to the right of $1$.

\begin{thm}\label{thshort}
For $2\le g<\infty$ and every completely multiplicative $f\in\cF_g$,
\begin{equation}\label{short}
 \frac1x\abs{\sum_{n\le x}f(n)}
 \ll\left(\frac{\cA_f(x)}{\log x}\right)^{\delta_g}
 \ll\left(\frac{\cH_f(x)}{\log x}\right)^{\delta_g}\qquad(x\ge3).
\end{equation}
The implied constants are absolute. The exponent $\delta_g$ is optimal for both bounds on the mean. Fix $g$ and a sign $\varsigma$, with $\varsigma=1$ if $g$ is odd. For every sufficiently large real $x$ there are infinitely many primes $q>x$ admitting a primitive character $\chi$ of order $g$ with $\chi(-1)=\varsigma$ and
\[
 \cA_\chi(x)+\cH_\chi(x)\ll_g1,\qquad
 |S_\chi(x)|\gg_g x(\log x)^{-\delta_g}.
\]
\end{thm}

\begin{thm}\label{thodd}
Let $\chi$ be primitive modulo $q>1$. Let $\psi$ be any primitive character of conductor $\ell>1$ with $(q,\ell)=1$, of either parity. Put
\[
 C_\chi=\frac1q\int_0^q S_\chi(u)\dd u .
\]
Then
\begin{equation}\label{twist}
 M(\chi\psi)\ge \max_{0\le u\le q}|S_\chi(u)-C_\chi|.
\end{equation}
If $\chi$ is odd of order $g$, for every $x\ge3$,
\begin{equation}\label{odd}
 \frac{|S_\chi(x)|}{x}\ll
 \left(\frac{\min\{M(\chi),M(\chi\psi)\}}{\sqrt q\log x}\right)^{\delta_g}.
\end{equation}
The constant is absolute. The estimate with $M(\chi)$ alone holds without any twist.
\end{thm}

For instance, suppose $M(\chi)\le\sqrt q\log q/a$ with $a\ge1$. For $x\ge q^\kappa$ the right side of \eqref{odd} is $O((\kappa a)^{-\delta_g})$. In the range $\log x>(\log q)/a^{1/6}$ of \cite[Theorem~1.1]{M20}, this gives the saving $a^{-5\delta_g/6}$ without a regularity assumption on $a$ as a function of $q$. More generally, for fixed $g$ we obtain cancellation whenever $a\log x/\log q\to\infty$. We do not claim optimality of $\delta_g$ in \eqref{odd}.

\begin{cor}\label{thnr}
Let $q\equiv3\pmod4$ be prime and $\chi=(\frac{\cdot}{q})$. Take $\psi$ as in Theorem~\ref{thodd} or $\psi=1$ of conductor $1$. Set $b_\ell=1$ for $\ell>1$ and $b_1=1/2$. Let $N$ be either the least quadratic nonresidue $n_q$ or the first prime $p\nmid\ell$ with $\chi(p)=-1$. Write
\[
 v=\sum_{j\in\{2,4,5,7,9\}}j^{-2},\qquad
 \zeta(1+s)=s^{-1}+\gamma-\gamma_1s+O(s^2).
\]
With an absolute constant $C$, we have uniformly
\begin{equation}\label{nr}
 \frac{\pi M(\chi\psi)}{\sqrt q}
 \ge b_\ell\left(2(\sqrt e-1)\log N
  -\frac{v-\gamma^2-2\gamma_1}{\sqrt e\,\log N}
  -\frac{C}{(\log N)^2}\right).
\end{equation}
\end{cor}

Section~\ref{sec:twists} proves Theorem~\ref{thodd} and Corollary~\ref{thnr}. For odd squarefree $\ell$ coprime to $q$, take $\psi=(\frac{\cdot}{\ell})$. The bounds in \cite[Corollary 2.1]{GM} assume $n_q\ge\exp((\log q)^\Delta)$ with $2/\pi<\Delta<1$ and $\ell\le(\log n_q/(\log q)^\Delta)^2$. Both restrictions disappear. The case $q\equiv3\pmod8$ has $n_q=2$, so the comparison of leading constants for growing $n_q$ concerns $q\equiv7\pmod8$. Bober and Goldmakher \cite[Theorem 3]{BG} had already obtained the same leading constant for odd auxiliary characters with an $O(\sqrt\ell)$ error after normalization. The improvement here is uniformity and the smaller error, as well as the allowance of even twists.

\begin{thm}\label{theven}
Let $\chi$ be primitive and even, $0<\kappa\le1$, $q^\kappa\le x\le q$, $x\ge3$. Write $L=\log q$. Uniformly for $0\le b\le1/2$,
\begin{equation}\label{even}
 \frac{|S_\chi(x)|}{x}\ll_\kappa R_\chi^{-2b} L^{2b^2}.
\end{equation}
If $\chi$ has order $g\ge2$, put $s=\pi/g$. Then
\begin{equation}\label{evenfinite}
 \frac{|S_\chi(x)|}{x}\ll_\kappa R_\chi^{-\rho_g},\qquad
 \rho_g=\frac{s-\sin s}{4(1-\cos(s/2))},\qquad
 \frac{\delta_g}2<\rho_g\le\rho_2<\tfrac12 .
\end{equation}
\end{thm}

Thus $R_\chi\ge L^\eta$, $0<\eta\le1$, implies $|S_\chi(x)|/x\ll_\kappa L^{-\eta^2/2}$ for even characters. If $|S_\chi(x)|\ge c x$ in the stated range, then an even character has $R_\chi\le \exp(C_{c,\kappa}\sqrt{\log\log q})$, or $R_\chi\ll_{c,\kappa,g}1$ at fixed order. This lowers the threshold for the parity conclusion in \cite[Corollary 1.2]{GM}. Section~\ref{sec:even} gives a first estimate for $L(1,\chi)$. Theorem~\ref{strongL} gives a sharper comparison that retains the full order of magnitude when $R_\chi\gg\log q$.

\subsection{Controlling the conductor and the length}

Let $\log_j$ denote the $j$th iterated natural logarithm. Put
\[
 Z=\log_2 Q,\qquad U_Q=\frac{\log_3 Q}{\log_4 Q},\qquad a_g=1-\lambda_g .
\]
In the next theorem $g\ge3$ is a fixed integer. Choose either admissible parity, necessarily even when $g$ is odd. For a prime $Q<q\le2Q$ let $\mathcal C_g(q)$ consist of the characters of exact order $g$ and this parity. A count of $Q^{1-o(1)}$ distinct primes need not be a positive proportion.

\begin{thm}\label{thlength}
The following assertions hold unconditionally.
\begin{itemize}
\item For each fixed $A>0$ and any prescribed $x=x(Q)\to\infty$ with $x\le(\log Q)^A$, at least $Q^{1-o(1)}$ primes $q$ admit $\chi\in\mathcal C_g(q)$ such that
\[
 \cR_\chi(x)\gg_{g,A}(\log x)^{a_g},\qquad
 D_\chi(x)=\log\log x+O_{g,A}(1).
\]
\item Let $c>0$ be fixed and $\log x\sim c ZU_Q$. For each $\eta>0$ put $b=(a_g-c)_+$. Then, counting primes in $(Q,2Q]$,
\begin{align}
 \#\{q:\exists\chi\in\mathcal C_g(q),\ \cR_\chi(x)\ge Z^{b-\eta}\}
      &\ge Q^{1-o(1)},\label{lowcount}\\
 \#\{q:\exists\chi\in\mathcal C_g(q),\ \cR_\chi(x)> Z^{b+\eta}\}
      &\ll_{g,c,\eta} Q^{1-\nu}\label{upcount}
\end{align}
for some $\nu=\nu(g,c,\eta)>0$.
\item If $c>a_g$, outside $O_{g,c}(Q^{1-\nu})$ primes for some $\nu>0$, uniformly for $\chi\in\mathcal C_g(q)$ and $\log x\ge c ZU_Q$,
\[
 H_\chi(x)=L(1,\chi)+o\big(1+(\log x)\ee^{-D_\chi(x)}\big),
 \qquad \cR_\chi(x)\ll_{g,c}1 .
\]
\end{itemize}
\end{thm}

The first assertion also holds at $x=(\log q)^A$, since replacing $Q$ by $q$ changes the sum and distance by $O_A(1/\log Q+1/x)$. Equations \eqref{lowcount} and \eqref{upcount} identify a transition for families of size $Q^{1-o(1)}$. The worst individual conductor may behave differently. Theorem~\ref{stats} below gives a finer estimate at specified ranks, including the exact critical length $\log x=a_g ZU_Q$. Corollary~\ref{freqratio} inverts it to count primes at prescribed levels.

\subsection{Polynomial lengths}

\begin{thm}\label{thburg}
For any fixed $\kappa,B>0$, apart from $O_{\kappa,B}((\log Q)^{C_{\kappa,B}})$ primitive characters of conductor $Q<q\le2Q$, one has, uniformly for $x\ge q^\kappa$,
\[
 H_\chi(x)=L(1,\chi)+O_{\kappa,B}((\log Q)^{-B}),\qquad
 \cR_\chi(x)\ll_{\kappa,B}1 .
\]
Write $\kappa_0=\min(\kappa,1)$. One may take
\[
 C_{\kappa,B}=k^2+2kB+1
 \quad\text{for any fixed integer } k\ge2 \text{ with } k\kappa_0>2/3.
\]
For cube-free conductors it suffices that $k\kappa_0>1/2$. The implied constants may also depend on $k$. The exceptional set is independent of $x$ and there is no restriction on the order. It may be taken empty for $\kappa>1/3$, or for $\kappa>1/4$ in the cube-free case.

\smallskip
Let $\chi$ be any nonprincipal character modulo a sufficiently large prime $q$. Write $L=\log q$, $w=\log L$ and, for $h\ge h_0=\sqrt{2L(w-\log w)}$, put
\[
 T=1+\max\{0,\log(L/h)\}.
\]
Uniformly for $x\ge\max\{3,q^{1/4}\exp(-h/2)\}$, we have
\begin{equation}\label{edge}
 \frac{|S_\chi(x)|}{x}\ll\frac{hT}{L},\qquad
 |H_\chi(x)-L(1,\chi)|\ll\frac{h^2T}{L}.
\end{equation}
\end{thm}

For example, at $\kappa=1/4$ one can take $k=3$ and hence $C_{\kappa,B}=10+6B$. The second part of Theorem~\ref{thburg} follows from a comparison valid for every $1$-bounded multiplicative function $f$. Put $A(v)=\ee^{-v}\sum_{n\le\ee^v} f(n)$ and $\log^+ t=\max(0,\log t)$. For $X$ sufficiently large and $h\ge\log^2(2X)$, set $T=1+\log^+(X/h)$. Lemma~\ref{finiteshift} gives, with an absolute $C$,
\begin{equation}\label{finitecomparison}
 |A(X)|\ll T\left(\frac hX+\max_{1\le j\le\lceil CT^3\rceil}|A(X+jh)|\right).
\end{equation}
The maximum in \eqref{finitecomparison} runs over integers. Taking $h=h_0$ in \eqref{edge} gives
\[
 \frac{|S_\chi(x)|}x\ll\frac{w^{3/2}}{\sqrt L},\qquad
 |H_\chi(x)-L(1,\chi)|+\cR_\chi(x)\ll w^2
 \quad\left(x\ge q^{1/4}\ee^{-h_0/2}\right).
\]
Here \eqref{lineupper} controls the contribution of $L(1,\chi)$ to the ratio. The bound for the logarithmic tail can grow with $q$.

For fixed $0<\eps\le1/2$, \eqref{edge} also gives, for all primes $q$ sufficiently large in terms of $\eps$,
\[
 |S_\chi(x)|\le\eps x\quad(x\ge q^{1/4-\delta}),\qquad
 \delta=\frac{c_*\eps}{\log(\ee/\eps)}
\]
with an absolute $c_*>0$. Indeed, take $h=2\delta L$. For $c_*$ small enough,
$2\delta\log(\ee/(2\delta))\ll c_*(1+|\log c_*|)\eps$, so the implied constant in \eqref{edge} can be absorbed. Here $\delta$ depends on the prescribed tolerance $\eps$. This estimate concerns initial sums and does not yield $o(x)$ for a fixed $\delta>0$.

For initial sums, Hildebrand \cite{Hil} obtained a bound of this form with $\delta=\exp\{-C(1+\eps^{-2})\}$. For real characters Bordignon \cite[Theorem~3]{Bor} states a bound with $\delta\asymp\eps^2$. To compare the bounds as $h/L\to0$, take $q^{1/4}\ee^{-h/2}\le x<x_0=q^{1/4}\ee^{h_0/2}$. Applying the one-step Lipschitz estimate of Granville, Harper and Soundararajan \cite[Theorem~1.5]{GHS} at $x\ee^h$ and $x$, and using \eqref{above} at $x\ee^h\ge x_0$, gives
\[
 \frac{|S_\chi(x)|}x\ll (h/L)^{1-2/\pi}\log(\ee L/h)+h_0/L.
\]
Here $2h\le\log x$ ensures $\ee^h\le(x\ee^h)^{1/3}$ for large $q$, $\log(x\ee^h)\asymp L$, $w^2=o(h)$ and the phase in the comparison has modulus one. In this range \eqref{edge} gives the bound $(h/L)\log(\ee L/h)$. In Section~\ref{sec:frequency} we adapt the simultaneous oscillation argument of Soundararajan \cite[Theorem~2.1]{Sound}. We separate the Euler factors at small primes before covering the large values of the remaining product. A mean square estimate for the small prime factors saves a factor $T$. The gain over the one-step comparison uses the simultaneous control of several forward shifts in \eqref{finitecomparison}.

With Li's estimate \cite[Theorem~1.1]{Li} as an additional input, one may use $k\kappa_0>1/2$ for all conductors in Theorem~\ref{thburg} and dispense with exceptions for $\kappa>1/4$. The same input gives \eqref{edge} for every nonprincipal character modulo $q$ when $h\ge C\sqrt{Lw}$ for a sufficiently large absolute $C$. We give the deductions separately in Section~\ref{sec:li}.

\subsection{Simultaneous large sums}

For the next two statements put $L=\log q$ and write
\[
 D_t(Y)=\sum_{p\le\exp Y}\frac{1-\re(\chi(p)p^{-it})}{p}.
\]
These comparisons relate the value at $1$ to a large maximal sum when an initial sum is also large.

\begin{cor}\label{three}
Let $\chi$ be primitive modulo $q$. Fix $c,\kappa>0$. Suppose $q^\kappa\le x\le q$ and $|S_\chi(x)|\ge cx$. There exists $C=C(c,\kappa)>0$ such that, for large $q$,
\[
 R_\chi>\exp(C\sqrt{\log L})\quad\Longrightarrow\quad
 \chi(-1)=-1,\qquad
 |L(1,\chi)|\gg_{c,\kappa} R_\chi\exp(-C\sqrt{\log L}).
\]
In particular if $R_\chi\ge L^\eta$ for any fixed $\eta>0$, then $\chi$ is odd and $|L(1,\chi)|\ge L^{\eta-o(1)}$.
\end{cor}

\begin{thm}\label{strongL}
Fix $c,\kappa>0$. Let $\chi$ be primitive modulo $q$ with $|S_\chi(x)|\ge cx$ for some $q^\kappa\le x\le q$ and $R_\chi>\exp(C_{c,\kappa}\sqrt{\log L})$ with a sufficiently large constant. Then $\chi$ is odd and
\begin{equation}\label{strongresult}
 R_\chi\asymp_{c,\kappa} \max_{1/L\le\sigma\le1}|L(1+\sigma,\chi)|,\qquad
 |L(1,\chi)|\gg_{c,\kappa}R_\chi
 \exp\!\left(-d\sqrt{\log(e+L/R_\chi)}\right),
\end{equation}
where $t$ is any minimizer of $D_t(L)$ on $[-1,1]$ and $d=\sqrt{D_t(L)}\ll_{c,\kappa}1$.
\end{thm}

The proofs are in Sections~\ref{sec:even} and~\ref{sec:refinement}. At $R_\chi=L/A$ the logarithm in \eqref{strongresult} is $\log(e+A)$, including when $A$ tends to infinity arbitrarily slowly.

\smallskip\noindent\emph{Comparison with zero estimates.}
The proofs of Theorems~\ref{theven}, \ref{thburg} and~\ref{strongL} and Corollary~\ref{three} do not require a fixed zero-free half-plane extending into the critical strip for Dirichlet $L$-functions. Under GRH for Dirichlet $L$-functions (see also \cite{Verify}), Granville and Soundararajan \cite[Theorem~2]{GS} give
\[
 |S_\chi(z)|\ll\Psi(z,y),\qquad
 1\le z\le q,\quad y=(\log q)^2(\log_2 q)^{20}
\]
for every nonprincipal $\chi\bmod q$, where $\Psi(z,y)$ counts $y$-smooth integers up to $z$. For fixed $0<\eps<1/2$ take $\alpha=1/2+\eps/2$. Rankin's inequality gives
\[
 \Psi(z,y)\le z^\alpha\prod_{p\le y}(1-p^{-\alpha})^{-1}
 \le z^\alpha\exp\{O_\eps(y^{1-\alpha})\}=z^\alpha q^{o(1)}.
\]
For $z>q$ one can use $\Psi(q,y)$ by periodicity. Hence, with this input, for fixed $\kappa>0$ and all $x\ge q^\kappa$ one has
\[
 |S_\chi(x)|\ll_{\kappa,\eps}x^{1/2+\eps},\qquad
 |H_\chi(x)-L(1,\chi)|\ll_{\kappa,\eps}x^{-1/2+\eps}
\]
by partial summation. With this input there are no exceptions in the first part of Theorem~\ref{thburg}. The same estimates are stronger than \eqref{edge} in its range of cancellation, where $h=o(L)$. They also exclude $|S_\chi(x)|\ge cx$ in Corollary~\ref{three} and Theorem~\ref{strongL} for fixed $c,\kappa$ and sufficiently large $q$. The comparison arguments below are independent of this input. The critical lengths considered next are much shorter than any fixed power of $q$.

\subsection{Ranks and the critical length}

Fix $g\ge3$ and an admissible parity as in Theorem~\ref{thlength}. For the primes $Q<q\le2Q$ define
\[
 B_q(x)=\max_{\chi\in\mathcal C_g(q)}\cR_\chi(x),\qquad
 B_{(1)}(x)\ge B_{(2)}(x)\ge\cdots
\]
by decreasing rearrangement, with empty maxima set to zero. Each prime contributes one value. Set
\[
 \mathfrak m_g=\frac{g}{\pi}\sin\frac{\pi}{g}=1-\delta_g,
 \qquad \eta_g=1+\log\mathfrak m_g.
\]
The number $\mathfrak m_g$ is the mean of the support function of $K_g$. It also occurs as the first Fourier coefficient of the nearest vertex to $\ee^{i\theta}$. These two descriptions give the same constant in the upper and lower bounds.

Define $I(b)=\int_0^b(\ee^v-1)\dd v/v$. For $u>\mathfrak m_g$ define $b_g(u)>0$ and $\Phi_g(u)$ by
\begin{equation}\label{shape}
 \mathfrak m_g\frac{\ee^{b_g(u)}-1}{b_g(u)}=u,\qquad
 \Phi_g(u)=u b_g(u)-\mathfrak m_g I(b_g(u)).
\end{equation}
Since $I'(b)=\int_0^1\ee^{bs}\dd s$ increases strictly from $1$ to infinity for $b\ge0$, the solution is unique.
The saddle point maximizes $ub-\mathfrak m_g I(b)$, so $\Phi_g'(u)=b_g(u)$. As $u\to\infty$,
\[
 \frac{\Phi_g(u)}u
 =\log u+\log_2 u-\eta_g
    +\frac{\log_2u-\eta_g}{\log u}
    +O_g\left(\frac{(\log_2u)^2}{(\log u)^2}\right).
\]
We use the unexpanded function $\Phi_g$ to retain the smaller terms at the critical length.

The limiting value beyond the transition depends on the prescribed sign $\varsigma=\chi(-1)$. Put $\zeta_j=\ee^{2\pi i/j}$ and define
\[
 K=\mathbb Q(\zeta_g),\qquad E_g=K(\zeta_{2g},p^{1/g}:p\mid 2g),
\]
\[
 \Sigma_\varsigma=\{\sigma\in\Gal(E_g/K):\sigma(\zeta_{2g})=\varsigma\zeta_{2g}\}.
\]
For $p\mid 2g$ write $z_p(\sigma)=\sigma(p^{1/g})/p^{1/g}$. With $\gamma$ denoting Euler's constant, let
\[
 d_p(z)=\frac{(1-1/p)\exp((1-\re z)/p)}{|1-z/p|},\qquad
 C_{g,\varsigma}=\ee^\gamma\max_{\sigma\in\Sigma_\varsigma}
                     \prod_{p\mid 2g} d_p(z_p(\sigma)).
\]
The maximum is over a single automorphism for all primes dividing $2g$. Lemma~\ref{prescribe} explains this compatibility condition.

For $u>\mathfrak m_g$ put
\[
 A_g(R,u)=a_g\log R-\Phi_g(u),\qquad
 \mathcal T_g(R,u)=\frac{b_g(u)^{\mathfrak m_g-1-a_g}}{\sqrt u}\,
                       \exp\{A_g(R,u)\}.
\]
Write $X=\log x$. For $2g\le\ee^Y\le x$ call a choice of values $f(p)\in\mu_g$ at $p\le\ee^Y$ admissible if $f(p)=z_p(\sigma_0)$ for all $p\mid 2g$ for a single $\sigma_0\in\Sigma_\varsigma$. Extend the values completely multiplicatively. Put
\[
 P_f(Y)=Y\ee^{-D_f(\ee^Y)},\qquad
 \mathcal B_g(Y,x)=\max_{f\ \mathrm{admissible}}
               \frac{|H_f(x,\ee^Y)|}{1+P_f(Y)} .
\]
The parity is fixed in this notation. We use two ranks
\[
 s_R=\frac{\ee^R}{R},\qquad
 J(R)=\left\lceil\frac Q{\log Q}\ee^{-s_R}\right\rceil,\qquad
 N(R)=\left\lceil Q\ee^{-s_R}\right\rceil.
\]

\begin{thm}\label{stats}
Let $R\to\infty$, $R\le Z$ and $x\ge2g$. Put $\widehat R=\min(X,R)$. Take $j=J(R)$ or, if $\theta_0 Z\le R\le Z$ for a fixed $\theta_0>0$, any integer $J(R)\le j\le N(R)$. Uniformly in these ranges,
\begin{equation}\label{finiteextreme}
 B_{(j)}(x)=\mathcal B_g(\widehat R,x)+O_g(R^{-1/2}\log R).
\end{equation}
The equality is exact for $X\le R-3\log R$. For fixed $\eps>0$ and $X\ge(1+\eps)R$, the error is $O_{g,\eps}(R^{-\lambda_g}\log R)$.

Put $u=X/R$. For fixed $A>0$ there are $c_1,c_2>0$ depending only on $g,A$ such that, uniformly as $u\to\infty$ with $u\log u\le A\log R$,
\begin{equation}\label{orderineq}
 \begin{aligned}
  B_{(j)}(x)&\ge\max\{C_{g,\varsigma}-o(1),\,c_1\mathcal T_g(R,u)\},\\
  B_{(j)}(x)&\le C_{g,\varsigma}+O_g(R^{-8})+c_2\mathcal T_g(R,u).
 \end{aligned}
\end{equation}
In particular $B_{(j)}(x)\asymp_{g,A}1+\mathcal T_g(R,u)$ and
\[
 \log B_{(j)}(x)
 =\max\left\{0,A_g(R,u)-\tfrac12\log u+
       (\mathfrak m_g-1-a_g)\log b_g(u)\right\}+O_{g,A}(1).
\]
If $\mathcal T_g(R,u)\to0$, then $B_{(j)}(x)=C_{g,\varsigma}+o(1)$.
\end{thm}

The factor $u^{-1/2}$ comes from the width of the interval of frequencies on which the shifted Euler product can be large. In the lower bound we recover the same factor by summing neighbouring Fourier coefficients with positive weights.

For even characters $C_{g,+1}=\ee^\gamma$. For odd characters the order $g$ is even. Put $v=v_2(g)$. Then
\[
 \mathcal S_g=
 \begin{cases}
  \{p:p\mid g,\ p\equiv3\bmod4\},&v=1,\\
  \{2\},&v=2,\\
  \varnothing,&v\ge3,
 \end{cases}
 \qquad
 C_{g,-1}=\ee^\gamma\prod_{p\in\mathcal S_g}
      \max_{\substack{1\le j<g\\j\ {\rm odd}}}d_p(\zeta_g^j).
\]
We prove this formula in Section~\ref{sec:localconstants}. For instance,
$C_{4,-1}=\ee^{\gamma+1/2}/\sqrt5$, whereas $C_{8,-1}=\ee^\gamma$.

Put $D=\log_4 Q$ and $\kappa_g=\eta_g-\log a_g$. At $R=Z$ and the exact length $\log x=a_g ZU_Q$, Theorem~\ref{stats} gives
\begin{equation}\label{crit}
 \log B_{(\lceil Q^{1-1/Z}\rceil)}(x)
 =a_g U_Q\left\{\kappa_g\left(1+\frac1D\right)
                 +\frac{(1+\kappa_g)^2}{2D^2}\right\}
    +O_g\left(\frac{U_Q}{D^3}\right).
\end{equation}
Since $\mathfrak m_g\ge3\sqrt3/(2\pi)$, we have $\eta_g>0$ and hence $\kappa_g>0$. A relative $o(1)$ change in $\log x$ alone need not preserve the leading term in \eqref{crit}.

Lamzouri and Nath \cite{LN} studied the distribution of $M(\chi)/\sqrt q$ for cubic characters. For fixed odd $g\ge3$, Dong and Wang \cite[Theorem~3]{DW} rank the same quantity over the $N_g(Q)$ primitive characters of order $g$ with $Q<q\le2Q$. They approximate these ordered values by finite maxima of Euler products for $\lfloor Q^{1-1/Z}\rfloor\le j=o(N_g(Q))$. The maximum in \eqref{finiteextreme} concerns a truncated harmonic sum divided by a variable factor. Here we prescribe $x$, divide by a quantity depending on the small prime values of $\chi$, and count each prime conductor once. Both even and odd orders occur. For Kummer characters and random models for fixed-order $L$-values at prime conductors see also Dong \cite[Sections~3 and 8]{DT}. In our distribution problem the powers of one character are sampled jointly before taking a maximum. At the limiting level we must also retain the complex tail of the truncated sum.

\subsection{Counting primes at a prescribed level}

For $V>0$ define
\[
 \mathcal N_V=\#\{Q<q\le2Q:q\text{ prime},\ B_q(x)\ge V\}.
\]
We first invert \eqref{orderineq} for levels above $C=C_{g,\varsigma}$.

\begin{cor}\label{freqratio}
Let $0\le b<a_g$, $d=a_g-b$ and $0<c\le d$ be fixed. Take $X=c ZU_Q$. Suppose $V=V(Q)>C$ satisfies
\[
 \log V=b\log Z+o(U_Q),\qquad
 \ell=\log^+\frac{1}{V-C},\qquad L_V=1+\ell=o(\log Z).
\]
Put $r=\lambda_g$, $\theta=c/d$ and $\tau=\log d-\eta_g$. There is a unique root $\widetilde R\sim\theta Z$ of
\[
 \log\mathcal T_g(\widetilde R,X/\widetilde R)=\log V-r\ell.
\]
Then
\begin{equation}\label{refinedinverse}
 \log\log(Q/\mathcal N_V)=\widetilde R+O_{g,b,c}(Z/\log Z).
\end{equation}
For comparison, let $R_0\sim\theta Z$ be the unique root of
\[
 a_g\log R_0-\Phi_g(X/R_0)=\log V .
\]
With $u_0=X/R_0$ and $b_0=b_g(u_0)$, we have
\begin{equation}\label{sharpinverse}
 \frac{\log\log(Q/\mathcal N_V)}{R_0}
 =1+\frac{\tfrac12\log u_0+(1+a_g-\mathfrak m_g)\log b_0}
             {a_g+u_0 b_0}
       +O_{g,b,c}\left(\frac{L_V}{\log Z}\right).
\end{equation}
If $L_V=o(U_Q)$, set $\xi=(\log V-b\log Z-r\ell)/(dU_Q)$. Then
\begin{equation}\label{countcomp}
 \begin{aligned}
 D\left(\frac{\log\log(Q/\mathcal N_V)}{\theta Z}-1\right)
 &=\tau+\xi-\frac{\xi(1-\tau-\xi)}D\\
 &\quad+\frac{\xi^2(\tau+\xi-3/2)-1/2}{D^2}
     +O_{g,b,c}(D^{-3}).
 \end{aligned}
\end{equation}
\end{cor}

Thus for $L_V=o(U_Q)$ the left side of \eqref{countcomp} tends to $\log d-\eta_g$, including at $b=0$ and at $c=d$. If $L_V=o(U_Q/D^3)$, the term $-r\ell$ in the definition of $\xi$ may be omitted at the precision of \eqref{countcomp}.
For fixed $V>C_{g,\varsigma}$ and $b=0$, one has $\xi=O_{g,V}(1/U_Q)$, so the right side reduces to
$\log a_g-\eta_g-1/(2D^2)+O_{g,c}(D^{-3})$ for all sufficiently large $Q$.
Formula \eqref{refinedinverse} determines $\mathcal N_V$ on a double logarithmic scale. In particular $\mathcal N_V=Q\exp\{-(\log Q)^{\theta+o(1)}\}$.

At equality the term $1$ in the denominator of $\cR_\chi(x)$ affects the count. We first describe its effect throughout the window $V=C+t/Z$, then give the joint law of the characters at one prime.

Choose $\sigma_0$ uniformly in $\Sigma_\varsigma$ and put $U_p=z_p(\sigma_0)$ for $p\mid 2g$. For the other primes take independent uniform $U_p\in\mu_g$, independent of $\sigma_0$. Write $B_1=\lim_{y\to\infty}(\sum_{p\le y}1/p-\log\log y)$. For $j\in(\Z/g\Z)^\times$ set
\begin{equation}\label{randomlevel}
 P_j=\exp\left(-B_1+\sum_p\frac{\re(U_p^j)}p\right),\qquad
 Y_j=\ee^\gamma\frac{P_j}{1+P_j}\prod_p d_p(U_p^j),\qquad
 Y_*=\max_{j\in(\Z/g\Z)^\times}Y_j .
\end{equation}
The series converge almost surely, and the products converge absolutely. The same variables $U_p$ are used for every $j$. Let $\mathcal Q$ consist of primes $Q<q\le2Q$ with $\mathcal C_g(q)\ne\varnothing$.

Let $\Sigma^*$ be the set of maximizers defining $C$ in $\Sigma_\varsigma$. Write
\[
 D_*=\min_{\sigma\in\Sigma^*}\sum_{p\mid 2g}\frac{1-\re z_p(\sigma)}p,
 \qquad K_*=C\ee^{D_*},\qquad
 \omega_g=\cos(\pi/g)\ee^{-(\pi-\pi/g)\tan(\pi/g)} .
\]
For $u=X/Y>1$ take $\lambda=\lambda_+(u)>0$ such that $I'(\lambda)=u$ and set
\[
 \Phi_+(u)=u\lambda-I(\lambda),\qquad
 \mathcal A_+(Y)=\frac{\ee^\gamma Y\exp(-\Phi_+(u))}{\lambda\sqrt{2\pi u}}.
\]

\begin{thm}\label{plateaucount}
Let $X=c ZU_Q$ with $c>0$ fixed. If $R\asymp Z$, $R\le Z$ and $\mathcal A_+(R)=O(1)$, then uniformly for $J(R)\le j\le N(R)$,
\begin{equation}\label{transitionfine}
 R\big(B_{(j)}(x)-C\big)
   = C\ee^{-\gamma}\omega_g\mathcal A_+(R)-K_*+o(1).
\end{equation}
The remainder is $o(1/D)$ if $\mathcal A_+(R)\asymp 1/D$.

Suppose $0<c\le1$ and put $V=C+t/Z$ for fixed real $t$. If $t\ge-K_*/c$, let $R_*=cZ(1+(-1+o(1))/D)$ be the unique solution in this range of
\begin{equation}\label{rootlevel}
 \mathcal A_+(R_*)=
 \begin{cases}
 \displaystyle\frac{\ee^\gamma}{\omega_g}
             \left(\ee^{D_*}+\frac{ct}{C}\right),&t>-K_*/c,\\[5pt]
 \displaystyle\frac{\ee^{\gamma+D_*}}{\omega_g D},&t=-K_*/c .
 \end{cases}
\end{equation}
Then
\begin{equation}\label{levelposition}
 \log\log(Q/\mathcal N_V)=R_*+o_{g,c,t}(Z/\log Z).
\end{equation}
In both cases,
\begin{equation}\label{equalcount}
 D\left(\frac{\log\log(Q/\mathcal N_V)}{c Z}-1\right)
 =-1-\frac{1}{2D^2}+O_{g,c,t}(D^{-3}).
\end{equation}
If $t<-K_*/c$, set $\alpha=-K_*/t<c$. For $0<\eta<\min(1,c/\alpha-1)$,
\begin{equation}\label{subcriticalcount}
 \log\log(Q/\mathcal N_V)=\alpha Z+O_{g,c,t,\eta}(Z^{1-\eta}).
\end{equation}
For $c/\alpha>2$ the error in \eqref{subcriticalcount} is $O_{g,c,t}(\log Z)$.

The distribution statements below hold for every $x=x(Q)\to\infty$, without the assumption $X=cZU_Q$. The law of $Y_*$ has support $[0,C]$ and a density in $C_c^\infty(\mathbb R)$. The density of $\log Y_*$ is a Schwartz function. Put $H=\min(\sqrt X,Z/\log Z)$. For some $c_g>0$,
\begin{equation}\label{quantlaw}
 \sup_{V>0}\left|\frac{\mathcal N_V}{|\mathcal Q|}
                   -\mathbb P(Y_*\ge V)\right|\ll_g\exp(-c_g H).
\end{equation}
Thus for any such $x$ and any fixed $0<V<C$ we have
\begin{equation}\label{positivecount}
 \mathcal N_V\sim
 \frac{\mathbb P(Y_*\ge V)}{\ph(2g)}\,\frac Q{\log Q},
  \qquad 0<\mathbb P(Y_*\ge V)<1.
\end{equation}
\end{thm}

The error in \eqref{quantlaw} is additive. The finer estimates for rare levels come from \eqref{refinedinverse}, \eqref{levelposition} and \eqref{subcriticalcount}. For $0<c\le a_g$ and fixed $V>0$, the limit of $\log\log(Q/\mathcal N_V)/Z$ is thus $c/a_g$ above $C_{g,\varsigma}$, $c$ at equality and $0$ below it. The difference between the first two cases arises because the absolute mass of a smooth tail determines whether the ratio can reach the limiting constant.

Sections~\ref{sec:smooth}--\ref{sec:primefreq} supply the analytic and arithmetic estimates. Section~\ref{sec:orderstats} proves Theorem~\ref{stats} and Corollary~\ref{freqratio}, including the expansion \eqref{crit}. Section~\ref{sec:thresholds} determines the first correction at the limiting level. Section~\ref{sec:distribution} proves the distribution statements of Theorem~\ref{plateaucount}.

\section{A mean-value estimate on logarithmic scales}\label{sec:mean}

We prove a common estimate for the ordinary and logarithmic means. It uses the logarithmic derivative and Plancherel's theorem. Working before taking a maximum over all scales is important here. For related integral forms of Hal\'asz's theorem see \cite[Theorem 1.1]{GHS}.

\subsection{Two elementary prime estimates}
We use the classical prime number theorem in the form
$\sum_{n\le z}\Lambda(n)=z+O(z\ee^{-c\sqrt{\log z}})$, with an absolute $c>0$. By partial summation, for $V\ge1$,
\[
 \sum_{p\le\exp V}\frac1p=\log V+B_1+O(\ee^{-c'\sqrt V}).
\]
For completely multiplicative $f$, $|f|\le1$, the Euler product gives, uniformly for $Y\ge1$, $t\in\R$,
\begin{equation}\label{ep}
 \log|F(1+1/Y+it)|=\sum_{p\le\exp Y}\frac{\re(f(p)p^{-it})}{p}+O(1).
\end{equation}
Indeed the prime powers of exponent at least two contribute $O(1)$, the cost below $\exp Y$ is at most $Y^{-1}\sum_{p\le\exp Y}(\log p)/p\ll1$, and the tail is $O(1)$ by partial summation.

\begin{lem}\label{period}
Let $h$ be real, $2\pi$-periodic, bounded and Lipschitz, with mean $m$. For $0<|t|\le1$ and $Y\ge1$ put $V=\min(Y,1/|t|)$. Then
\begin{equation}\label{period1}
 \sum_{p\le\exp Y}\frac{h(t\log p)}p
 =h(0)\log V+m\log(Y/V)+O_h(1).
\end{equation}
This also holds for $t=0$ with $V=Y$, and for piecewise Lipschitz $h$ with finitely many jumps, Lipschitz near $0$. For $|t|\ge1$ the sum is
\begin{equation}\label{period2}
 m\log Y+O_h(1+\log\log(3+|t|)).
\end{equation}
For bounded Lipschitz norms the constants are uniform.
\end{lem}
\begin{proof}
For $|t|\le1$, partial summation replaces the sum by
$\int_1^Y h(tv)\dd v/v$ up to $O_h(1)$. On each unit interval $[j,j+1]$ the variation of $h(tv)$ is bounded, so the error is summable against $\ee^{-c'\sqrt j}$. At a jump coinciding with a prime the same estimate holds by using one-sided limits in partial summation. On $[1,V]$ the difference from $h(0)$ is $O_h(|t|v)$. On $[V,Y]$ when nonempty, change variables to $|t|v$ and use the bounded primitive of $h(\pm v)-m$.
For $|t|\ge1$ discard $v\le W=C\log^2(3+|t|)$ at cost $O_h(1+\log W)$, also allowing $Y<W$. Above $W$ the variation on each unit interval is $O_h(1+|t|)$. Taking $C$ large makes the total error bounded. The same integration proves \eqref{period2}.
\end{proof}

\subsection{Passing to a sharp cutoff}

For $a=0,1$ write
\[
 A_a(v)=\sum_{n\le\exp v}\frac{f(n)}n\ee^{-a(v-\log n)}
 \quad(v\ge0),\qquad
 T_a(s)=\int_0^\infty A_a(v)\ee^{-sv}\dd v=\frac{F(1+s)}{s+a}
\]
for $\re s>0$. In particular, $A_0(v)=H_f(\ee^v)$ and $A_1(v)=\ee^{-v}\sum_{n\le\exp v}f(n)$.

\begin{lem}\label{transfer}
Let $f$ be completely multiplicative with $|f|\le1$. Suppose $X\ge2$ and for $1\le Y\le X$ we have
\begin{equation}\label{major}
 |T_a(1/Y+it)|\le B(Y)\frac{\log^C(3+|t|)}{1+|t|}\qquad(t\in\R)
\end{equation}
for a fixed $C\ge0$. Then
\begin{align}
 \int_{Y/2}^{Y}|A_a(v)|\dd v&\ll_C B(Y),\label{dyad}\\
 X|A_a(X)|&\ll \log^4(2X)+\int_0^X|A_a(v)|\dd v.\label{point}
\end{align}
Consequently if $B(Y)\ll (Y/X)^\rho B(X)$ for $1\le Y\le X$ with a fixed $\rho>0$, then $X|A_a(X)|\ll_{C,\rho}B(X)+\log^4(2X)$, with dependence also on the comparison constant.
\end{lem}

\begin{proof}
First, on any unit interval $I$,
\begin{equation}\label{loc}
 \int_I\left|\frac{F'}{F}(1+1/Y+it)\right|^2\dd t\ll Y.
\end{equation}
To see this, majorize the interval by a constant times a Gaussian centred at its midpoint and expand the absolutely convergent logarithmic derivative. The absolute coefficients in $\ee^j\le n<\ee^{j+1}$ have sum at most
$\sum \Lambda(n)n^{-1-1/Y}\ll\ee^{-j/Y}$ by Chebyshev's estimate. Allowing an absolute constant for adjacent intervals, the Fourier transform of the Gaussian bounds the double sum by
$\ll\sum_{j,k\ge0}\ee^{-(j+k)/Y}\ee^{-c(j-k)^2}\ll Y$.
Since
\[
 T_a'(s)=T_a(s)\left(\frac{F'}F(1+s)-\frac1{s+a}\right),
\]
\eqref{loc}, \eqref{major} and $\int_{\R}|1/Y+a+it|^{-2}\dd t\le\pi Y$ give
\[
 \int_0^\infty v^2|A_a(v)|^2\ee^{-2v/Y}\dd v
 =\frac{1}{2\pi}\int_{\R}|T_a'(1/Y+it)|^2\dd t
 \ll_C YB(Y)^2 .
\]
Here we have used the summability of $\log^{2C}(3+|k|)/(1+|k|)^2$. Cauchy's inequality on $[Y/2,Y]$ proves \eqref{dyad}.

For the pointwise step split $X=\log n+(X-\log n)$ in the defining sum. Complete multiplicativity and $\log n=\sum_{d\mid n}\Lambda(d)$ give the exact identity
\begin{equation}\label{identity}
 XA_a(X)=\sum_{d\le\exp X}\frac{\Lambda(d)f(d)}d A_a(X-\log d)
       +\int_0^X \ee^{-a(X-v)} A_a(v)\dd v .
\end{equation}
Let $W=C_1\log^2(2X)$, with $C_1$ sufficiently large. We may suppose $X$ is large. The terms $\log d\le W$ contribute
$\ll W|A_a(X)|+W^2$, since $|A_0(X-h)-A_0(X)|\le h+O(1)$ and $|A_1|\le1$.
For the remaining terms split $[W,X]$ into intervals of length $\Delta=X^{-3}$, with a possible shorter final interval. By the prime number theorem each carries $\Lambda(d)/d$ mass $O(\Delta)$, since $\ee^{-c\sqrt W}\ll X^{-4}$. On the reflected intervals use
\[
 |A_a(v+h)-A_a(v)|\ll h+\ee^{-v}\qquad(0\le h\le\Delta,\ v\ge0).
\]
This follows by counting the additional integers and, for $a=1$, accounting for the changed normalization. The sum of $\Delta$ times the oscillations is $O(X\Delta+1)$. The single short interval costs $O(\Delta(1+X))$. Thus the contribution is $\ll1+\int_0^X|A_a(v)|\dd v$. Absorb the $O(W)|A_a(X)|$ term to obtain \eqref{point}. Summing \eqref{dyad} geometrically proves the last statement, as the integral below $1$ is bounded.
\end{proof}

\section{Optimal logarithmic upper bounds}\label{sec:log}

\subsection{The constants}
For $0\le r<1$ the function $r+\av h_{g,r}$ is strictly increasing. Each expression being maximized after adding $r$ has slope $1-\re z\ge0$, and on an arc about $\pi$ the maximizing points have real part bounded away from $1$. At $r=0$ the mean is at most $1$. At $r=1$ the mean of $h_{2,1}$ is $1$. For even $g\ge4$, the vertex $-1$ gives mean $1$, with strict improvement on an interval near zero from a nonreal vertex. For odd $g\ge3$ the two vertices nearest $-1$ give mean at least
$\cos(\pi/g)+(2/\pi)\sin(\pi/g)>1$, since $\tan(\pi/(2g))<2/\pi$. The disk gives mean $4/\pi$ at $r=1$. This proves existence and uniqueness in \eqref{root}. The disk strictly dominates every finite polygon in the mean for $r<1$.

For later uniformity, all $K_g$ with $g\ge4$ contain the disk of radius $\cos(\pi/4)$, and for $g\ge5$ they contain the disk of radius $\cos(\pi/5)$. As $(4/\pi)\cos(\pi/5)>1$, Lipschitz continuity in $r$ and the two cases $g=3,4$ show that
\begin{equation}\label{uniform}
 \inf_{3\le g\le\infty}(1-\lambda_g)>0.
\end{equation}

\subsection{The complex case}
Let $3\le g\le\infty$, $r=\lambda_g$ and $h=h_{g,r}$. Initially take $f$ completely multiplicative. Write $Z=\log y$, $X=\log x$ and assume $X\ge2$ and $Z\ge1$. For bounded $X$ the result is trivial, and for $Z<1$ use the absolute Euler product. Replace $f$ by $f_y(n)=f(n)\ind_{P^+(n)\le y}$ and denote its Dirichlet series by $F_y$. Define for $Y\ge1$
\[
 U=\min(Y,Z),\qquad B_y(Y)=YU\exp\{-rD_f(\ee^U)\}.
\]
We claim that
\begin{equation}\label{major0}
 \frac{|F_y(1+1/Y+it)|}{|1/Y+it|}
 \ll B_y(Y)\frac{\log^C(3+|t|)}{1+|t|}.
\end{equation}
Indeed, \eqref{ep} for $f_y$ truncates exactly at $\ee^U$ up to $O(1)$ in the logarithm. For $|t|\le1$, applying \eqref{period1} to the cosine gives
\[
 \log\frac1{|1/U+it|}
 =\sum_{p\le\ee^U}\frac{\cos(t\log p)}p+O(1).
\]
Moreover $|1/Y+it|^{-1}\le (Y/U)|1/U+it|^{-1}$. Using the defining maximum, we obtain
\begin{align*}
 \log\frac{|F_y(1+1/Y+it)|}{|1/Y+it|}
 &\le \log(Y/U) +r\sum_{p\le\ee^U}\frac{\re f(p)}p
       +\sum_{p\le\ee^U}\frac{h(t\log p)+\cos(t\log p)}p+O(1)\\
 &=\log B_y(Y)+O(1).
\end{align*}
The last equality follows because both the mean and the value at $0$ of $h+\cos$ are $2-r$. The Lipschitz constants are absolute. For $|t|>1$, use \eqref{period2} for $h$ alone, and bound the reciprocal denominator by $1/|t|$. This proves \eqref{major0}.

By Mertens' theorem, for $1\le V\le U$,
\[
 0\le D_f(\ee^U)-D_f(\ee^V)\le 2\log(U/V)+O(1).
\]
Thus $B_y(Y)\ll(Y/X)^{2-2r}B_y(X)$ for $1\le Y\le X$, by splitting at $Z$ and using $2-2r<1$. Also $B_y(X)\gg X^{2-2r}$. Apply Lemma~\ref{transfer} with $a=0$ and \eqref{uniform} to deduce \eqref{logbound}.

For a general multiplicative $f$ take the completely multiplicative $f_0$ with $f_0(p)=f(p)$. Write $f=f_0*k$, where $k(p)=0$ and $k(p^j)=f(p^j)-f(p)f(p^{j-1})$ for $j\ge2$. Then $\sum |k(d)|/d^{3/4}\ll1$. In the smooth convolution the terms $d>\sqrt x$ cost $O(x^{-1/8}\log(2x))$. For $d\le\sqrt x$ use the established result with cutoff $\min(y,x/d)$. The squared distance changes by at most $O(1)$ since $x/d\ge\sqrt x$. The sum of $|k(d)|/d$ is bounded, and $(\log y)\ee^{-rD_f(y)}\gg1/\log(2x)$. This completes the reduction.

\subsection{Real prime values}
Let $f(p)\in[-1,1]$ and set $w=1*f_y$ (Dirichlet convolution). Then $w(p)=1+f_y(p)\ge0$ and $|w(p^j)|\le j+1$. Set
\[
 P=\exp\left(\sum_{p\le x}\frac{1+f_y(p)}p\right).
\]
The Euler product gives $\sum_{d\le x}|w(d)|/d\ll P$. For $2\le z\le x$,
\begin{equation}\label{wmean}
 \sum_{d\le z}|w(d)|\ll zP/\log(2z).
\end{equation}
Indeed, weight by $\log d$ and split off exact prime powers. The weighted sum is bounded by
\[
 \sum_{m\le z}|w(m)|\sum_{p^j\le z/m}j(j+1)\log p\ll zP
\]
by Chebyshev's estimate. The terms $d\le\sqrt z$ in the unweighted sum are $\ll\sqrt z P$, proving \eqref{wmean}.

The classical zero-free region for $\zeta$ gives $\sum_{n\le t}\mu(n)/n\ll(1+\log t)^{-2}$ for $t\ge1$. Since $f_y=\mu*w$,
\[
 |H_f(x,y)|\ll\sum_{d\le x}\frac{|w(d)|}{d(1+\log(x/d))^2}.
\]
For $d\le\sqrt x$ this is $O(P/(\log x)^2)$. For the rest group by $\ee^j\le x/d<\ee^{j+1}$ and apply \eqref{wmean}. Each group contributes $\ll P/((1+j)^2\log x)$. As $P/\log x\asymp (\log y)\exp\{-D_f(y)\}$, this proves the endpoint $g=2$. Its sharpness follows already from $f(p)=-1$ for $p\le z$ and $f(p)=1$ otherwise, extended completely multiplicatively. For fixed $z$, as $x\to\infty$,
\[
 H_f(x)/\log x\longrightarrow\prod_{p\le z}\frac{p-1}{p+1}
 \asymp\exp\left(-2\sum_{p\le z}\frac1p\right).
\]
The limit follows by convolution with $1$ and absolute convergence of the remaining finite Euler product at $1$. Now let $z\to\infty$.

\section{Sharpness and the ratio in Goldmakher's conjecture}\label{sec:sharp}

Throughout this section $3\le g\le\infty$ and $r=\lambda_g$. Writing $X=\log x$ and $u=X\exp\{-D_f(x)\}$, Theorem~\ref{thlog} gives
\begin{equation}\label{ratio-upper}
 \cR_f(x)\ll X^{1-r}\frac{u^r}{1+u}\ll X^{1-r}.
\end{equation}
The lower bound requires a choice of phase for which $u$ stays of order one.

\subsection{Choosing the phase and recovering a large mean}

Choose a periodic maximizing point $z(\theta)$ for $h_{g,r}(\theta)$. For a polygon take a vertex, resolving the finitely many ties arbitrarily. For the disk take $(\ee^{i\theta}-r)/|\ee^{i\theta}-r|$. These functions are piecewise Lipschitz and continuous near $0$, with $z(0)=1$. Put
\[
 d=\av(1-\re z),\qquad \beta=1-1/d .
\]
By \eqref{root}, $2-r=\av\re(z(\theta)\ee^{-i\theta})-r(1-d)\le1-r+rd$. Thus $d\ge 1/r>1$ and $0<\beta<1$.

Let $Y$ be large, $t=Y^{-\beta}$, and choose a completely multiplicative function $f$ with $f(p)=z(t\log p)$. The values on any previously fixed finite set of primes may be replaced by prescribed elements of $\mu_g$ (of the unit circle if $g=\infty$). Constants in this construction may also depend on that set. Lemma~\ref{period} gives
\begin{equation}\label{tune}
 D_f(\ee^Y)=d\log(tY)+O_g(1)=\log Y+O_g(1).
\end{equation}
For $B(V)=V^2\exp\{-rD_f(\ee^V)\}$, the inequalities in the small-frequency proof of \eqref{major0} are now equalities up to bounded additive errors in the logarithm. In particular
\begin{equation}\label{peak}
 \left|\int_0^\infty H_f(\ee^v)\ee^{-(1/Y+it)v}\dd v\right|
 \asymp_g B(Y)\asymp_g Y^{2-r}.
\end{equation}
For $0<\eps<1$ the integral in absolute value over $[0,\eps Y]$ is $\ll 1+\eps^{2-2r}B(Y)$ by \eqref{dyad} and geometric summation. For $v\ge CY$, $C\ge1$, the bound \eqref{logbound} and monotonicity of $D_f$ give
\[
 \int_{CY}^\infty |H_f(\ee^v)|\ee^{-v/Y}\dd v
 \ll (C+1)\ee^{-C}B(Y).
\]
Fixing a small $\eps$ and then a large $C$, independent of $Y$, yields
\begin{equation}\label{mass}
 \int_{\eps Y}^{CY}|H_f(\ee^v)|\dd v\gg_g Y^{2-r}.
\end{equation}

To get a lower bound at a specified $x$, take $Y=(\log x)/(3C)$. Keep the prime values up to $\sqrt x$ and choose the remaining ones in $(\sqrt x,x]$ using
\[
 H_f(x)=H_f(x,\sqrt x)+
 \sum_{\sqrt x<p\le x}\frac{f(p)}p H_f(x/p).
\]
Each inner sum is already fixed. Rotate each summand toward the direction of the first term (any common direction if it is zero). A nearest vertex gives a projection at least $\cos(\pi/g)$ times its modulus, with factor $1$ in the disk. The sum of the moduli over $\eps Y\le \log(x/p)\le CY$ is
\[
 \int_{\eps Y}^{CY}\frac{|H_f(\ee^v)|}{\log x-v}\dd v+o(1)\gg_g Y^{1-r}.
\]
Indeed $p\ge x^{2/3}$ and the total variation and supremum of $|H_f(\ee^v)|$ here are $O(\log x)$. Partial summation against the prime harmonic sum therefore gives an error $O(\log x\exp(-c\sqrt{\log x}))$. The new values do not change \eqref{tune}, and the primes between $\ee^Y$ and $x$ contribute $O_g(1)$ to $D_f(x)$. This proves \eqref{ratio}, with the assertion about the distance, and proves sharpness in Theorem~\ref{thlog}.

\subsection{One fixed function}
First suppose that $f$ is completely multiplicative. If the little-oh assertion fails, \eqref{ratio-upper} forces $D_f(\ee^X)=\log X+O(1)$ along a sequence $X\to\infty$, with $|H_f(\ee^X)|\gg X^{1-r}$. In particular $D_f(\ee^V)\to\infty$. On this sequence and for any fixed $0<\eta<1$, $B(V)\asymp_\eta X^{2-r}$ for $\eta X\le V\le X$.

We show that for each fixed $K$, uniformly on these scales,
\[
 \sup_{|t|\le K}|T_0(1/V+it)|=o(B(V)).
\]
For $|t|$ bounded away from zero this follows from $|F(1+1/V+it)|\ll V$. If $t\to0$, the logarithm of the bound in \eqref{major0} can be reduced by the nonnegative quantity
\[
 \sum_{p\le P}
 \frac{h_{g,r}(t\log p)-\re(f(p)(p^{-it}-r))}{p}
 \longrightarrow (1-r)D_f(P)
\]
for any fixed $P$. Letting $P\to\infty$ proves the assertion. In the proof of \eqref{dyad}, the unit intervals outside $[-K,K]$ have a summable common majorant after division by $VB(V)^2$. Taking $K$ large and then $X$ large gives $o(B(V))$ in \eqref{dyad} on the indicated scales. The smaller scales contribute $O(\eta^{2-2r}B(X)+1)$. Using \eqref{point} and then sending $\eta$ to zero contradicts the lower bound at $X$.

For general $f=f_0*k$ as in Section~\ref{sec:log}, on the same putative sequence each fixed $m$ satisfies
$D_{f_0}(x/m)=\log X+O(1)$, so $H_{f_0}(x/m)=o(X^{1-r})$. For $m\le\sqrt x$ the corresponding uniform upper bound is $O(X^{1-r})$. Absolute summability of $|k(m)|/m$ and the previous tail bound complete the proof.

Conversely, after prescribing the values at all primes up to $x_{j-1}$, apply the construction of \eqref{mass} and the rotation step with $x=x_j$ so large that $\cR_f(x_j)\ge(\log x_j)^{1-r-1/j}$. This is possible since the loss from the finite set is fixed at this stage. Freeze the values up to $x_j$ and iterate, taking $x_j>2x_{j-1}$. The limiting function proves the remaining assertion about the limsup.

\subsection{Realizing the prime values by characters}\label{sec:realize}

We record the finite prescription argument to specify exactly what uniformity in the conductor is obtained.
\begin{lem}\label{prescribe}
Let $g\ge2$ be finite, with an admissible sign $\varsigma$, and use the notation $K,E_g,\Sigma_\varsigma$ of Section~\ref{intro}, also for $g=2$. The set $\Sigma_\varsigma$ is nonempty. For any $\sigma_0\in\Sigma_\varsigma$, prescribe $\epsilon_p=z_p(\sigma_0)$ at every $p\mid 2g$. These values, together with arbitrary values in $\mu_g$ on any finite set of primes $p\nmid 2g$, occur for infinitely many primitive characters of exact order $g$, sign $\varsigma$ and prime conductor.
\end{lem}
\begin{proof}
The identity belongs to $\Sigma_{+1}$. For even $g$, $[K(\zeta_{2g}):K]=2$ and $E_g/K$ is Galois, so the nontrivial automorphism of $K(\zeta_{2g})/K$ extends to an element of $\Sigma_{-1}$. Fix any $\sigma_0\in\Sigma_\varsigma$ and start with its action on $E_g$.

Adjoin the radicals of the other specified primes in succession. Before adjoining $p^{1/g}$ the field is unramified at $p$ by the discriminants of the defining polynomials. Thus $T^g-p$ is Eisenstein at a prime above $p$, and the extension has degree $g$. All multipliers in $\mu_g$ are therefore available independently. The final field is Galois over $\mathbb Q$. Apply Chebotarev's theorem \cite[Theorem~28.9]{Cheb} over $\mathbb Q$ to the conjugacy class of the chosen automorphism. For each of the infinitely many resulting rational primes $q$ one can conjugate a prime above $q$ so that its arithmetic Frobenius is the chosen element itself. In particular $q\equiv1\bmod g$. Via reduction at this prime the map $a\mapsto a^{(q-1)/g}\bmod q$ takes values in the reduction of $\mu_g$ and defines a character of exact order $g$. The Frobenius multipliers on the radicals give the prescribed values. The action on $\zeta_{2g}$ gives
\[
 \chi(-1)=(-1)^{(q-1)/g}=\zeta_{2g}^{q-1}=\varsigma .
\]
\end{proof}
Apply Lemma~\ref{prescribe} to the construction with the exceptional primes $p\mid2g$ fixed from the start, and take $q>x$. This completes the proof of Theorem~\ref{thsharp}.

\section{Short sums from the positive real axis}\label{sec:short}

\subsection{Control of the real values by initial sums}
Let $f$ be completely multiplicative with $|f|\le1$. Take $x\ge3$ and write $X=\log x$. We first prove
\begin{equation}\label{AbyH}
 \cA_f(x)\ll\cH_f(x).
\end{equation}
For $1\le U\le X$ put $\sigma=C/U$ with a large absolute $C$ and
$I=\int_0^\infty |A_0(v)|\ee^{-\sigma v}\dd v$.
Integrating the absolute majorant in \eqref{identity} gives
\[
 U\int_U^\infty |A_0(v)|\ee^{-\sigma v}\dd v
 \le\left(\frac1\sigma+\sum_{d\ge1}\frac{\Lambda(d)}{d^{1+\sigma}}\right)I
 \le \tfrac12 U I .
\]
For the last estimate use $\sum\Lambda(d)d^{-1-\sigma}\ll1/\sigma$ by Chebyshev, uniformly for $\sigma>0$. It follows that
$|F(1+C/U)|\le\sigma I\le2\cH_f(x)$. The Euler products at $1+1/U$ and $1+C/U$ differ in log modulus by $O_C(1)$, by comparison with the quotient of the corresponding zeta values. This proves \eqref{AbyH}.

\subsection{The angular estimate}
Let $g\ge2$ be finite, $\delta=\delta_g$ and $\cA=\cA_f(x)$. We can suppose $X\ge2$ since $\cA\gg1$. The latter bound follows from the absolutely convergent product at $2$. Write
\[
 D_t(Y)=\sum_{p\le\ee^Y}\frac{1-\re(f(p)p^{-it})}{p},
 \qquad m_g(\theta)=\max_{z\in K_g}\re(z\ee^{-i\theta}).
\]
The function $m_g$ is $1$-Lipschitz, $m_g(0)=1$, and its average is
$(g/\pi)\sin(\pi/g)=1-\delta$ by integrating on a sector. For $1\le Y\le X$ and $|t|\le1$, let $V=\min(Y,1/|t|)$, with $V=Y$ at $t=0$. The cost of changing $p^{-it}$ to $1$ below $\ee^V$ is $O(1)$, since $|t|\sum_{p\le\ee^V}(\log p)/p\ll1$. Lemma~\ref{period} applied to $1-m_g$ on the remaining interval gives
\[
 D_t(Y)\ge D_0(V)+\delta\log(Y/V)-O(1).
\]
By \eqref{ep} at height zero, $D_0(V)\ge\max(0,\log(V/\cA))-O(1)$. Hence
\[
 D_t(Y)\ge \delta\log(Y/\cA)-O(1).
\]
For $|t|>1$ we have $D_t(Y)\ge\delta\log Y-O(1+\log\log(3+|t|))$ by \eqref{period2}. In either case \eqref{ep} gives \eqref{major} for $a=1$ with $B(Y)\ll\cA^\delta Y^{1-\delta}$. Since $1-\delta\ge2/\pi$, Lemma~\ref{transfer} proves the first inequality of \eqref{short}, and \eqref{AbyH} proves the second.

\subsection{Sharpness at every sufficiently large length}
Fix $g$ and an admissible sign $\varsigma$. For $p\mid 2g$ take the values $f_0(p)$ from one $\sigma_0\in\Sigma_\varsigma$ as in Lemma~\ref{prescribe}. At all other primes take a nearest $g$th root of unity to $p^i$, with a consistent choice at ties. Extend $f_0$ completely multiplicatively and denote its Dirichlet series by $F_0$. Write $S_f(u)=\sum_{n\le u}f(n)$ and $A(v)=\ee^{-v}S_{f_0}(\ee^v)$.

The rounding function on the circle has mean zero by rotation through $2\pi/g$. Its projection on the rotating direction has mean $1-\delta$, where $\delta=\delta_g$. By \eqref{ep} and Lemma~\ref{period} with $t=1$,
\[
 |F_0(1+1/Y+i)|\asymp_g Y^{1-\delta},\qquad
 |F_0(1+1/Y)|\ll_g1 \qquad(Y\ge1).
\]
Thus \eqref{short} gives $|A(v)|\ll_g(1+v)^{-\delta}$ for $v\ge0$. Partial summation yields
\[
 \left|\int_0^\infty A(v)\ee^{-(1/Y+i)v}\dd v\right|
 =\frac{|F_0(1+1/Y+i)|}{|1+1/Y+i|}\asymp_g Y^{1-\delta}.
\]
The combined contribution of $v<\eps Y$ and $v>CY$ is
$\ll_g Y^{1-\delta}(\eps^{1-\delta}+\ee^{-C})$ for $C\ge1$. Choosing $\eps>0$ small and $C$ large in terms of $g$ gives
\begin{equation}\label{shortmass}
 \int_{\eps Y}^{CY}|A(v)|\dd v\gg_g Y^{1-\delta}.
\end{equation}
In particular $\limsup_{v\to\infty}v^\delta|A(v)|>0$ for this single $f_0$.

We next show that $H_{f_0}(u)$ converges as $u\to\infty$. Put
$J(z)=\sum_{d\le z}\Lambda(d)f_0(d)/d$.
Prime powers of exponent at least two contribute $O(1)$. The prime contribution is the integral of the mean-zero rounding function against $\dd v$ up to $v=\log z$, with error $O_g(1)$. Indeed,
$\sum_{p\le\exp v}(\log p)/p=v+B_2+O(\ee^{-c_2\sqrt v})$ for $v\ge1$ by the prime number theorem, and partial summation on unit intervals gives a summable error. Thus $J(z)=O_g(1)$, and its variation on each $[z,\ee z]$, $z\ge1$, is $O(1)$ by Chebyshev's estimate. Hence
\[
 \sum_{n\le u}\frac{f_0(n)\log n}{n}
 =\sum_{m\le u}\frac{f_0(m)}m J(u/m)
 \ll_g\sum_{0\le j\le\log u}(1+j)^{-\delta}
 \ll_g(1+\log u)^{1-\delta}.
\]
Here partial summation over $\ee^j\le m<\ee^{j+1}$ uses the bound for $A$ and the variation of $J$. Partial summation against $1/\log n$ now gives convergence since $\delta>0$.

Given any sufficiently large $x$, take $Y=(\log x)/(3C)$. Define a completely multiplicative $f$ by keeping $f(p)=f_0(p)$ outside $(\sqrt x,x]$ and choosing the remaining values $f(p)\in\mu_g$ using
\[
 S_f(x)=\sum_{\substack{n\le x\\P^+(n)\le\sqrt x}}f_0(n)
       +\sum_{\sqrt x<p\le x} f(p)S_{f_0}(x/p).
\]
When $g\ge3$, rotate each summand of the second sum towards the direction of the first sum, using any common direction if the first sum vanishes. The projection is at least $\cos(\pi/g)$ times the modulus. For $g=2$ all sums are real and the signs can be chosen to agree, with no loss. It follows that
\begin{align*}
 \frac{|S_f(x)|}x
 &\gg \sum_{\eps Y\le\log(x/p)\le CY}\frac{|A(\log(x/p))|}p\\
 &=\int_{\eps Y}^{CY}\frac{|A(v)|}{\log x-v}\dd v
   +O\big((\log x)\ee^{-c\sqrt{\log x}}\big)
 \gg_g Y^{-\delta}.
\end{align*}
Indeed $p\ge x^{2/3}$ in the restricted sum. The variation of $A$ on $[0,\log x]$ is $O(\log x)$, since its derivative between jumps is $-A$ and the jumps have size $1/n$ at $\log n$. This justifies partial summation against the prime harmonic sum, and \eqref{shortmass} gives the last bound.

For every $1\le u\le x$ the same decomposition gives
\[
 |H_f(u)-H_{f_0}(u)|
 \le 2\sum_{\sqrt x<p\le u}\frac{|H_{f_0}(u/p)|}p\ll_g1 .
\]
By Lemma~\ref{prescribe} infinitely many primitive characters $\chi$ of order $g$, sign $\varsigma$ and prime conductor $q>x$ agree with $f$ through $x$. They satisfy $\cH_\chi(x)\ll_g1$ and hence $\cA_\chi(x)\ll_g1$ by \eqref{AbyH}. This completes the proof of Theorem~\ref{thshort}.

\section{Coprime twists and least nonresidues}\label{sec:twists}

\subsection{A projection of the periodic sum}
Write $e(t)=\ee^{2\pi it}$ and $P_\chi(t)=S_\chi(qt)$ on $[0,1)$, extended periodically. It is right-continuous, with mean $C_\chi$. With $\widehat P(n)=\int_0^1P(t)e(-nt)\dd t$, integration by parts at the jumps gives
\begin{equation}\label{fourier}
 \widehat P_\chi(n)=\frac{\tau(\chi)\overline{\chi(-n)}}{2\pi i n}\quad(n\ne0),
 \qquad \tau(\chi)=\sum_{a\bmod q}\chi(a)e(a/q),\qquad
 |\tau(\chi)|=\sqrt q .
\end{equation}
In particular $R_\chi\ge1/(2\pi)$. Put
\[
 P(t)=\frac{1}{\ph(\ell)}\sum_{a\bmod\ell}\overline{\psi(a)}P_{\chi\psi}(t-a/\ell).
\]
This has mean zero, $\norm P_\infty\le M(\chi\psi)$, and, for $n\ne0$,
\[
 \widehat P(n)=
 \frac{\tau(\chi\psi)\tau(\overline\psi)}{2\pi i n\ph(\ell)}\,
 \overline{\chi(-n)}\ind_{(n,\ell)=1}.
\]
Indeed $\sum_{a\bmod\ell}\overline{\psi(a)}e(-na/\ell)=\psi(-n)\tau(\overline\psi)$, which cancels the factor $\overline{\psi(-n)}$ on units. Let $d\mid\ell^\infty$ mean that all prime factors of $d$ divide $\ell$. For any coefficients $|u(p)|=1$ at these primes, extend $u$ completely multiplicatively on such $d$ and put
\[
 Q_u(t)=\frac{\ph(\ell)}{\ell}
       \sum_{d\mid\ell^\infty}\frac{\overline{u(d)}}d P(dt).
\]
The series converges uniformly and its absolute weights sum to one. Write $n=dm$ uniquely with $d\mid\ell^\infty$ and $(m,\ell)=1$, allowing negative $m$. The Fourier coefficient of $P(dt)$ at $n$ is zero unless $d\mid n$, and after the coprimality restriction exactly one term survives. Hence
\begin{equation}\label{recover}
 \widehat Q_u(n)=\frac{\tau(\chi\psi)\tau(\overline\psi)}{2\pi i n\ell}
          \overline{u(d)\chi(-m)}\qquad(n\ne0).
\end{equation}
With $u(p)=\chi(p)$, we obtain $Q_u=\omega(P_\chi-C_\chi)$ with $\omega=\tau(\chi\psi)\tau(\overline\psi)/(\ell\tau(\chi))$ of modulus one. Fourier uniqueness gives equality almost everywhere and right-continuity gives it everywhere. This proves \eqref{twist}. For even $\chi$, $C_\chi=0$ by pairing $n$ and $q-n$ in the mean. For the trivial twist use $\norm{P_\chi-C_\chi}_\infty\le2M(\chi)$.

\subsection{Positive averaging and the real axis}
For $T\ge1$ define
\[
 W_f(T)=\sum_{n\le T}\frac{f(n)}n(1-n/T).
\]
At integer $T$ the weights $(1-|n|/T)_+$ are Fourier coefficients of the Fej\'er kernel of mass one. Between consecutive integers they are a convex combination of the two endpoint sequences, by linear interpolation in $1/T$. For odd $\chi$ the positive and negative frequencies in \eqref{fourier} add at zero. For a primitive twist of conductor $\ell>1$ as in Theorem~\ref{thodd}, we obtain
\begin{equation}\label{fejer}
 \frac{\sqrt q}{\pi}|W_\chi(T)|
 \le\norm{P_\chi-C_\chi}_\infty
 \le\min\{2M(\chi),M(\chi\psi)\}.
\end{equation}
For the trivial twist the last upper bound in \eqref{fejer} is replaced by $2M(\chi)$. For $\ell>1$, \eqref{recover} also gives $\sqrt q\,|W_f(T)|/\pi\le M(\chi\psi)$ whenever $f$ is completely multiplicative, agrees with $\chi$ at primes not dividing $\ell$ and takes arbitrary unit values at the other primes. For $\sigma>0$ termwise integration gives
\[
 L(1+\sigma,\chi)=\sigma(1+\sigma)
       \int_1^\infty W_\chi(T)T^{-1-\sigma}\dd T.
\]
In particular $\cA_\chi(x)\le 4\pi M(\chi)/\sqrt q$ and, for $\ell>1$, $\cA_\chi(x)\le2\pi M(\chi\psi)/\sqrt q$. Applying Theorem~\ref{thshort} proves \eqref{odd}. Letting $\sigma$ decrease to zero also gives $\sqrt q\,|L(1,\chi)|\le\pi\norm{P_\chi-C_\chi}_\infty$.

\subsection{The nonresidue bound}
Let $N=n_q$ or let $N$ be the first prime $p\nmid\ell$ for which $\chi(p)=-1$. In either case $N\le q\ell$. Indeed, take a positive integer less than $q\ell$ that is a nonresidue modulo $q$ and congruent to $1$ modulo $\ell$, and factor it. For $N=n_q$ put $f=\chi$. For the second choice define $f$ completely multiplicatively by $f(p)=1$ if $p\mid\ell$ and $f(p)=\chi(p)$ otherwise. When $\ell=1$ the two choices agree.

To keep track of the term of order $1/\log N$, use the autocorrelation
\[
 h(v)=v^2(1-v)^2\ind_{[0,1]}(v),\qquad
 k(u)=630\int_{\R}h(v)h(v+u)\dd v.
\]
The function $k$ is even, supported on $[-1,1]$ and satisfies $0\le k(u)\le k(0)=1$ by Cauchy--Schwarz. Direct integration gives
\[
 k(u)=1-6u^2+21u^4-21u^5+6u^7-u^9\qquad(0\le u\le1).
\]
For $T\ge1$ the trigonometric polynomial $\sum_{n\in\Z}k(n/T)e(nt)$ has integral one on $[0,1]$ and is nonnegative. Indeed it is the limit as $a\to\infty$ of
\[
 \frac1a\sum_{i,j=1}^a k((i-j)/T)e((i-j)t)
 =\frac{630}a\int_{\R}\left|\sum_{j=1}^a h(v+j/T)e(jt)\right|^2\dd v .
\]
Thus the argument of \eqref{fejer}, using \eqref{recover} when $\ell>1$, gives
\[
 W_f^k(T)=\sum_{n\le T}\frac{f(n)}n k(n/T),\qquad
 \frac{\pi M(\chi\psi)}{\sqrt q}\ge b_\ell|W_f^k(T)|.
\]

Put $J=\{2,4,5,7,9\}$, $m=\sum_{j\in J}1/j$, $v=\sum_{j\in J}1/j^2$ and $c_0=\gamma-m$. Integrating the polynomial gives, for $\re s>0$,
\[
 K(s)=\int_0^1 k(u)u^{s-1}\dd u
 =\frac1s\prod_{j\in J}\frac j{s+j}
 =\frac1s-m+\tfrac12(m^2+v)s+O(s^2)\quad(s\to0).
\]
For $z\ge1$ write $W_1^k(z)=\log z+c_0+r(z)$. The harmonic sum and the Riemann sum for $(k(u)-1)/u$ give $r(z)=O(1/z)$, since the integral of this quotient on $[0,1]$ is $-m$. As $k(1)=0$, $r$ is continuous, and between integers
\[
 r'(z)=-\frac1{z^2}\sum_{n\le z}k'(n/z)-\frac1z=O(z^{-2}),
\]
using $\int_0^1k'(u)\dd u=-1$. In particular $r$ has bounded variation. Comparing constant terms at $s=0$ in
\[
 \int_1^\infty W_1^k(z)z^{-1-s}\dd z=\zeta(1+s)K(s)\qquad(\re s>0)
\]
and using $\zeta(1+s)=1/s+\gamma-\gamma_1s+O(s^2)$ gives
\[
 D_0=\int_1^\infty r(z)\frac{\dd z}z=\tfrac12(m^2+v)-\gamma m-\gamma_1.
\]

We may suppose $N$ is sufficiently large, since bounded $N$ can be covered by the absolute error constant. Put
\[
 y=N-1,\qquad L=\log y,\qquad w=\sqrt e,\qquad V=\log T=wL-c_0.
\]
If $q<(\log N)^3$, then $\ell\ge N/q$ and \eqref{fourier} gives $M(\chi\psi)\ge\sqrt{q\ell}/(2\pi)$, more than required. Otherwise replacing $f(q)=0$ by $1$ changes $W_f^k(T)$ by at most $(1+\log T)/q=O(L^{-2})$. All primes up to $y$ then have value $1$. As $y<T<y^2$, each integer up to $T$ has at most one prime factor exceeding $y$, counted with multiplicity. By nonnegativity of $k$,
\[
 W_f^k(T)\ge W_1^k(T)-2\sum_{y<p\le T}\frac{W_1^k(T/p)}p-O(L^{-2}).
\]
Partial summation using the prime number theorem and the variation bound for $r$ gives
\[
 \sum_{y<p\le T}\frac{r(T/p)}p
 =\int_1^{T/y}\frac{r(z)}{V-\log z}\frac{\dd z}{z}+O(L^{-3})
 =\frac{D_0}{V}+O(L^{-2}).
\]
Indeed $V-\log z\ge L$ on this interval, $\int_1^\infty |r(z)|(\log z)\dd z/z<\infty$ and the tail beyond $T/y$ in $D_0$ is $O(y/T)$. The prime number theorem also gives
\[
 \sum_{y<p\le T}\frac1p=\log(V/L)+O(L^{-3}),\qquad
 \sum_{y<p\le T}\frac{\log p}p=V-L+O(L^{-2}).
\]
Consequently
\begin{align*}
 W_f^k(T)
 &\ge (V+c_0)(1-2\log(V/L))+2(V-L)-2D_0/V-O(L^{-2})\\
 &=2(w-1)L+\frac{c_0^2-2D_0}{wL}-O(L^{-2}),
\end{align*}
where we used $2\log w=1$ and expanded $\log(1-c_0/(wL))$ through the quadratic term. Since $c_0^2-2D_0=\gamma^2+2\gamma_1-v$ and $L=\log N+O(1/N)$, this proves \eqref{nr}.

\section{Even characters and simultaneous large sums}\label{sec:even}

Let $L=\log q$. In this section $D_t(Y)$ is as in Section~\ref{sec:short} with $f=\chi$. Define
\[
 E_t(Y)=\sum_{p\le\ee^Y}\frac{|1-\chi(p)p^{-it}|}{p}.
\]
The difference between even and odd characters comes from a sine kernel. As in Section~\ref{sec:short}, bounded $x$ can be handled trivially under $x\ge q^\kappa$.

\begin{lem}\label{conv}
For primitive $\chi$ and real $t$ we have
\begin{equation}\label{convolution}
 R_\chi\ll\exp\{E_t(L)\}
 \left(\log(2+|t|)+\ind_{\chi(-1)=-1}\min(L,1/|t|)\right)
\end{equation}
with $1/0=+\infty$ in the minimum.
\end{lem}
\begin{proof}
For real $\alpha$ and $U\ge1$,
\begin{align*}
 \left|\sum_{n\le U}n^{it-1}\sin(2\pi n\alpha)\right|&\ll\log(2+|t|),\\
 \left|\sum_{n\le U}n^{it-1}(1-\cos(2\pi n\alpha))\right|
 &\ll\log(2+|t|)+\min(\log(2U),1/|t|).
\end{align*}
Indeed, put $h=\|\alpha\|_{\R/\Z}$. If $h=0$ both sums vanish. Through $1/h$ use the vanishing of the kernels at zero, and through $(1+|t|)/h$ use the harmonic sum. Beyond this, partial summation with the geometric progression bound $O(1/h)$ costs $O(1)$ for the oscillating terms. The constant term of the second kernel on this last interval is estimated by the integral of $v^{it-1}$ with error $O(1)$, or trivially.

Write $\chi=n^{it}*k_t$ where
$k_t(p^j)=\chi(p)^{j-1}(\chi(p)-p^{it})$ for $j\ge1$. It follows that
\[
 \sum_{d\le q}\frac{|k_t(d)|}d\ll\exp\{E_t(L)\}.
\]
Use the truncated P\'olya formula \cite[(2.1)]{GM}, uniformly for $0\le\alpha<1$,
\[
 S_\chi(\alpha q)=\frac{\tau(\chi)}{2\pi i}
 \sum_{1\le |n|\le q}\frac{\overline{\chi(n)}}{n}(1-e(-n\alpha))+O(\log(2q)).
\]
Pairing the two signs gives the sine kernel for even characters and the second kernel for odd ones. Insert the conjugated convolution, apply the corresponding estimate at frequency $d\alpha$ and sum over $d$. This gives \eqref{convolution}.
\end{proof}

\subsection{The two estimates for even characters}
Suppose that $\chi$ is even and put $X=\log x$, so $\kappa L\le X\le L$. For $1\le Y\le X$, take logarithms in \eqref{convolution} at frequency $v$ and average over $t\le v\le t+1/Y$. At primes $p\le\ee^Y$ the total cost of replacing $v$ by $t$ is at most
$Y^{-1}\sum_{p\le\ee^Y}(\log p)/p\ll1$.
For $p>\ee^Y$ with $\chi(p)\ne0$ we have
\[
 Y\int_t^{t+1/Y}|1-\chi(p)p^{-iv}|\dd v
 =\frac4\pi+O\left(\frac Y{\log p}\right),
\]
since $|1-\ee^{iu}|-4/\pi$ has a bounded primitive. At primes dividing $q$ the average is $1$. Chebyshev's estimate gives $\sum_{p>\ee^Y}Y/(p\log p)\ll1$. Thus Mertens' theorem yields
\begin{equation}\label{evenaverage}
 \log R_\chi\le E_t(Y)+\frac4\pi\log(L/Y)+\log\log(3+|t|)+O(1).
\end{equation}

For $0\le b\le1/2$ the inequalities $2bu\le u^2/2+2b^2$ and $|1-z|^2\le2(1-\re z)$ on the unit disk imply
\[
 2b E_t(Y)\le D_t(Y)+2b^2\log Y+O(1).
\]
Combining this with \eqref{evenaverage} and \eqref{ep} gives \eqref{major} for $a=1$ with an absolute $C$ and
\[
 B(Y)\ll R_\chi^{-2b}L^{8b/\pi}Y^{1-8b/\pi+2b^2}.
\]
The power of $Y$ is at least $1-8/\pi^2>0$, by completing the square. Taking a constant multiple of this majorant in Lemma~\ref{transfer} and using $X\asymp_\kappa L$ gives
\[
 \frac{|S_\chi(x)|}x\ll_\kappa R_\chi^{-2b}L^{2b^2}+\frac{\log^4(2X)}X.
\]
By P\'olya--Vinogradov $R_\chi\ll L$, so the first term is $\gg L^{-2b+2b^2}\ge L^{-1/2}$, which absorbs the error uniformly. This proves \eqref{even}. If $R_\chi\ge L^\eta$ with $0<\eta\le1$, choosing $b=\eta/2$ gives the saving $L^{-\eta^2/2}$.

For the second estimate let $s=\pi/g$ and $d(\theta)=\min_{z\in\mu_g}|\ee^{i\theta}-z|$. On $[-s,s]$ we have $d(\theta)=2|\sin(\theta/2)|$. Thus
\[
 \av d=\frac{4(1-\cos(s/2))}s,\qquad
 \tfrac12\av(d^2)=1-\frac{\sin s}s=\delta_g,\qquad
 \rho_g=\frac{\delta_g}{\av d}.
\]
Since $d\le\sqrt2$, we get $\rho_g>\delta_g/2$. The ratio of the derivatives of $s-\sin s$ and $4(1-\cos(s/2))$ is $\sin(s/2)$, strictly increasing on $(0,\pi/2]$. Their ratio is therefore increasing and less than $\sin(s/2)$. In particular $\rho_g\le\rho_2=0.487205\ldots<1/2$.

Put $q_\rho(v)=v^2/2-\rho_g v$. If another vertex is at distance $d'\ge d=d(\theta)$, then $d+d'\ge2\sin s>2\rho_g$ by the triangle inequality. Hence $q_\rho(d')\ge q_\rho(d)$. Convexity on $[0,\sqrt2]$ gives $q_\rho(d)\le1-\rho_g$, covering also $\chi(p)=0$. It follows that
\[
 D_t(Y)-\rho_g E_t(Y)
 \ge\sum_{p\le\ee^Y}\frac{q_\rho(d(t\log p))}{p}
 \ge -O(1+\log\log(3+|t|)).
\]
Indeed $q_\rho\circ d$ vanishes at zero, has mean zero and has uniformly bounded Lipschitz norm, so Lemma~\ref{period} applies. Combining \eqref{evenaverage} at this same $t$ with \eqref{ep} gives \eqref{major} with
\[
 B(Y)\ll R_\chi^{-\rho_g}L^{4\rho_g/\pi}Y^{1-4\rho_g/\pi}.
\]
The exponent of $Y$ exceeds $1-2/\pi>0$. As $R_\chi\ll L$ and $X\asymp_\kappa L$, Lemma~\ref{transfer} gives \eqref{evenfinite} with an implied constant independent of $g$. Finally, if $|S_\chi(x)|/x\ge c$, take $b=1/\sqrt{\log L}$ in \eqref{even} for sufficiently large $q$ to get the stated exponential bound.

\subsection{Returning to the point 1}

\begin{proof}[Proof of Corollary~\ref{three}]
By Theorem~\ref{theven}, $\chi$ is odd. We first locate a frequency of small distance for both real and nonreal characters.

Put $X=\log x$. For large $q$, \eqref{point} gives $\int_0^X|A_1(v)|\dd v\gg cX$. Since $|A_1|\le1$, some interval $[Y/2,Y]$ with $Y\asymp_c X$ has integral $\gg_c Y$ by dyadic subdivision. Apply \eqref{dyad} with exponent $C=1$ in \eqref{major} and take the least admissible $B(Y)$. It follows that for some $t$,
\[
 \frac{|L(1+1/Y+it,\chi)|}{\log(3+|t|)}\gg_c Y.
\]
The trivial bound $\zeta(1+1/Y)\ll Y$ forces $|t|\ll_c1$. Equation \eqref{ep} gives $D_t(Y)\ll_c1$, and extending to $L$ costs $O_{c,\kappa}(1)$.

By Cauchy's inequality $E_t(L)\ll_{c,\kappa}\sqrt{\log L}$. Lemma~\ref{conv} and the assumed lower bound on $R_\chi$ imply
$|t|\ll_{c,\kappa}\exp(C_1\sqrt{\log L})/R_\chi$ with $C_1=C_1(c,\kappa)$, once the threshold constant is sufficiently large. In particular $|t|<1$ for large $q$.

For a real character, \cite[Proposition~1.1]{GM} gives $|L(1,\chi)|\gg_{c,\kappa} L$, which suffices since $R_\chi\ll L$. For nonreal $\chi$, Lemma~\ref{period} applied to the cosine gives
\begin{align*}
 D_0(L)&\le E_t(L)+\sum_{p\le q}\frac{1-\cos(t\log p)}p\\
 &\le \log(1+|t|L)+O_{c,\kappa}(\sqrt{\log L})\\
 &\le \log(L/R_\chi)+O_{c,\kappa}(\sqrt{\log L}).
\end{align*}
For nonreal $\chi$ the nonexceptional estimate \cite[(4.3)]{GM} gives $|L(1,\chi)|\asymp L\exp(-D_0(L))$. This proves the result after increasing $C$.
\end{proof}

When $R_\chi\gg L$, the stronger conclusion $|L(1,\chi)|\gg_{c,\kappa}L$ with dependence also on the lower bound for $R_\chi/L$ is already in \cite[Corollary 1.2]{GM}. Corollary~\ref{three} addresses a smaller maximal sum.

\section{Smooth sums at a prescribed length}\label{sec:smooth}

Set $X=\log x$, $R=\log y$, $r=\lambda_g$ and $a_g=1-r$. Our first estimate applies to all $X\ge R$. For $u=X/R\to\infty$ and $u\log u\le A\log R$, Lemmas~\ref{sharpdelaylemma} and~\ref{sharpblock} give the common scale $\mathcal T_g(R,u)$ for the normalized tail bound and the construction of a large truncated sum. The upper bound uses concentration in the frequency variable. For the lower bound we choose the small prime values to give a large Fourier transform and average over the remaining prime values.

\subsection{An upper bound for the tail}
\begin{lem}\label{delay}
Let $f\in\cF_g$ be completely multiplicative, $R$ sufficiently large and $F_y(1)=\prod_{p\le y}(1-f(p)/p)^{-1}$. For $u=X/R\ge1$ we have
\begin{equation}\label{delaybd}
 |F_y(1)-H_f(x,y)|\ll R\ee^{-rD_f(y)}
   \exp\{-v\log v+O(v)\},\qquad v=\min(u,R).
\end{equation}
As $v\to\infty$ the exponent can be replaced by
\begin{equation}\label{delayfine}
 -v(\log v+\log_2 v-1+o(1)).
\end{equation}
\end{lem}
\begin{proof}
For real $s$ put $T(s)=\sum_{n>\exp s} f_y(n)/n$, $M=R\ee^{-rD_f(y)}$. We have $M\gg R^{-1}$ and $|T(s)|\ll M$ for $s\ge R$ by Theorem~\ref{thlog} and the Euler product. Everywhere $|T|\ll R$. The identity for the logarithm of an integer now gives
\[
 sT(s)=\sum_{p\le y}\sum_{j\ge1}\frac{f(p)^j\log p}{p^j}
                    T(s-j\log p)-\int_s^\infty T(t)\dd t.
\]
All sums converge absolutely, including with a fixed power of $\log n$.

For $0\le b\le 2\log R$, let $M_b=\max(M,\sup_{s\ge R}\ee^{bs/R}|T(s)|)$. For $b>0$ the supremum is finite, as follows from absolute convergence at $1-2b/R$, and $M_0\ll M$ by the bound above. Suppose $b\ge1$. The part with $s-j\log p<R$, when $s\ge4R$, satisfies
\[
 R\ee^{bs/R}\sum_{p\le y,\ p^j>\exp(s-R)}\frac{\log p}{p^j}
 \ll R\ee^{bs/R} y\exp(R-s)\ll M .
\]
Here we summed the geometric progression at each prime. By partial summation from $\sum_{p\le t}(\log p)/p=\log t+O(1)$ and absolute convergence for the higher powers,
\[
 \sum_{p\le y}\sum_{j\ge1}\frac{\log p}{p^{j(1-b/R)}}
 = R\frac{\ee^b-1}b+O(\ee^b).
\]
The weighted integral costs at most $(R/b)M_b$. Combining these bounds gives, for $s\ge4R$,
\[
 s\ee^{bs/R}|T(s)|\le \big(R\ee^b/b+O(\ee^b)\big)M_b.
\]
If $M_b>M$, any sequence approaching the supremum must therefore have
$\limsup s/R\le \ee^b/b+C(1+\ee^b/R)$. Comparing at the same points with the weight $b-\Delta$, for $0<\Delta\le b$, yields
\[
 \log M_b-\log M_{b-\Delta}\le\Delta\{\ee^b/b+C(1+\ee^b/R)\}.
\]
This is immediate when $M_b=M$. Use $b=\Delta=1$ with $M_0\ll M$, then sum over a partition of $[1,b]$ and let the mesh tend to zero. We obtain
\[
 \log(M_b/M)\le\int_1^b\frac{\ee^t}{t}\dd t+O(b+\ee^b/R).
\]
For $v\to\infty$ take $b=\log v+\log_2 v$. Then the integral is $(1+o(1))v$ and $bX/R\ge bv$, proving \eqref{delayfine}. The bound for bounded $v$ follows from $M_0\ll M$.
\end{proof}

\subsection{The saddle point for the normalized tail}

The primes with $\log p$ between $R/b_g(u)$ and $R$ determine both the
exponential factor and the width of the range of frequencies on which
the shifted Euler product can be large. We keep track of the loss in
the support function at each frequency to estimate this width.

\begin{lem}\label{sharpdelaylemma}
Fix a finite $g\ge3$ and $A>0$. Let $f\in\cF_g$ be completely
multiplicative. Uniformly for $u=X/R\to\infty$ with $u\log u\le A\log R$,
\begin{equation}\label{sharpdelay}
 \frac{|F_y(1)-H_f(x,y)|}{1+R\ee^{-D_f(y)}}
 \ll_{g,A} R^{a_g}\ee^{-\Phi_g(u)}
       \frac{b_g(u)^{\mathfrak m_g-1-a_g}}{\sqrt u}.
\end{equation}
\end{lem}

\begin{proof}
Write $\mu=\mathfrak m_g$, $b=b_g(u)$ and put
\[
 W=\frac Rb,\qquad y_0=\ee^W,\qquad
 J=\int_1^b \frac{\ee^z}z\dd z=I(b)+\log b-I(1).
\]
By \eqref{shape}, $\mu(\ee^b-1)=ub$. Thus $b\sim\log u$,
$bu\le 2A\log R$ for large $u$, $\ee^b\ll_{g,A}\log R$ and
$J\sim\ee^b/b\sim u/\mu$. In particular $u=o(\log R)$. Set
\[
 D=D_f(y),\qquad M=R\ee^{-rD},\qquad
 P=1+R\ee^{-D},\qquad \mathcal B_*=P W^{1+a_g}\ee^{\mu J}.
\]
Retain $T(v)=\sum_{n>\exp v}f_y(n)/n$ on the whole real line. For
$-1<\re s<0$, integration over $v<\log n$ gives
\[
 G(s)=\int_\R T(v)\ee^{-sv}\dd v=-\frac{F_y(1+s)}s.
\]
Absolute convergence of the product expansion for $\re(1+s)>0$
justifies the interchange and differentiation. In what follows
$s=-1/W+it$, and implied constants may depend on $g,A$.

\smallskip\noindent\emph{The shifted product.}
Let $m(\theta)=h_{g,0}(\theta)$, of mean $\mu$, and put
$L_0(t)=\log^C(3+|t|)/(1+|t|)$ with $C$ as in \eqref{major0}.
For $\ee^b/R<|t|\le R^5$, write $v_p=\log p$ and define
\[
 \Delta(t)=\sum_{W<v_p\le R}\frac{\ee^{v_p/W}}p
 \left(m(tv_p)-\re(f(p)\ee^{-itv_p})\right)\ge0.
\]
We claim that
\begin{equation}\label{shiftproduct}
 |G(s)|\ll \mathcal B_* L_0(t)
 \begin{cases}
 \ee^{-\Delta(t)/2},& \ee^b/R<|t|\le R^5,\\
 u^{-6},&\text{otherwise}.
 \end{cases}
\end{equation}

The higher prime powers cost $O(1)$ in the logarithm of the product
since $1/W<1/4$. Partial summation from
$\sum_{p\le\exp v}(\log p)/p=v+O(1)$, using the increasing weight
$(\ee^{v/W}-1)/v$, gives
\[
 \sum_{p\le y}\frac{p^{1/W}-1}{p}=I(b)+O(\ee^b/R).
\]
If $|t|R\le\ee^b$, splitting at $v_p=R\ee^{-b}$ gives
$\sum_{p\le y}\min(2,|t|v_p)/p\ll 1+b$. Since
$|F_y(1)|\asymp R\ee^{-D}$, we have
$|G(s)|\ll RP\exp\{I(b)+O(1+b)\}$ in this range. For $|t|>R^5$
the absolute product gives $|G(s)|\ll R\exp\{I(b)\}/|t|$.
Both bounds divided by $\mathcal B_* L_0(t)$ are at most
$R^{-a_g+o(1)}$, which suffices since $a_g>0$.

For the remaining frequencies apply \eqref{major0} to $F_{y_0}$ with
$Y=W$. Moving from $1/W+it$ to $s$ leaves the modulus of the
denominator unchanged and costs $O(1)$ in the logarithm of the
product, since $W^{-1}\sum_{p\le y_0}(\log p)/p\ll1$. Hence
\[
 \frac{|F_{y_0}(1+s)|}{|s|}
 \ll W^{1+a_g}(W\ee^{-D_f(y_0)})^r L_0(t).
\]
By Mertens' theorem and $(R\ee^{-D})^r\le P$,
\[
 (W\ee^{-D_f(y_0)})^r
 \ll P\exp\left\{-r\sum_{W<v_p\le R}\frac{\re f(p)}p\right\}.
\]
For $z\ge1$ let
\[
 H(z,\theta)=\tfrac12\ee^z\big(m(\theta)+h_{g,2r\ee^{-z}}(\theta)\big).
\]
The definition of the support function gives, for $w\in K_g$,
\[
 \ee^z\re(w\ee^{-i\theta})-r\re w
 \le H(z,\theta)-\tfrac12\ee^z\big(m(\theta)-\re(w\ee^{-i\theta})\big).
\]
Using $z=v_p/W$ and $\theta=tv_p$ leaves us to show that
\[
 \sum_{W<v_p\le R}\frac{H(v_p/W,tv_p)}p=\mu J+O_g(1).
\]

For $0\le\rho\le1$ we have $\av h_{g,\rho}=\mu+O_g(\rho^2)$.
Indeed, a vertex maximizing $\re(w\ee^{-i\theta})$ has mean zero by
rotation. Its use in $h_{g,\rho}$ loses at most $2\rho$, and only
on arcs of total length $O_g(\rho)$, since the projections of adjacent
vertices cross with distinct derivatives at the sector boundaries.
Thus $\av_\theta H(z,\theta)=\mu\ee^z+O_g(\ee^{-z})$.

By the prime number theorem in Section~\ref{sec:mean} the sum in question is
\[
 \int_1^b H(z,tWz)\frac{\dd z}z+O(R^{O(1)}\ee^{-c\sqrt W}).
\]
Indeed the supremum and total variation of the weight on $[W,R]$
are polynomially bounded in $R$, since $|t|\le R^5$ and $\ee^b\ll\log R$.
For the zero-mean part of $H$ take the periodic primitive in $\theta$
vanishing at zero. This primitive and its $z$-derivative are
$O_g(\ee^z)$, the latter almost everywhere, by the local Lipschitz
bound for $H$ in $z$. Integration by parts along $\theta=tWz$
bounds the contribution of that part by
\[
 \ll_g \frac1{W|t|}\left(\frac{\ee^b}b+
           \int_1^b\frac{\ee^z}z\dd z\right)
 \ll_g \frac{\ee^b}{R|t|}\ll_g 1 .
\]
One can first smooth in both variables and then pass to the limit,
with the same bounds. Integrating the mean proves \eqref{shiftproduct}.

\smallskip\noindent\emph{Concentration in frequency.}
For $0\le h\le12\log u$ put
\[
 E_h=\{t:\ee^b/R<|t|\le R^5,\ \Delta(t)\le h\}.
\]
We show that any two points $t,t'$ of $E_h$ satisfy
\[
 |t-t'|\ll_g \frac{\sqrt{1+h}}{R\sqrt u}.
\]
Write $\delta=t-t'$, $t_m=(t+t')/2$, $c(v)=\cos(\delta v/2)$,
$I_0=(R-W,R]$ and $w(v)=\ee^{v/W}/v$. On $I_0$ we have
$w(v)\asymp_g u/W$. Restrict the two nonnegative sums defining
$\Delta(t)+\Delta(t')$ to $v_p\in I_0$ and use
$\ee^{-itv}+\ee^{-it'v}=2c(v)\ee^{-it_m v}$. The support function
then yields
\begin{align*}
 \Delta(t)+\Delta(t')\ge{}&
  2\mu\int_{I_0}w(v)\dd v\\
 &-2\int_{I_0}w(v)|c(v)|
       m(t_m v+\pi\ind_{c(v)<0})\dd v-O_g(1).
\end{align*}
Here the term with $|c(v)|$ is continuous even at sign changes, with
a polynomial bound on its variation, so the prime number theorem
applies as above. In each of the two separate integrals with $m(tv)$
or $m(t'v)$, replacing $m$ by its mean costs
$O_g(w(R)/\min(|t|,|t'|))=O_g(1)$ by integration by parts.

If $|\delta|W\ge K$ for a large fixed $K$, then $m\le1$ and the
weighted mean of $|c(v)|$ is $2/\pi+O(1/K)$, again by integration
by parts. As $\mu>2/\pi$, the lower bound is then $\gg_g u$, which
is impossible for $t,t'\in E_h$. Thus $|\delta|W<K$, whence
$|t_m|\ge\ee^b/(2R)$ for large $u$. On the $O_K(1)$ intervals of
constant sign of $c(v)$ we may now replace $m$ by $\mu$, at total
cost $O_{g,K}(w(R)/|t_m|)=O_{g,K}(1)$. We obtain
\[
 1+h\gg_g\frac{u}{W}\int_{I_0}(1-|c(v)|)\dd v.
\]
Since $1-|c(v)|\ge(1-\cos(\delta v))/4$, the integral divided by
$W$ is at least
\[
 \frac14\left(1-\left|\frac{\sin(\delta W/2)}{\delta W/2}\right|\right)
 \gg\min(1,\delta^2W^2),
\]
where the quotient at zero is $1$. It follows first that
$|\delta|R\ll_g b\sqrt{(1+h)/u}=o(1)$.
Consequently $1-|c(v)|\gg\delta^2 R^2$ throughout $I_0$,
proving the claimed bound. Put $E=E_{12\log u}$. Splitting according
to integer parts of $\Delta(t)$ and summing the diameter bounds gives
\[
 \int_E \ee^{-\Delta(t)/2}\dd t\ll_g (R\sqrt u)^{-1}.
\]

\smallskip\noindent\emph{A weighted integral of the tail.}
The Fourier transform of $v\ee^{v/W}T(v)$ is $-G'(s)$. The function
is integrable and square integrable by absolute convergence at
$1-2/W$ on the positive half-line and constancy of $T$ on the
negative half-line. Write
\[
 v\ee^{v/W}T(v)=V_1(v)+V_2(v)
\]
in $L^2(\R)$, separating the transforms on $E$ and its complement,
respectively. We have
\[
 G'(s)=G(s)\left(\frac{F_y'}{F_y}(1+s)-\frac1s\right),\qquad
 \left|\frac{F_y'}{F_y}(1+s)\right|+\frac1{|s|}\ll W\ee^b\ll_g X
\]
by the absolute coefficient estimate in Lemma~\ref{delay}.
Thus \eqref{shiftproduct} and the bound on the integral over $E$
give by absolute Fourier inversion
\[
 \norm{V_1}_\infty\ll \frac{X\mathcal B_*}{R\sqrt u}.
\]

On the complement of $E$, \eqref{shiftproduct} gives
$|G(s)|\ll u^{-6}\mathcal B_*L_0(t)$. The sum of the absolute
prime coefficients of $(F_y'/F_y)(1+s)$ with $j\le\log p<j+1$
is $O(\ee^{(j+1)/W})$ by Chebyshev's estimate, and the higher
powers have bounded total mass. The Gaussian argument of \eqref{loc}
therefore gives, on every unit interval $I$,
\[
 \int_I\left|\frac{F_y'}{F_y}(1+s)\right|^2\dd t
 \ll 1+\sum_{0\le j\le R}\ee^{2(j+1)/W}\ll W\ee^{2b}.
\]
Since $L_0^2$ has summable suprema over the unit intervals with
integer endpoints and $\int_\R |s|^{-2}\dd t=\pi W$, Plancherel's
theorem gives $\norm{V_2}_2\ll u^{-6}\mathcal B_*\sqrt W\ee^b$.
Using $X-R\asymp X$ and Cauchy's inequality for $V_2$, we obtain
\begin{equation}\label{weightedint}
 \begin{aligned}
 \ee^{X/W}\int_{X-R}^\infty |T(v)|\dd v
 &\ll \frac{W\ee^b}X\norm{V_1}_\infty
           +\frac{\sqrt W\ee^b}X\norm{V_2}_2\\
 &\ll \frac{X\mathcal B_*}{R\sqrt u}.
 \end{aligned}
\end{equation}
Indeed $W\ee^b/X\asymp_g1$ and the second contribution
is $O_g(u^{-5}b\mathcal B_*)$.

\smallskip\noindent\emph{Recovery of the point value.}
Multiply the identity for $XT(X)$ in the proof of Lemma~\ref{delay}
by $\ee^{X/W}$. Its integral term is bounded by \eqref{weightedint}.
Put $W_0=(\log R)^3$. The same lemma gives
$M_b\le M\exp\{O_g(u)\}=M R^{o(1)}$. The primes with
$\log p\le W_0$ and the higher powers for which $X-j\log p\ge R$
contribute at most
\[
 M_b\left(\sum_{\log p\le W_0}\frac{\log p}{p^{1-1/W}}
       +\sum_p\sum_{j\ge2}\frac{\log p}{p^{j(1-1/W)}}\right)
 \ll (1+W_0)M_b.
\]
Here $W_0/W=o(1)$. The terms with $X-j\log p<R$ contribute $O(M)$
by the geometric progression bound in Lemma~\ref{delay}, as $X\ge4R$.
Both bounds are $o(\mathcal B_*)$ since
$M/P\le R^{a_g}$ and $W=R^{1-o(1)}$.

Partition $(W_0,R]$ into intervals $I$ of lengths between
$\eta=R^{-2A-3}$ and $2\eta$. The prime number theorem gives
$\sum_{\log p\in I}(\log p)/p\ll\eta$, since
$\exp(-c\sqrt{W_0})=o(\eta)$. On $X-I$ the oscillation of $T$
is $O(\eta+\ee^{-(X-R)})$ by summing $1/n$ over the intervening
integers. Bounding the supremum on each reflected interval by the
mean absolute value plus this oscillation, we obtain
\begin{align*}
 \ee^{X/W}\sum_{W_0<\log p\le R}\frac{\log p}p|T(X-\log p)|
 &\ll \ee^{X/W}\int_{X-R}^X |T(v)|\dd v
       +R\ee^{ub}\big(\eta+\ee^{-(X-R)}\big)\\
 &\ll \frac{X\mathcal B_*}{R\sqrt u}+o(1).
\end{align*}
This step uses the original tail at every point and only its integral
in \eqref{weightedint}. Dividing the resulting bound for
$X\ee^{X/W}|T(X)|$ by $XP\ee^{X/W}$ gives
\[
 \frac{|T(X)|}{P}
 \ll\frac{\ee^{-ub}\mathcal B_*}{PR\sqrt u}
 \asymp_g R^{a_g}\ee^{-\Phi_g(u)}\frac{b^{\mu-1-a_g}}{\sqrt u},
\]
by the formula for $J$. This proves \eqref{sharpdelay}.
\end{proof}

\subsection{A lower bound using a block of primes}
Suppose $g\ge3$ is finite. Values at the finitely many primes dividing $2g$ may be prescribed in advance as in Lemma~\ref{prescribe}. Choose an integer $k\ge2$ and set $P=X/k$, $W=\xi P$ with fixed $0<\xi<1/4$, $P+W\le R$. Suppose $P\to\infty$, $k\log(2k)=O(\log P)$, and $R/P$ is bounded. We shall construct a completely multiplicative $f$ with values in $\mu_g$ such that
\begin{equation}\label{blocklower}
 |H_f(x,y)|\gg_{g,\xi} P^{a_g}\exp\{-k\log k-O_{g,\xi}(k)\},
 \qquad D_f(y)=\log P+O_{g,\xi,R/P}(1).
\end{equation}
The implicit threshold for $P$ can depend on the constant in the growth restriction on $k$.

Let $C$ be a sufficiently large fixed constant and $Y=W/C$. Put $\nu_g=\cos(\pi/g)$. On primes up to $y_0=\exp(P-W)$ use the function $f_*$ of \eqref{tune} at scale $Y$ and frequency $t=Y^{-\beta}$. For $\alpha\in[0,2\pi)$ choose independent values in $\mu_g$ on the other primes up to $y$. On the block $P-W<\log p\le P+W$ use means
\[
 m_\alpha(p)=\frac{\nu_g\log p}{P+W}
 \exp\big((\log p-P-W)/Y\big)\,\ee^{i\alpha+it\log p}.
\]
Choose mean zero above the block. This is possible since $K_g$ contains the disk of radius $\nu_g$. A measurable choice follows by triangulating the polygon and using barycentric coordinates. By \eqref{tune} and Mertens' theorem the stated distance estimate holds for every outcome.

Write $A(v)=H_{f_*}(\ee^v,y_0)$ for $v\ge0$, zero otherwise. Consider the Fourier coefficient of index $k$ in $\mathbb E H_f(x,y)$ as a function of $\alpha$. The total weight of integers divisible by $p^2$ for any $p>y_0$ is $\ll(1+X)/y_0$. After removing them, independence shows that exactly $k$ distinct block primes and no larger primes contribute. Their remaining factor is $y_0$-smooth. The coefficient is therefore
\[
 \frac{1}{k!}\sum_{p_1,\ldots,p_k\ {\rm in\ block}}^{\ne}
 \frac{\prod_j m_0(p_j)}{\prod_j p_j}\,
 A\Big(X-\sum_j\log p_j\Big)+O((1+X)/y_0).
\]
Here the superscript means pairwise distinct. We may include repeated primes at cost $O(k^2 C_0^k(1+X)/y_0)$ by summing one repeated pair. Replace each prime harmonic measure in the variable $s=\log p$ by $\dd s/s$. With the other variables fixed the integrand has supremum and variation $O((1+X)^2)$, including the jump at zero of $A$. The total mass in each of the other variables is bounded by an absolute $C_0$. The error by telescoping is $\ll kC_0^k(1+X)^2\exp(-c_0\sqrt{P-W})$, negligible compared with every fixed negative power of $P$.

Let $b_k$ be the $k$-fold convolution of $\frac12\ind_{[-1,1]}$. Changing variables $s_j=P+W u_j$ and $v=X-\sum s_j$ gives the main expression
\begin{equation}\label{blockintegral}
 \frac{\ee^{itX-kC}}{k!\, W}\left(\frac{2\nu_g W}{P+W}\right)^k
 \int_0^{kW} A(v)\ee^{-(1/Y+it)v}b_k(-v/W)\dd v .
\end{equation}
Uniformly for $k\ge2$, $b_k(0)\asymp k^{-1/2}$ and
$|b_k(s)-b_k(0)|\ll |s| b_k(0)$. Indeed these densities are symmetric and decreasing on the positive half-axis by induction. The variance $k/3$ gives the lower bound by Chebyshev's inequality. Fourier inversion gives the upper bound by integrating $|\sin t/t|^k$, using a Gaussian bound near zero and geometric decay in $k$ away from zero. The derivative bound follows by differencing two translates of $b_{k-1}$, with $k=2$ immediate.

For $0\le v\le\sqrt C Y$, the function $A(v)$ equals the unrestricted mean in \eqref{peak} and the density factor is $b_k(0)(1+O(C^{-1/2}))$. The integral of the absolute unrestricted mean with weight $\ee^{-v/Y}$ is $\ll_g B(Y)$ by \eqref{dyad} and the tail estimate after \eqref{peak}. For $v\ge\sqrt C Y$ both means are $\ll v\ee^{-rD_{f_*}(\ee^Y)}$ by Theorem~\ref{thlog}. Their tails therefore cost $\ll (1+\sqrt C)\ee^{-\sqrt C}B(Y)b_k(0)$ after multiplication by the density or its central value. Taking $C$ large in \eqref{peak}, the integral in \eqref{blockintegral} has modulus $\gg_g b_k(0)Y^{2-r}$. Since $W=\xi P$, Stirling's formula gives \eqref{blocklower} for some choice of $\alpha$ and some realization of the prime values. The construction does not require $kW<P-W$, because the coefficient extraction has already excluded every further block prime.

\subsection{A lower bound at the saddle point}

We use the nearest vertex of $K_g$ to prescribe the mean at each large prime.
Its first Fourier coefficient is $\mathfrak m_g$. After an exponential change of
measure the principal terms of a range of consecutive Fourier coefficients
have the same argument. A Fej\'er kernel allows us to add these terms.

\begin{lem}\label{sharpblock}
Fix a finite $g\ge3$ and $A>0$. Uniformly for $u=X/R\to\infty$ with $u\log u\le A\log R$, there is a completely multiplicative $f$ taking values in $\mu_g$, with any prescribed values in $\mu_g$ at $p\mid 2g$, such that
\begin{align}
 |H_f(x,y)|&\gg_{g,A}R^{a_g}\ee^{-\Phi_g(u)}
                    \frac{b_g(u)^{\mathfrak m_g-1-a_g}}{\sqrt u},\label{fineblock}\\
 D_f(y)&=\log R+O_g(1).\label{fineD}
\end{align}
\end{lem}

\begin{proof}
Write $\mu=\mathfrak m_g$, $b=b_g(u)$ and put
\[
 W=\frac Rb,\qquad \xi=\frac1W,\qquad
 J=\int_1^b\frac{\ee^z}z\dd z=I(b)+\log b-I(1).
\]
Define
\[
 k_0=\left\lfloor\mu J+\tfrac12\right\rfloor,\qquad
 H=\left\lfloor\frac{\sqrt u}{b}\right\rfloor,\qquad
 M_0=\lceil\sqrt u\rceil,\qquad m=2M_0 .
\]
We estimate all Fourier coefficients with $|k-k_0|\le H$ for the same
choice of the small prime values and the same family of probability laws
at the other primes. Since $b\sim\log u$ and $J\sim\ee^b/b\sim u/\mu$,
we have $H\to\infty$, $k\sim u$, $k/m\sim\sqrt u/2$ and
\[
 |k-\mu J|\ll \sqrt u/b,\qquad k\le X/W=ub\ll_A\log R .
\]
In particular $u=o(\log W)$, since $\log W\sim\log R$. All error estimates
below are uniform over these $k$.

\smallskip\noindent\emph{The small primes.}
Take $y_0=\ee^W$. For $p\le y_0$ choose $f(p)$ by the construction of \eqref{tune} with $Y=W$ and $t=W^{-\beta}$, including the prescribed values. We have $D_f(y_0)=\log W+O_g(1)$ and shall control the additional distance from the primes above $y_0$ at the end of the proof. Write
\[
 F_0(z)=\prod_{p\le y_0}(1-f(p)p^{-z})^{-1},\qquad
 A_0(v)=H_f(\ee^v,y_0),\qquad
 U(v)=\ee^{\xi v}\big(F_0(1)-A_0(v)\big)
\]
on $\R$, with $A_0(v)=0$ for $v<0$. For $\widehat U(\tau)=\int_{\R}U(v)\ee^{-i\tau v}\dd v$ we have
\begin{equation}\label{smallpeak}
 |\widehat U(t)|\asymp_g W^{2-r},\qquad
 \norm{U}_1\ll_g W^{2-r},\qquad
 \int_{|v|>TW}|U(v)|\dd v\ll_g\ee^{-T} W^{2-r}\quad(T\ge1).
\end{equation}

Indeed $|F_0(1)|\asymp_g W\exp(-D_f(y_0))\asymp_g1$, which takes care of $v<0$. For $1\le v\le W$, Mertens' theorem gives $D_f(\ee^v)\ge\log W-2\log(W/v)-O_g(1)$. Thus \eqref{logbound} gives $|A_0(v)|\ll_g W^r v^{1-2r}$, whose integral is $O_g(W^{2-r})$ since $r<1$. For $v\ge W$, the bound for $M_3$ in the proof of Lemma~\ref{delay}, with $R$ replaced by $W$, gives $|U(v)|\ll_g W^{1-r}\ee^{-v/W}$. Finally each summand of the tail occurs for $-\infty<v<\log n$, so absolute convergence yields
\[
 \widehat U(t)=\frac{F_0(1-\xi+it)}{\xi-it}.
\]
To compare with \eqref{peak}, let $F_*$ be the full Dirichlet series of the function used in \eqref{tune} before we choose the remaining primes. The difference between $\log|F_0(1-\xi+it)|$ and $\log|F_*(1+1/W+it)|$ is
\[
 \ll 1+\frac1W\sum_{p\le y_0}\frac{\log p}{p}
             +\sum_{p>y_0}p^{-1-1/W}\ll1.
\]
Here the higher prime powers cost $O(1)$ and the last sum is bounded by partial summation. Since $|\xi-it|\asymp|1/W+it|$, this proves \eqref{smallpeak}.

\smallskip\noindent\emph{Choice of the remaining prime values.}
Let $z_g(\theta)$ be a nearest vertex of $K_g$ to $\ee^{i\theta}$, with ties settled measurably. Off a finite set modulo $2\pi$ it satisfies
$z_g(\theta+2\pi/g)=\ee^{2\pi i/g}z_g(\theta)$. Its mean is zero and
\[
 \frac{1}{2\pi}\int_0^{2\pi}z_g(\theta)\ee^{-i\theta}\dd\theta
 =\frac{g}{2\pi}\int_{-\pi/g}^{\pi/g}\ee^{-i\theta}\dd\theta=\mathfrak m_g.
\]
We use the normalized square of a Fej\'er kernel. Put
\[
 a_j=(M_0+1-|j|)_+,\qquad
 K(\omega)=\frac{|\sum_j a_j\ee^{ij\omega}|^2}{\sum_j a_j^2}.
\]
The integral against $\dd\omega/(2\pi)$ is one. The first coefficient is
\[
 \widehat K(1)=1-\frac{\sum_j(a_j-a_{j-1})^2}{2\sum_j a_j^2}
 =1-\frac{3}{2(M_0+1)^2+1}.
\]
Convolving $z_g$ with $K$ gives a polynomial with values in $K_g$,
\[
 Z_m(\theta)=\sum_{0<|\ell|\le m}c_\ell\ee^{i\ell\theta},\qquad
 c_1=\mu\widehat K(1),\qquad |c_\ell|\le1.
\]
In particular $c_1^k\asymp_g\mu^k$ since $k/M_0^2\ll_g1$.
For each $\alpha\in[0,2\pi)$ and $W<s=\log p\le R$, take
$f(p)=z_g(\alpha+ts-\omega_p)$, where the $\omega_p$ are independent with common law $K(\omega)\dd\omega/(2\pi)$. Thus $\mathbb E f(p)=Z_m(\alpha+ts)$. The values at primes above $y$ are arbitrary elements of $\mu_g$.

For $|k-k_0|\le H$ let
\[
 \mathcal I_k=\frac1{2\pi}\int_0^{2\pi}\mathbb E H_f(x,y)\,\ee^{-ik\alpha}\dd\alpha .
\]
For fixed $k$, let $\mathcal L_n$ consist of tuples
$\boldsymbol\ell=(\ell_1,\ldots,\ell_n)$ with $0<|\ell_j|\le m$
and $\sum_j\ell_j=k$. Up to an error $O_{A,B,g}(R^{-B})$ for every fixed $B>0$,
$\mathcal I_k$ equals
\begin{equation}\label{modeexp}
 \sum_{k/m\le n\le X/W}\ \sum_{\boldsymbol\ell\in\mathcal L_n}
 \frac{\prod_j c_{\ell_j}}{n!}
 \int_{[W,R]^n} A_0\Big(X-\sum_j s_j\Big)
       \prod_{j=1}^{n}\left(\ee^{it\ell_js_j}\frac{\dd s_j}{s_j}\right).
\end{equation}

Indeed, the integers divisible by $p^2$ for some $p>y_0$ have total harmonic weight $\ll(1+X)\ee^{-W}$ up to $x$. Group the others according to the number $n$ of prime factors above $y_0$. Ordering the distinct primes gives the factor $1/n!$, and independence gives the product of their means. We need $nm\ge k$ for a contribution to this coefficient. For each variable the prime measure is
\[
 \nu_0=\sum_{W<\log p\le R}\frac{\delta_{\log p}}p,
 \qquad
 \sup_{L\subset[W,R]}\left|\nu_0(L)-\int_L\frac{\dd s}s\right|
 \ll\ee^{-c\sqrt W},
\]
where $L$ runs over intervals and $\delta_s$ is a unit point mass. This follows from the prime number theorem. Both measures have mass $O(1+\log b)$, and the largest atom of $\nu_0$ is at most $\ee^{-W}$. For any tuple of indices, restoring the repeated prime tuples costs
$\ll n^2(1+X)\ee^{-W}(C(1+\log b))^n$ by summing over a repeated pair.
In each variable, with the others fixed, the supremum and variation of
$A_0(X-\sum s_j)\prod_j\ee^{it\ell_j s_j}$ are
$O((1+X)(1+mR))$, since the jumps of $A_0$ have total size at most $1+X$ on $(-\infty,X]$.
Replacing the measures one at a time by partial summation and using
$|\mathcal L_n|\le(2m)^n$, $m\ll_A\log R$ and $n\ll_A\log R$ bounds all the errors together by
\[
 \ll_{A,g}\exp\{-c\sqrt W+O_A((\log R)\log_2R)\}\ll_{A,B,g} R^{-B}.
\]

Substitute $A_0(v)=F_0(1)-\ee^{-v/W}U(v)$ in \eqref{modeexp}.
For $\ell\ne0$, integration by parts gives
$\int_W^R\ee^{it\ell s}\dd s/s\ll1/(Wt)$. The full contribution of the constant $F_0(1)$ is therefore
\[
 \ll_g\sum_{n\ge k/m}\frac{1}{n!}\left(\frac{Cm}{Wt}\right)^n
 \ll_{A,B,g}R^{-B},
\]
since $Wt=W^{1-\beta}=R^{1-\beta+o(1)}$, $m=R^{o(1)}$ and $k/m\to\infty$.

\smallskip\noindent\emph{The contribution with every $\ell_j=1$.}
Write
\[
 L_n=\frac{\ee^{-ub}J^n}{n!},\qquad
 h(s)=\frac{\ee^{s/W}}{Js}\ind_{[W,R]}(s),\qquad
 h_\ell(s)=\ee^{i\ell ts}h(s),
\]
where $h$ is extended by zero off $[W,R]$. Then $h$ is a probability density, and the term containing $U$ for a tuple $\boldsymbol\ell$ is
\[
 -L_n\Big(\prod_j c_{\ell_j}\Big)(U*h_{\ell_1}*\cdots*h_{\ell_n})(X).
\]
Here $*$ denotes convolution on $\R$. If $s$ has density $h$, the variable $z=b-s/W$ has density
\[
 p_b(z)=\frac{\ee^{b-z}}{(b-z)J}\ind_{[0,b-1]}(z)
\]
on its support and zero elsewhere. For the tuple with all indices equal to $1$ we have $n=k$. Its contribution is exactly
\begin{equation}\label{puremode}
 -\frac{\ee^{itX}c_1^k L_k}{W}
 \int_{\R}U(v)\ee^{-itv}p_b^{*k}\big(b(k-u)+v/W\big)\dd v .
\end{equation}

We give the local estimate for this varying density. It decreases on its support and satisfies $p_b(z)\ll\ee^{-z/2}$ for $z\ge0$. In fact $J\asymp\ee^b/b$, and $b/(b-z)$ is at most $2$ for $z\le b/2$ and at most $b$ for $b/2<z\le b-1$. Thus $p_b$ has bounded variation uniformly in $b$ and converges in $L^1$, with all fixed moments, to $\ee^{-z}\ind_{[0,\infty)}(z)$. Write $\gamma_b$ for its mean, $\sigma_b^2$ for its variance, and
\[
 \psi_b(\tau)=\int_\R \ee^{i\tau(z-\gamma_b)}p_b(z)\dd z.
\]
The bounded third absolute moments give
$\psi_b(\tau)=1-\sigma_b^2\tau^2/2+O(|\tau|^3)$, with $\sigma_b^2\to1$.
Hence $|\psi_b(\tau)|\le\ee^{-c\tau^2}$ in a fixed neighbourhood of zero
for all sufficiently large $b$. On compact intervals $\psi_b(\tau)$ converges
uniformly to $\ee^{-i\tau}/(1-i\tau)$, so its modulus converges to
$(1+\tau^2)^{-1/2}$. Bounded variation gives $|\psi_b(\tau)|\le C/|\tau|$.
It follows, by splitting at $2C$, that for any fixed sufficiently small $\delta>0$,
\[
 \int_{|\tau|>\delta}|\psi_b(\tau)|^k\dd\tau\ll_\delta\ee^{-c_\delta k}.
\]
On $|w|\le\delta\sqrt k$, the functions $\psi_b(w/\sqrt k)^k$ tend
pointwise to $\ee^{-w^2/2}$ and have a common Gaussian majorant. The
$L^1$ norm on the complement is $O_\delta(\sqrt k\,\ee^{-c_\delta k})$. This proves convergence in
$L^1(\R)$, uniformly for $|k-k_0|\le H$. With
$\phi(z)=(2\pi)^{-1/2}\ee^{-z^2/2}$, Fourier inversion gives
\[
 \sup_{z\in\R}
 \left|\sqrt k\,p_b^{*k}(k\gamma_b+\sqrt k\,z)-\phi(z)\right|=o(1).
\]

Set $z_k=(b(k-u)-k\gamma_b)/\sqrt k$. Since
$b-\gamma_b=(\ee^b-\ee)/J$ and $\mu(\ee^b-1)=ub$,
\[
 \sqrt k\,z_k=(k-\mu J)\frac{\ee^b-\ee}{J}+\mu(1-\ee)
             =O_g(\sqrt u).
\]
Thus $\phi(z_k)\gg_g1$. For $|v|\le Wk^{1/4}$ the normalized argument in
\eqref{puremode} is $z_k+v/(W\sqrt k)=z_k+O(k^{-1/4})$.
Using the uniform bound $\norm{p_b^{*k}}_\infty\ll k^{-1/2}$ outside
this interval and \eqref{smallpeak}, the integral in \eqref{puremode} is
\[
 \frac{\widehat U(t)}{\sqrt k}\,\phi(z_k)+o_g(W^{2-r}/\sqrt k).
\]
Stirling's formula and $(k-\mu J)^2/k\ll b^{-2}$ yield
\[
 \frac{c_1^k J^k}{k!}\asymp_g
 \frac{(\mu J)^k}{k!}\asymp_g \frac{\ee^{\mu J}}{\sqrt u}.
\]
Indeed $k(1+\log(\mu J/k))=\mu J+O((k-\mu J)^2/k)$.
Consequently the leading term of \eqref{puremode} has modulus comparable to
\begin{equation}\label{mainmagnitude}
 \mathcal M=\frac{W^{1-r}}u\exp(-ub+\mu J)
 \asymp_g \frac{c_1^k L_k W^{1-r}}{\sqrt k}.
\end{equation}
In particular $\mathcal M\ge R^{-O_{g,A}(1)}$, so we may take $B$ large
enough for the discarded errors to be $o(\mathcal M)$.

\smallskip\noindent\emph{The other modes.}
For $\boldsymbol\ell\in\mathcal L_n$ set
$\nu=n-\max_{j\in\Z}\#\{i:\ell_i=j\}$. Since $h$ increases on $[W,R]$
and $h(R)=\ee^b/(JR)\ll 1/W$, its total variation on $\R$ is $O(1/W)$.
It follows that
\[
 |\widehat h_\ell(\tau)|\le\min\left(1,\frac{C}{W|\tau-\ell t|}\right).
\]
For all large $u$ we have $n\ge k/m\ge4$. The product of the transforms is integrable, and the convolution with $U$ is continuous. Fourier inversion and \eqref{smallpeak} show that the contribution involving $U$ for this tuple is bounded in modulus by
\begin{align*}
 &\ll_g W^{2-r} L_n\int_\R\prod_{j=1}^n
        \min\left(1,\frac{C}{W|\tau-\ell_jt|}\right)\dd\tau\\
 &\ll_g W^{1-r} L_n\rho^\nu,\qquad
 \rho=\left(\frac{2C}{Wt}\right)^{1/2}.
\end{align*}
Indeed, for every $\tau$ at least $\nu$ factors have $|\tau-\ell_jt|\ge t/2$.
Bound one square root of the product by $\rho^\nu$. For the other square root, H\"older's inequality with all exponents $n$ bounds its integral by
\[
 \int_{\R}\min\left(1,\frac{C}{W|v|}\right)^{n/2}\dd v
 =\frac{2C}W\left(1+\frac{2}{n-2}\right)\ll 1/W.
\]

If $\nu=0$ and the common index differs from $1$, then $k=n\ell_1$ implies
$n\le (k_0+H)/2$. In this range $J^n/n!$ increases with $n$ since
$k_0\sim\mu J$ and $\mu\le1$. Applying Stirling's formula at
$\lfloor(k_0+H)/2\rfloor$ gives
\[
 \log\frac{L_n}{c_1^k L_k}
 \le \frac{k_0}2\left(\log\frac2\mu-1\right)+O_g(H+\log u).
\]
Indeed $\log(c_1^kJ^k/k!)=\mu J+O_g(\log u)$ throughout the range of $k$.
Since $H=o(k_0)$ and $\mu\ge3\sqrt3/(2\pi)>2/\ee$, these at most $m$
tuples contribute $o_g(\mathcal M)$ in total.

For $\nu\ge1$ there are at most $2m\binom n\nu(2m)^\nu$
tuples for fixed $n,\nu$, by choosing a most frequent index, the
positions differing from it, and their indices. Dividing the sum of the bounds for these terms by \eqref{mainmagnitude} and extending the sum over $n$, we get
\begin{align*}
 &\ll_g\frac{2m\sqrt k\,\ee^{-ub}}{c_1^k L_k}
 \sum_{n\ge0}\frac{J^n}{n!}\big((1+2m\rho)^n-1\big)\\
 &=\frac{2m\sqrt k\,\ee^{-ub}}{c_1^k L_k}\ee^J
       \big(\ee^{2mJ\rho}-1\big)=o(1).
\end{align*}
Here $\ee^J=\exp(O_g(u))=W^{o(1)}$,
$2mJ\rho=W^{-(1-\beta)/2+o(1)}$ and
$\ee^{-ub}/(c_1^k L_k)\ll_g\sqrt u\,\ee^{-\mu J}$.
This also treats tuples whose most frequent index is negative.

\smallskip\noindent\emph{The distance and the sum of the coefficients.}
To control the denominator at the same time, set
$S=\sum_{y_0<p\le y} f(p)/p$. Uniformly in $\alpha$, partial summation
with the interval estimate for $\nu_0$ and integration by parts give
\begin{align*}
 |\mathbb E S|
 &\le \sum_{0<|\ell|\le m}\left|\int_W^R\ee^{it\ell s}\frac{\dd s}{s}\right|
       +O\big(m(1+mR)\ee^{-c\sqrt W}\big)\\
 &\ll m/(Wt)+o(1)=o(1).
\end{align*}
By independence, $\mathbb E|S-\mathbb E S|^2\le\sum_{p>y_0}p^{-2}\ll\ee^{-W}$.
Thus the event $|S|>1$ has probability $O(\ee^{-W})$ for each $\alpha$.
Let $\mathcal I_k^*$ be the coefficient of $\ee^{ik\alpha}$ in
$\mathbb E[H_f(x,y)\ind_{|S|\le1}]$. Since $|H_f(x,y)|\le1+X$, the
restriction costs at most $O((1+X)\ee^{-W})=o(\mathcal M)$ in each
coefficient.
For $|S|\le1$ we have
\[
 D_f(y)=D_f(y_0)+\sum_{y_0<p\le y}\frac1p-\re S
        =\log W+\log b+O_g(1)=\log R+O_g(1).
\]
By the estimates above, uniformly for $|k-k_0|\le H$,
\[
 \mathcal I_k^*=-\ee^{itX}\widehat U(t)
                 \frac{c_1^k L_k}{W\sqrt k}\phi(z_k)+o(\mathcal M).
\]
All the leading terms have the same argument, and their moduli are
$\asymp_g\mathcal M$ by \eqref{smallpeak} and \eqref{mainmagnitude}.
To add them, use the Fej\'er kernel
\[
 F_H(\alpha)=\frac{1}{H+1}\left|\sum_{l=0}^H\ee^{il\alpha}\right|^2
 =\sum_{|j|\le H}\left(1-\frac{|j|}{H+1}\right)\ee^{ij\alpha}.
\]
It is nonnegative and has mean one. The coefficients are symmetric
and sum to $H+1$, so
\begin{multline*}
 \left|\frac1{2\pi}\int_0^{2\pi}
 F_H(\alpha)\ee^{-ik_0\alpha}\mathbb E[H_f(x,y)\ind_{|S|\le1}]\dd\alpha\right|\\
 =\left|\sum_{|j|\le H}\left(1-\frac{|j|}{H+1}\right)\mathcal I_{k_0+j}^*\right|
 \gg_{g,A} (H+1)\mathcal M .
\end{multline*}
The left side is at most the largest $|H_f(x,y)|$ among all realizations
with $|S|\le1$. There are only finitely many possible assignments at the
primes up to $y$. Finally $H+1\sim\sqrt u/b$, $W=R/b$ and
$J=I(b)+\log b-I(1)$ give
\[
 (H+1)\mathcal M\asymp_g
 \frac{W^{a_g}}{b\sqrt u}\exp(-ub+\mu J)
 \asymp_g R^{a_g}\ee^{-\Phi_g(u)}
        \frac{b^{\mu-1-a_g}}{\sqrt u}.
\]
The same realization therefore satisfies \eqref{fineblock} and \eqref{fineD}.
\end{proof}

\section{Many prime conductors with large logarithmic means}\label{sec:many}

We prove the lower bounds in Theorem~\ref{thlength} and record estimates for the later counting arguments. Throughout, $g\ge3$ is fixed and $X=\log x\le Z^2+1$. We start with $2g\le y\le x$ and $y\le(\log Q)^{1-\epsilon}$ for a fixed $0<\epsilon<1$. In particular $x<Q$ for large $Q$.

\subsection{A conditional average over prime ideals}
Let $K=\mathbb Q(\zeta_g)$ and $E=E_g$. Fix any $\sigma_0\in\Sigma_\varsigma$ as in Lemma~\ref{prescribe}, with $\varsigma$ the chosen sign, and prescribe $z_p(\sigma_0)$ at $p\mid2g$. Put
\[
 E_y=E(p^{1/g}:p\le y,\ p\nmid 2g),\qquad
 E_{y,n}=E_y(p^{1/g}:p\mid n,\ p>y).
\]
These are abelian extensions of $K$. Their degrees and maximum Hecke conductor norms are bounded by $\exp(O_g(y+\log(2n)))$. For the degrees use the number of radicals. For the conductors, the characters of the Galois group are generated by those of the fixed field $E/K$ and the individual radical characters. A conductor of a product divides the least common multiple of the conductors. For $p\nmid2g$, the relative discriminant of $K(p^{1/g})/K$ divides the discriminant of $T^g-p$, giving a bound $O_g(p^{[K:\mathbb Q](g-1)})$ on the norm of the conductor by the conductor--discriminant formula. This suffices by Chebyshev's estimate.

Fix any admissible pattern $f(p)$ for $p\le y$, including the fixed values at $p\mid2g$, and let $\sigma$ be the specified element of $\Gal(E_y/K)$. Count prime ideals $\mathfrak q$ of $K$ of norm in $(Q,2Q]$ with this Frobenius, initially allowing all residue degrees. Put $d_K=[K:\mathbb Q]$. Since $X\le Z^2+1$, we have $x^{2d_K}<Q$ for large $Q$. Thus no such ideal lies above a rational prime $\le x^2$, even in residue degree $>1$. The multiplier on $p^{1/g}$ for $p\le x$ defines $\chi_{\mathfrak q}(p)$, which we extend completely multiplicatively on these primes. At degree one we obtain the characters of Lemma~\ref{prescribe}.

For either extension $F/K$ above, write $G=\Gal(F/K)$. In Thorner and Zaman \cite[Theorem~1.4]{TZ} take the abelian subgroup to be $G$ itself. The fixed field of this subgroup is $K$, each conjugacy class is a singleton, and the parameter is
\begin{equation}\label{conductorparameter}
 \mathfrak A=|\operatorname{disc} K|\,d_K^{d_K}
       \max_{\xi\in\widehat G}\mathrm N\mathfrak f_\xi,\qquad
 \log\mathfrak A\ll_g y+\log(2n),
\end{equation}
where $\mathfrak f_\xi$ is the Hecke conductor. We take $n=1$ for the base extension. The maximum conductor controls the error. For $n\le x^2$ the condition $Q\ge\mathfrak A^{c_2}$ holds and
\[
 \min\left(\frac{\log Q}{\log\mathfrak A},
                     \sqrt{\frac{\log Q}{d_K}}\right)
 \gg_g(\log Q)^{\min(\epsilon,1/2)} .
\]
Writing $\Delta_Q=\exp\{-c_g(\log Q)^{\min(\epsilon,1/2)}\}$, the count for the singleton $\{\gamma\}\subset G$ is
\begin{equation}\label{TZform}
 \frac{1}{|G|}\int_Q^{2Q}
       (1-\theta(\gamma)t^{\beta_1-1})\frac{\dd t}{\log t}
       \big(1+O_g(\Delta_Q)\big).
\end{equation}
Here $\theta=0$ when there is no exceptional term. Otherwise $\theta$ is a real character and \cite[Theorem~3.3]{TZ} gives
\[
 1-\beta_1\gg \frac{\mathfrak A^{-2}}{\log\mathfrak A}
 \gg_g\exp\{-C_g(y+\log(2n))\}.
\]

We justify the relative error after taking the difference at $2Q$ and $Q$. For the potentially small main term the function $1-t^{\beta_1-1}$ is increasing, and
\[
 \int_Q^{2Q}(1-t^{\beta_1-1})\frac{\dd t}{\log t}
 \gg \frac Q{\log Q}\min(1,(1-\beta_1)\log Q).
\]
The integral from $2$ to $Q$ is at most $(1-Q^{\beta_1-1})\int_2^Q\dd t/\log t$, which is bounded by a constant times the increment. The bounded lower-limit term from the logarithmic integrals is absorbed by the displayed lower bound. Hence both endpoint main terms are controlled by the increment, with the same group factor. The assertions for the other signs follow directly from comparison with $Q/\log Q$. This proves \eqref{TZform}.

For the base field extension $E_y/K$, the degree and the reciprocal of $1-\beta_1$, if present, are at most $\exp(O_g(y))$. The lower bound for the increment, followed by deletion of the $O_g(\sqrt Q)$ ideals of higher residue degree, gives
\begin{equation}\label{patterncount}
 \#\{\mathfrak q\text{ of degree one}:Q<\mathrm N\mathfrak q\le2Q,\
       \mathrm{Frob}_{\mathfrak q}(E_y/K)=\sigma\}
 \gg_g\frac Q{\log Q}\exp(-C_g y)
\end{equation}
for every admissible pattern. Since the right side is $Q^{1-o(1)}$, the deletion changes averages of quantities bounded by $1$ by $O_g(Q^{-1/3})$. Each prime occurs at most $[K:\mathbb Q]$ times. Write $\mathbb E_\sigma$ for the average over the degree-one ideals in \eqref{patterncount}.

If $p>y$ occurs to exponent exactly one in $n\le x$, sum \eqref{TZform} over the fibre above $\sigma$ in $\Gal(E_{y,n}/K)$, with the multipliers for $n$ as weights. In the coordinate at $p$ these weights vary by the identity character of $\mu_g$. The coordinates at primes $p>y$ vary independently, by the ramification argument in Lemma~\ref{prescribe}. For this fixed $n$ we sum inside a single extension, so any exceptional zero and its character are common to the whole fibre. If $\theta_p$ denotes the restriction of the latter character to the $p$-coordinate, then
\[
 \sum_{z\in\mu_g}z=0,\qquad \sum_{z\in\mu_g}z\,\theta_p(z)=0.
\]
The second identity follows because $\theta_p$ has order at most two and $g\ge3$. The same identities hold with $z^{-1}$ in place of $z$. Thus both main terms cancel before we sum over $n$, even though the exceptional character may vary with the extension. To bound the errors, write $n_\gamma=M_\gamma(1+O_g(\Delta_Q))$ for the count and main term in \eqref{TZform}. Since $M_\gamma\ge0$, summing over this fibre gives
\[
 \sum_\gamma|n_\gamma-M_\gamma|
 \ll_g\Delta_Q\sum_\gamma M_\gamma
 \ll_g\Delta_Q\sum_\gamma n_\gamma .
\]
After deleting the higher-degree prime ideals as above, we obtain
\[
 |\mathbb E_\sigma\chi_{\mathfrak q}(n)|\ll_g\Delta_Q+Q^{-1/3}.
\]
The remaining nonsmooth integers are divisible by some $p^2$ with $p>y$. It follows that
\begin{equation}\label{average}
 \mathbb E_\sigma H_{\chi_{\mathfrak q}}(x)
 =H_f(x,y)+O_g\big((1+X)(\Delta_Q+Q^{-1/3}+1/y)\big).
\end{equation}

\begin{lem}\label{fibremoment}
Let $j$ be a positive representative of a class in $(\Z/g\Z)^\times$ and $\chi=\chi_{\mathfrak q}$. Uniformly in the prescribed pattern we have
\begin{equation}\label{conditionalmoments}
\begin{aligned}
 \mathbb E_\sigma |H_{\chi^j}(x)-H_{\chi^j}(x,y)|^2
    &\ll_g \frac{(\log y)^2}y+(1+X)^2(\Delta_Q+Q^{-1/3}),\\
 \mathbb E_\sigma \abs{\sum_{y<p\le x}\frac{\chi^j(p)}p}^2
    &\ll_g \frac1y+(1+X)^2(\Delta_Q+Q^{-1/3}).
\end{aligned}
\end{equation}
The estimates \eqref{TZform}, \eqref{patterncount}, \eqref{average} and \eqref{conditionalmoments} also hold if the fixed-power restriction on $y$ is replaced by $y=\exp(R-3\log R)\le x$, $R\to\infty$, $R\le Z$. In this case take $\Delta_Q=\exp(-c_g R^3)$.
\end{lem}
\begin{proof}
In the first square the two integers $n,m\le x$ each have a prime divisor above $y$. If such a prime $p$ occurs exactly once in $nm$, the weight $\chi^j(n)\overline{\chi^j(m)}$ varies as $z^j$ or $z^{-j}$ in the $p$-coordinate over $\sigma$ in $\Gal(E_{y,nm}/K)$. This character has order $g\ge3$. Both main terms in \eqref{TZform} vanish on summing over the coordinate, since the possible exceptional character has order at most two. The argument for \eqref{average}, now with $nm\le x^2$, gives an error $O_g(\Delta_Q+Q^{-1/3})$ per pair before multiplication by $1/(nm)$. Summation costs at most $(1+X)^2$. The remaining pairs have total weight at most
\[
 \prod_{p\le y}(1-1/p)^{-2}
 \left\{\prod_{p>y}\left(1+\sum_{l\ge2}\frac{l+1}{p^l}\right)-1\right\}
 \ll\frac{(\log y)^2}{y}.
\]
In the second square all off-diagonal terms have the same cancellation, and the diagonal has weight at most $\sum_{p>y}p^{-2}\ll1/y$. This proves \eqref{conditionalmoments}.

For the additional cutoff, $\log\mathfrak A\ll_g y+Z^2$ by \eqref{conductorparameter}. Here $R^3y=\ee^R\le\log Q$ and $R^3 Z^2\le Z^5=o(\log Q)$. Thus both $\log Q/\log\mathfrak A$ and $\sqrt{\log Q/d_K}$ are $\gg_g R^3$. The size condition for \eqref{TZform} is satisfied and the same relative error argument applies with the new $\Delta_Q$. In \eqref{patterncount} the base extension uses $n=1$, so the exponent there remains $O_g(y)$.
\end{proof}

\subsection{Choice of parameters}
For $x\to\infty$, $x\le(\log Q)^A$, choose $R=X/(2A+2)$ and $y=\ee^R$. Fix $0<\xi<1/4$ and take an integer $k>(1+\xi)(2A+2)$. The construction \eqref{blocklower} gives $|H_f(x,y)|\gg_{g,A} X^{a_g}$. Every extension has $D_\chi(x)=\log X+O_{g,A}(1)$ by Mertens' theorem. Equation \eqref{average} and $|H_\chi(x)|\le1+X$ give the required count, since the fraction of ideals reaching half the mean modulus is at least a constant times $X^{a_g}/(1+X)=Q^{-o(1)}$.

Next suppose $X\sim c ZU_Q$. For a small constant $\epsilon>0$ put
\[
 R=(1-\epsilon)Z,\quad k=\left\lceil (1+2\epsilon)X/R\right\rceil,\quad
 \xi=\epsilon,\quad P=X/k .
\]
Thus $P\asymp Z$, $P+W<R$ and
\[
 k\log k=\left(c\,\frac{1+2\epsilon}{1-\epsilon}+o(1)\right)\log Z .
\]
Since $\epsilon$ can be fixed sufficiently small in terms of $c,\eta$, \eqref{blocklower} and \eqref{average} give an average of modulus $\gg Z^{a_g-c-\eta/2}$ when $c<a_g$. For each extension $D_\chi(x)\ge \log P-O(1)$, so the denominator of $\cR_\chi(x)$ is $O(1+X/P)=Z^{o(1)}$. As above this gives \eqref{lowcount} for $c<a_g$.

For $c\ge a_g$, prescribe $f(p)=1$ for $p\le y$ except at the fixed primes dividing $2g$. The finite Euler product has modulus $\asymp_g R$, so Lemma~\ref{delay} gives $|H_f(x,y)|\gg_g R$ as $X/R\to\infty$. By \eqref{average} a fraction $\gg_g R/(1+X)$ have $|H_\chi(x)|\gg_g R$. Even using the trivial upper bound $1+X$ for the denominator gives $\cR_\chi(x)\gg_g 1/U_Q$, sufficient for \eqref{lowcount}.

\section{An exceptional set for prime tails}\label{sec:primefreq}

We use the method of high moments on boxes of cyclotomic integers from the study of maximal sums of fixed odd order by Dong and Wang \cite[Lemma~9]{DW}. Specifically, one enlarges the set of generators of prime ideals to a box, expands an even moment and tiles the box by complete residue systems. Here we carry this out for prime conductors and all fixed orders $g\ge3$, retaining the full congruence on prime multiplicities. In Section~\ref{sec:orderstats} we choose the moment order in terms of both the rank and the prime interval, and use a separate prime-ideal average for the smaller values of $R$.

\begin{lem}\label{primetail}
Fix $g\ge3$ and $\epsilon>0$. Put $y=(\log Q)^{1+\epsilon}$. Apart from $O_{g,\epsilon}(Q^{1-\nu})$ primes $q\in(Q,2Q]$, with $\nu>0$ depending only on $g,\epsilon$, every order $g$ character modulo $q$ satisfies
\begin{equation}\label{pblock}
 \abs{\sum_{p\in I}\frac{\chi(p)}p}\ll_{g,\epsilon}(\log z)^{-10}
\end{equation}
for each $z=2^j y\le Q^3$, $j\ge0$, and each subinterval $I\subseteq(z,2z]$.
\end{lem}

\begin{proof}
For each $z$ it suffices to use intervals with endpoints on a grid of spacing $z/(\log z)^{12}$, adjoining $2z$. The cost in the sum is $O((\log z)^{-12}+1/z)$ by counting integers. The number of tests over all blocks is $O((\log Q)^{25})$.

First consider $z\le Q^{c_0/2}$ with $d=[\mathbb Q(\zeta_g):\mathbb Q]$ and $c_0=1/(8gd)$, and set $k=\lfloor c_0\log Q/\log z\rfloor$. We will show that the sum of the $2k$th powers on the left of \eqref{pblock}, over these prime conductors and their order $g$ characters, is
\begin{equation}\label{highmoment}
 \ll_g Q(C_g k/z)^k+Q^{1-\nu_0}
\end{equation}
with $\nu_0=1/(2d)$. The small primes in this estimate require counting the fixed-order family itself.

Let $K=\mathbb Q(\zeta_g)$. Each character in question is obtained by reducing at a degree-one prime ideal $\mathfrak q$ of $K$ over $q$. Indeed $q\equiv1\bmod g$ and varying the image of $\zeta_g$ gives all $\ph(g)$ characters of exact order $g$. For $p\in I$ the value $\chi(p)$ is $\rho_p(\mathfrak q)$, where $\rho_p$ is the Hecke character given by the multiplier on $p^{1/g}$ in $K(p^{1/g})/K$. We use the Artin map with arithmetic Frobenius. These characters are unramified off $gp$, and their conductors divide $g^g p^{g-1}\mathcal O_K$ by the discriminant argument in Section~\ref{sec:many}.

Choose a fixed integral basis of $\mathcal O_K$. By pigeonholing elements of an integral box of side $O_g(Q^{1/d})$ modulo $\mathfrak q$, there is a nonzero $\alpha\in\mathfrak q$ with coordinates $O_g(Q^{1/d})$. Hence $(\alpha)=\mathfrak q\mathfrak a$ with $\mathrm N\mathfrak a\ll_g1$. We can ensure $(\mathfrak a,g)=1$ at the expense of a fixed factor in the box size. Indeed, for each of the finitely many initial ideals choose $\beta\in\mathfrak a^{-1}$ outside $\mathfrak p\mathfrak a^{-1}$ for each $\mathfrak p\mid g$, by the Chinese remainder theorem on this fractional ideal. Replace $\alpha$ by $\beta\alpha$ and $\mathfrak a$ by $(\beta)\mathfrak a$. Group the result by the new $\mathfrak a$. For fixed $\mathfrak a$, an $\alpha$ determines at most one $\mathfrak q$.

Set $V_p(\alpha)=\rho_p((\alpha))$ for $\alpha$ coprime to $gp$, and zero otherwise. All $p\in I$ exceed the fixed ideal norms for $Q$ sufficiently large. The moment for each group is bounded above by
\[
 \sum_{\alpha\ {\rm in\ box}}
 \left|\sum_{p\in I}\frac{\overline{\rho_p(\mathfrak a)}}p V_p(\alpha)\right|^{2k}.
\]
Expand into ordered pairs of $k$-tuples. For one pair let $\mathcal P$ be the set of primes occurring, and $e_p$ the multiplicity on the left minus the multiplicity on the right. Each product is periodic on the coefficient lattice modulo
\[
 m=g^g\prod_{p\in\mathcal P}p^g .
\]
It vanishes off the units modulo $m\mathcal O_K$. On the units, with $\rho_{p,v}$ the local components of the Hecke character and uniformizers mapping to arithmetic Frobenius at unramified places, the product formula gives
\[
 \prod_{p\in\mathcal P}\rho_p((\alpha))^{e_p}
 =\prod_{v\mid m}\prod_{p\in\mathcal P}\rho_{p,v}(\alpha)^{-e_p}.
\]
There is no infinite contribution since the characters have finite order and $K$ is totally imaginary. For the reciprocity conventions see \cite[Lectures 27 and 28]{Cheb}.

At each $v\mid p$ with $p\in\mathcal P$, the polynomial $T^g-p$ is Eisenstein over $K_v$, and the extension is totally and tamely ramified of degree $g$ since $p\nmid g$. Local reciprocity maps the local unit group onto inertia, so $\rho_{p,v}$ has order $g$ on units. The factors for other primes are unramified at $v$. We can vary this unit coordinate independently by the Chinese remainder theorem, and the exponents in $m$ suffice by the conductor bound above. The complete average therefore vanishes unless $g\mid e_p$ for every $p$. In particular, tuples with unequal multiplicities on the two sides must still be retained when the multiplicities are congruent modulo $g$.

We have $m\le g^g(2z)^{2gk}$. For $1\le k\le c_0\log Q/\log z$ we have $\log m\le O_g(1)+(1+o(1))(\log Q)/(4d)$, so $m\le Q^{1/(2d)}$ for large $Q$. Tiling by boxes of side $m$ leaves $O_g(mQ^{1-1/d})$ boundary points per tuple. Their total weighted contribution is $O_g(Q^{1-1/(2d)})$ since $\sum_{p\in I}1/p\le1$ for large $z$. The balanced tuples have total absolute weight
\[
 \mathbb E\left|\sum_{p\in I}\frac{U_p}{p}\right|^{2k}
 \le (C k/z)^k
\]
for independent uniform $U_p\in\mu_g$. The equality with the tuple weight follows by orthogonality. The inequality follows by applying the bounded-variable exponential moment bound separately to the real and imaginary parts, integrating the resulting tail $4\exp(-c v^2/\sum p^{-2})$, and using $\sum p^{-2}\ll1/z$. This proves \eqref{highmoment}.

Since $\log z\ge(1+\epsilon)\log_2 Q$, we have $\log(z/(C_g k))\ge c_\epsilon\log z$ for large $Q$, and $k\log z\ge(c_0/2)\log Q$. The factor $(\log z)^{20k}$ in Markov's inequality is $Q^{o(1)}$ uniformly. This gives a power saving.

When $z>Q^{c_0/2}$ take $k=\lceil2\log Q/\log z\rceil=O_g(1)$. Raise the sum to the $k$th power and apply the multiplicative large sieve \cite[Ch.~19]{MV} over all primitive characters of conductor at most $2Q$. The resulting moment is
\[
 \ll (Q^2+(2z)^k)k!\left(\sum_{p\in I}p^{-2}\right)^k\ll_g1
\]
by unique factorization and $z^k\ge Q^2$. Markov's inequality and the grid union bound finish the proof.
\end{proof}

\subsection{From primes to the tail of the harmonic sum}
For any of the remaining characters and $y\le x\le Q^3$, split a nonsmooth integer as $mp$, where $p=P^+(mp)>y$ and $P^+(m)\le p$. Apply \eqref{pblock} for each $m$, with the interval restricted by $P^+(m)\le p\le x/m$. This gives
\begin{align}
 |H_\chi(x)-H_\chi(x,y)|
 &\ll \sum_{z=2^j y\le Q^3}(\log z)^{-10}
       \sum_{P^+(m)\le2z}\frac1m\ll (\log y)^{-8},\label{tailcompare}\\
 D_\chi(x)&=D_\chi(y)+\log(X/R)+O_{g,\epsilon}(R^{-9}).\label{dcompare}
\end{align}
Here $X=\log x$ and $R=\log y$. Each integer is counted once, even when $P^+(m)=p$. By Mertens' product formula the inner sum is $O(\log z)$, so the remaining sum is bounded by $\sum_{j\ge0}(\log y+j\log2)^{-9}\ll(\log y)^{-8}$. For \eqref{dcompare}, summing \eqref{pblock} directly gives
$\sum_{y<p\le x}\chi(p)/p\ll_{g,\epsilon}\sum_{j\ge0}(R+j\log2)^{-10}\ll_{g,\epsilon}R^{-9}$.
The prime estimate in Section~\ref{sec:mean} gives $\sum_{y<p\le x}1/p=\log(X/R)+O(\exp(-c\sqrt R))$. Both estimates use only the block bounds starting at $y$, so they also apply to the variable cutoff in Section~\ref{sec:orderstats}. For $x\ge Q^3$ we have $H_\chi(x)=L(1,\chi)+O(Q/x)$ by periodicity. In that range the bound for $\cR_\chi$ follows directly from \eqref{lineupper} below.

At $x=Q^3$, Lemma~\ref{delay} gives
$L(1,\chi)=F_y(1)+O_{g,\epsilon}(R^{-8})$. Hence for $X\ge R$ the bounds \eqref{tailcompare} and \eqref{delaybd} yield
\begin{equation}\label{normalizedtail}
 \frac{|H_\chi(x)-L(1,\chi)|}{1+X\exp(-D_\chi(x))}
 \ll_{g,\epsilon} R^{-8}+R^{a_g}\exp\{-v\log v+O(v)\},
 \qquad v=\min(X/R,R).
\end{equation}
For $x\le Q^3$ we have used
$R\ee^{-rD_\chi(y)}/(1+R\ee^{-D_\chi(y)})\le R^{1-r}$.
For larger $x$ periodicity alone proves \eqref{normalizedtail}. Also $|F_y(1)|\asymp R\ee^{-D_\chi(y)}$. If $X\sim c ZU_Q$, then $v\log v\sim(c/(1+\epsilon))\log Z$. Take $\epsilon$ small enough that $c/(1+\epsilon)>c-\eta/2$ to deduce \eqref{upcount}. For $c>a_g$ take $c/(1+\epsilon)>a_g$ and use monotonicity of the majorant for large $v$. This proves the last assertion of Theorem~\ref{thlength}.

\section{Polynomial lengths and a neighbourhood of the Burgess threshold}\label{sec:frequency}

\subsection{The point 1 and a uniform exceptional set}

For a primitive character $\chi$ of conductor $q>1$ we first record
\begin{equation}\label{lineupper}
 |L(1,\chi)|\ll_\kappa(\log x)\exp(-D_\chi(x))
 \qquad(x\ge\max(3,q^\kappa)).
\end{equation}
Write $\mathfrak a=(1-\chi(-1))/2$. For $1<\sigma\le2$, Hadamard factorization of the completed $L$-function gives
\[
 \re\frac{L'}{L}(\sigma,\chi)
 =\sum_\rho\frac{\sigma-\re\rho}{|\sigma-\rho|^2}
 -\frac12\log(q/\pi)-\frac12\frac{\Gamma'}{\Gamma}
 \left(\frac{\sigma+\mathfrak a}{2}\right)
 \ge -\tfrac12\log q-O(1).
\]
Here $\rho$ runs through the zeros of the completed function, with multiplicity.
To see that the real constant in its logarithmic derivative vanishes, evaluate at a point on the critical line where the completed function does not vanish. The functional equation makes the real part zero there, and the real parts of the zero terms, which are absolutely summable, cancel under $\rho\mapsto 1-\overline{\rho}$. Integrating from $1$ to $1+1/\log x$ and applying \eqref{ep} gives
\[
 |L(1,\chi)|\ll
 \exp\left(\frac{\log q}{2\log x}\right)(\log x)\exp(-D_\chi(x)).
\]
This proves \eqref{lineupper} even in the presence of a real zero close to $1$.

Write $\kappa_0=\min(\kappa,1)$ and $L_Q=\log Q$. We consider either all primitive characters of conductors in $(Q,2Q]$ or those with cube-free conductor. Fix an integer $k\ge2$ satisfying $\kappa_0 k>2/3$ in the first case or $\kappa_0 k>1/2$ in the second. The two thresholds come from the range of the Burgess parameter in \cite[(1)]{HB}. Section~\ref{sec:li} explains the effect of changing this input. The implied constants may depend on $\kappa,k$ and $B$. Split $(Q^{\kappa_0},Q^3]$ into dyadic blocks $(P,2P]$, using a prefix of the last block if necessary. To control all prefixes at once we first estimate a moment on short subintervals.

Let $I\subseteq(P,2P]$ have length at most $\eta P$, where $P^{-1/k}\le\eta\le1$. Write $a_I(n)$ for the number of ordered $k$-tuples of integers in $I$ with product $n$. We claim that
\begin{equation}\label{intervalenergy}
 \sum_n\frac{a_I(n)^2}{n^2}\ll_k P^{-k}\eta^k(\log P)^{(k-1)^2}.
\end{equation}
Every pair of tuples with equal product can be represented by a $k$ by $k$ matrix $(b_{ij})$ of positive integers whose row products are the first tuple and whose column products are the second. Indeed, for each prime, distribute the exponents in the rows among the columns according to the prescribed column totals. Each matrix determines just one pair, so summing over all such matrices gives an upper bound. As $n>P^k$, their weights satisfy $n^{-2}\le P^{-k}\prod_{i,j}b_{ij}^{-1}$.

View the entries as edges of the complete bipartite graph on the row and column vertices. Mark one entry $b_{ij}\ge P^{1/k}$ in each row. The marked edges form a forest since each row vertex has marked degree one. Extend them to a spanning tree. There are $O_k(1)$ possible markings and trees. Choose the $(k-1)^2$ entries outside the tree first. Each is at most $2P$ and thus costs $O(\log P)$ in reciprocal weight.

Root the tree and process the non-root vertices in order of decreasing depth. At each vertex the only unassigned incident entry is the one on the edge to its parent. Write $b$ for this entry and $A$ for the product of the other incident entries. The condition $Ab\in I$ gives total reciprocal weight $O(1)$ for $b$. If the edge is marked and a choice is possible then $2P/A\ge P^{1/k}$, whence
\[
 \sum_{\substack{Ab\in I\\ b\ge P^{1/k}}}\frac1b
 \le \left(\frac{\eta P}{A}+1\right)\frac AP\ll\eta.
\]
Each bound is uniform in the preceding choices. Multiplying these successive bounds and discarding the condition at the root gives a factor $O_k(\eta^k)$, proving \eqref{intervalenergy}.

Let $\mathcal E$ be any subset of the chosen family, of cardinality $m$. Consider the vectors $(\chi(n))_{n\le H}$ for $\chi\in\mathcal E$, where $H=\lceil(2P)^k\rceil$. For distinct $\chi,\psi$ the product $\chi\overline\psi$ is nonprincipal modulo $d=\operatorname{lcm}(q_\chi,q_\psi)\le4Q^2$, by uniqueness of the inducing primitive character. In the second family $d$ is cube-free. The Burgess bound for nonprincipal characters \cite[(1)]{HB} gives
\[
 \frac1H\left|\sum_{n\le H}\chi(n)\overline{\psi(n)}\right|
 \ll_{\eps,r} H^{-1/r}Q^{(r+1)/(2r^2)+\eps}
 \ll Q^{-\delta}
\]
for some fixed $\delta>0$. Indeed, take $r=3$ in the first family and a fixed $r$ with $(r+1)/(2r)<\kappa_0 k$ in the second, then choose $\eps$ sufficiently small and use $H\ge Q^{\kappa_0 k}$. If $H>d$, remove complete periods first.

Each diagonal entry of the Gram matrix is at most $H$. Bounding its operator norm by the maximum absolute row sum gives, for arbitrary complex coefficients $a_n$,
\[
 \sum_{\chi\in\mathcal E}\left|\sum_{n\le H}a_n\chi(n)\right|^2
 \ll H(1+mQ^{-\delta})\sum_{n\le H}|a_n|^2 .
\]
When $P^k\ge Q^2$, the multiplicative large sieve \cite[Chapter~19]{MV} also gives this estimate without the term $mQ^{-\delta}$. Write $\|\cdot\|_{2k}$ for the norm with counting measure on $\mathcal E$, and put $S_I(\chi)=\sum_{n\in I}\chi(n)/n$. Taking $a_n=a_I(n)/n$ and using \eqref{intervalenergy} gives
\[
 \|S_I\|_{2k}^{2k}
 \ll (1+mQ^{-\delta})\,\eta^k L_Q^{(k-1)^2}.
\]
Let $\mathcal I_j(P)$ be the partition of $(P,2P]$ into $2^j$ equal half-open intervals and take
\[
 J=\left\lceil\frac{(B+1)\log L_Q}{\log 2}\right\rceil .
\]
For $0\le j\le J$ and $Q$ sufficiently large, $\eta=2^{-j}\ge P^{-1/k}$. Bounding the $2k$th power of a maximum by the sum of the $2k$th powers gives
\[
 \left\|\max_{I\in\mathcal I_j(P)}|S_I|\right\|_{2k}
 \ll (1+mQ^{-\delta})^{1/(2k)} L_Q^{(k-1)^2/(2k)} 2^{-j(k-1)/(2k)} .
\]
Every prefix is the disjoint union of at most one interval at each level and a remainder of length at most $2^{-J}P$. The latter contributes $O(2^{-J}+1/P)$ pointwise. Taking differences of prefixes and summing these remainders over the $O(L_Q)$ blocks costs $O_{\kappa,B}(L_Q^{-B})$ for every character.

Put $E(\chi)=\sum_P\sum_{j=0}^J\max_{I\in\mathcal I_j(P)}|S_I(\chi)|$. The triangle inequality and $k\ge2$ give
\[
 \|E\|_{2k}\ll (1+mQ^{-\delta})^{1/(2k)}L_Q^{1+(k-1)^2/(2k)} .
\]
Now choose $\mathcal E$ to consist of the characters with $E(\chi)>L_Q^{-B}$. Then
\[
 m\le L_Q^{2kB}\|E\|_{2k}^{2k}
 \ll (1+mQ^{-\delta}) L_Q^{k^2+2kB+1}.
\]
Since $Q^{-\delta}L_Q^{k^2+2kB+1}=o(1)$, this yields $m\ll L_Q^{k^2+2kB+1}$.
Outside this one set, every subinterval of $(Q^{\kappa_0},Q^3]$ contributes $O(L_Q^{-B})$ to the logarithmic sum. Beyond $\max(x,Q^3)$, periodicity and partial summation give a tail of size $O(Q/\max(x,Q^3))$. Since $x\ge q^\kappa$ implies $x\ge Q^{\kappa_0}$, this proves the approximation to $L(1,\chi)$. The bound for $\cR_\chi(x)$ follows from \eqref{lineupper} since the denominator in the definition of $\cR_\chi(x)$ is at least one.

When $\kappa>1/3$ in the first family, or $\kappa>1/4$ in the second, we may take $r=3$ or a sufficiently large fixed $r$, respectively, so that $\kappa>(r+1)/(4r)$. For $z\ge x\ge q^\kappa$, the same Burgess bound gives
\[
 \frac{|S_\chi(z)|}{z}\ll z^{-1/r}q^{(r+1)/(4r^2)+\eps}
 \ll q^{-\delta'}(x/z)^{1/r}
\]
with $\delta'>0$. Partial summation now gives the assertions without exceptions.

\subsection{A comparison with finitely many forward shifts}

\begin{lem}\label{finiteshift}
Let $f$ be multiplicative with $|f|\le1$ and $f(1)=1$. Put
\[
 A_f(v)=\ee^{-v}\sum_{n\le\exp v}f(n)\qquad(v\in\R).
\]
For all sufficiently large $X$ and all $h\ge\log^2(2X)$, set
$T=1+\log^+(X/h)$ and $J=\lceil CT^3\rceil$. With a suitable absolute constant $C$ we have
\[
 |A_f(X)|\ll T\left(\frac hX+\max_{1\le j\le J}|A_f(X+jh)|\right).
\]
The implied constant is absolute.
\end{lem}

\begin{proof}
We adapt the simultaneous oscillation argument of Soundararajan \cite[Theorem~2.1]{Sound}. Our multiplier will yield an infinite series of forward shifts. A square mean estimate for its coefficients allows us to retain only the first $J$ shifts.

Put $P=C_*h$ and $V=PT^2$, where $C_*$ is a sufficiently large absolute constant. If $V\ge X$, the result follows from $|A_f|\le1$. Indeed, either $h\ge X$ or $\ee^{T-1}=X/h\le C_*T^2$, which bounds $T$ in terms of $C_*$ and gives $hT/X\gg1$. Henceforth $V<X$. Since $P\ge C_*\log^2(2X)$, we can require
\[
 X^3\exp(-c\sqrt{P/2})\ll X^{-10}
\]
for the absolute constant $c>0$ in the prime number theorem used below. We shall impose one more absolute lower bound on $C_*$.

\smallskip
\noindent\emph{Odd Euler factors.}
For $\re s>0$ write
\[
 F(1+s)=\sum_{n\ge1}\frac{f(n)}{n^{1+s}}=E_2(s)G(s),\qquad
 E_p(s)=\sum_{j\ge0}\frac{f(p^j)}{p^{j(1+s)}},\qquad
 G(s)=\prod_{p>2}E_p(s).
\]
Both $E_2$ and $E_2'$ are bounded on $\re s\ge0$. We keep this factor separate since it may vanish on the boundary. For odd $p$ one has $|E_p(s)-1|\le 1/(p-1)$ there, and hence
$\log E_p(s)=f(p)p^{-1-s}+O(p^{-2})$. Write
\[
 -\frac{G'}G(s)=\sum_{d\ge1}\frac{\Lambda_G(d)}{d^{1+s}}.
\]
These coefficients are supported on odd prime powers, with $\Lambda_G(p)=f(p)\log p$ for $p>2$ and
\[
 |\Lambda_G(p^j)|\le (2^j-1)\log p,\qquad
 \sum_{p>2}\sum_{j\ge2}\frac{|\Lambda_G(p^j)|}{p^j}\ll1 .
\]
Indeed, for $g(z)=\sum_{j\ge0}f(p^j)z^j$ the absolute coefficients of $zg'(z)/g(z)$ are majorized by those of
\[
 \frac{z}{(1-z)^2}\frac{1-z}{1-2z}
 =\sum_{j\ge1}(2^j-1)z^j ,
\]
by expanding $1/g$ as a geometric series in $1-g$. The sum over $j\ge2$ at each $p$ therefore costs $O((\log p)/p^2)$. For every interval $I$ of length one and $Y\ge1$ it follows that
\begin{equation}\label{oddlocal}
 \int_I\left|\frac{G'}G(1/Y+it)\right|^2\dd t\ll Y .
\end{equation}
The higher powers give a bounded function, and the Gaussian argument for \eqref{loc} applies to the prime terms since $|\Lambda_G(p)|\le\log p$.

\smallskip
\noindent\emph{Covering the large values at successive levels.}
For $s=1/Y+it$, $V\le Y\le X$, set
\[
 \mathcal K_P(s)=\prod_{2<p\le\exp P}E_p(s),
 \qquad r(Y,t)=\log\left|\frac{G(s)}{\mathcal K_P(s)}\right|.
\]
The local expansion above and the partial summation used in \eqref{ep} give
\[
 r(Y,t)=\re\sum_{\exp P<p\le\exp Y}\frac{f(p)p^{-it}}p+O(1)
 \le \log(X/P)+O(1)\le T+O(1).
\]
Fix a sufficiently large absolute integer $\ell_0$. For each integer $\ell\ge\ell_0$ choose a maximal subset $\mathcal T_\ell$ of
\[
 \{t\in[-X^2,X^2]:r(Y,t)>\ell\text{ for some }V\le Y\le X\}
\]
with mutual distances $>1/V$. Only finitely many of these sets are nonempty. We claim that
\begin{equation}\label{levelsize}
 |\mathcal T_\ell|\ll T^2/\ell^2
\end{equation}
with an absolute implied constant independent of $C_*$.

Write $t_1,\ldots,t_n$ for the points of a nonempty set and $Y_j$ for corresponding choices of $Y$. By spacing, $n\le 1+2X^2V\ll X^3$. Let
\[
 b_j=\sum_{\exp P<p\le\exp V}\frac{f(p)p^{-it_j}}p,
 \qquad b_j^{\prime}=\sum_{\exp V<p\le\exp Y_j}\frac{f(p)p^{-it_j}}p .
\]
Then $\re(b_j+b_j^{\prime})\ge\ell/2$. In the space of prime-indexed vectors with weights $1/p$, we use the bound
\[
 \sum_{j=1}^n|\langle a,u_j\rangle|^2
 \le \norm{a}^2\max_j\sum_{k=1}^n|\langle u_j,u_k\rangle|.
\]
This follows by bounding the operator norm of the Gram matrix by its maximum absolute row sum.

For $b_j^{\prime}$ take $a(p)=f(p)$ on $\exp V<p\le\exp X$ and $u_j(p)=p^{it_j}\ind_{p\le\exp Y_j}$ on this range. Their squared norms are $O(T)$. For $j\ne k$ write $\delta=t_j-t_k$ and $Y'=\min(Y_j,Y_k)$. The prime number theorem gives
\[
 \langle u_j,u_k\rangle
 =\int_V^{Y'}\ee^{i\delta v}\frac{\dd v}v+O(X^{-10})
 \ll \frac1{V|\delta|}+X^{-10}.
\]
Indeed the error in partial summation is $O((1+X|\delta|)\exp(-c\sqrt V))$, and $|\delta|\le 2X^2$. The off-diagonal row sums are $O(\log(2n))$ by spacing. We conclude that
\[
 \norm{b^{\prime}}_2^2\ll T(T+\log(2n)).
\]

For the shorter range partition $(P,V]$ into intervals $(U,U']$ with $U=2^jP<V$ and $U'=\min(2U,V)$. Fix a real smooth function $\phi$ supported in $(1/2,3)$ and identically one on $[1,2]$. On each interval use
\[
 a(p)=f(p)\ind_{U<\log p\le U'},\qquad
 u_j(p)=\phi((\log p)/U)p^{it_j}.
\]
The sharp endpoints occur only in $a$, which has squared norm $O(1)$. The prime number theorem and two integrations by parts give, for $\delta=t_j-t_k$,
\begin{align*}
 \langle u_j,u_k\rangle
 &=\int_{1/2}^{3}\phi(v)^2\ee^{iU\delta v}\frac{\dd v}v+O(X^{-10})\\
 &\ll (1+U|\delta|)^{-2}+X^{-10}.
\end{align*}
The error is uniform since $U/2\ge P/2$ and $|\delta|\le2X^2$. Each absolute row sum is
$\ll1+\sum_{m\ge1}(1+mU/V)^{-2}+nX^{-10}\ll1+V/U$.
The triangle inequality over the intervals now yields
\[
 \norm{b}_2\ll\sum_{\substack{U=2^jP<V\\j\ge0}}\sqrt{V/U}
 \ll\sqrt{V/P}=T .
\]
Consequently $n\ell^2\ll T^2+T\log(2n)\ll T^2+T\sqrt n$, which gives \eqref{levelsize} since $\ell\ge1$. Maximality ensures that the intervals of radius $1/V$ about the selected points cover the set at each level.

\smallskip
\noindent\emph{The multiplier and its coefficients.}
Form the multiset $\mathcal T$ consisting of $0$ and all the $\mathcal T_\ell$, retaining repetitions across levels. By \eqref{levelsize} there is an absolute $C_2$ such that
\[
 1\le N=|\mathcal T|=1+\sum_{\ell\ge\ell_0}|\mathcal T_\ell|\le C_2T^2.
\]
Require also $C_*\ge 100(1+C_2)$. Set $\alpha=1-1/N$ and define
\[
 B(z)=\prod_{\tau\in\mathcal T}
 \frac{1-z\ee^{-ih\tau}}{1-\alpha z\ee^{-ih\tau}}.
\]
On $|z|\le R_0=1+1/(2N)$ each factor has modulus at most $(1+R_0)/(1+\alpha R_0)\le 1+O(1/N)$. Indeed, squaring on the boundary shows that the maximum occurs at $z\ee^{-ih\tau}=-R_0$ since $\alpha R_0^2\le1$. Thus $|B|\ll1$ throughout the disk. Write $B(z)^2=\sum_{j\ge0}c_jz^j$. Parseval's identity on the circle of radius $R_0$ yields
\[
 c_0=1,\qquad \sum_{j\ge0}|c_j|^2R_0^{2j}\ll1 .
\]
Consequently, for $a=0,1$ and each integer $K\ge0$,
\begin{equation}\label{coefftail}
 \sum_{j>K}j^a|c_j|
 \ll R_0^{-K/2}\left(\sum_{j\ge1}j^{2a}R_0^{-j}\right)^{1/2}
 \ll N^{a+1/2}R_0^{-K/2}.
\end{equation}
Here we used Cauchy's inequality and $\log R_0\ge1/(3N)$. In particular $\sum_{j\ge0}|c_j|\ll\sqrt N$. Since $N\le C_2T^2$, taking $C\ge6C_2$ in $J=\lceil CT^3\rceil$ gives $R_0^{-J/2}\le\ee^{-T}\le h/X$.

For $s=1/Y+it$ with $V\le Y\le X$ let $M(s)=B(\ee^{hs})$. Since $\ee^{h/Y}\le1+2/(C_*T^2)\le1+1/(4N)$, we have $|M|\ll1$ and $|M'|\ll hN$ by the same disk bound. If $|t-\tau|\le1/V$, then
\[
 \left|\frac{1-\ee^{h(s-i\tau)}}{1-\alpha\ee^{h(s-i\tau)}}\right|
 \le 6Nh/V\le6C_2/C_*\le\ee^{-2}.
\]
In fact the numerator is at most $3h/V$ and the denominator at least $1/(2N)$.

Suppose $|t|\le X^2$ and put $r=r(Y,t)$. If $r>\ell_0$, each integer level $\ell_0\le\ell<r$ supplies a factor bounded in modulus by $\ee^{-2}$, even if several centres give the same phase. The remaining factors together cost $O(1)$. Thus $|M(s)|\ll\exp(-2\max(0,r-\ell_0))$. The definition of $r$ and Mertens' theorem give
\begin{equation}\label{damping}
 |M(s)G(s)|\ll |\mathcal K_P(s)|\ll P
 \qquad (|t|\le X^2,\ V\le Y\le X).
\end{equation}

\smallskip
\noindent\emph{Applying the multiplier twice.}
Keep $A_f(v)=0$ for $v<0$, and define on the entire real line
\[
 D^*(v)=\sum_{j\ge0}c_j A_f(v+jh).
\]
The series converges uniformly since $|A_f|\le1$. For $\re s=1/Y$ with $V\le Y\le X$ we have
\[
 \int_\R D^*(v)\ee^{-sv}\dd v=M(s)^2 T_1(s),\qquad
 T_1(s)=\frac{F(1+s)}{1+s}=\frac{E_2(s)G(s)}{1+s}.
\]
The substitution $u=v+jh$ gives the factor $\ee^{jhs}$. The transforms and their first derivatives converge absolutely since $\ee^{h/Y}<R_0$ and $\sum_{j\ge0}(1+j)|c_j|\ee^{jh/Y}<\infty$. The same estimate justifies summing the weighted $L^2$ norms of the translates, with or without a factor $v$.

In the following integrals in $t$ we use $s=1/Y+it$. The quotient $\mathcal K_P(s)/(1+s)$ is the Laplace transform of
\[
 A_P^*(v)=\ee^{-v}\sum_{\substack{n\le\exp v\\2\nmid n,\ P^+(n)\le\exp P}}f(n)
 \qquad(v\ge0).
\]
We have $|A_P^*(v)|\le\ee^{-v}\Psi(\ee^v,\ee^P)\le1$. Thus Plancherel's theorem gives
\begin{equation}\label{shiftfirst}
 \frac1{2\pi}\int_\R\left|\frac{\mathcal K_P(s)}{1+s}\right|^2\dd t
 \le\int_0^\infty \ee^{-v}\Psi(\ee^v,\ee^P)\dd v
 =\prod_{p\le\exp P}(1-1/p)^{-1}\ll P.
\end{equation}
On $|t|\le X^2$ we apply \eqref{damping} and $|E_2|\ll1$, and elsewhere we use $|G(s)|\le\zeta(1+1/Y)\ll Y$. It follows from \eqref{shiftfirst} that
\begin{equation}\label{shiftmass}
 \int_\R |MT_1|^2\dd t\ll P+Y^2/X^2\ll P .
\end{equation}
To estimate the derivative, write
\[
 T_1'(s)=\frac{G(s)}{1+s}\left(E_2'(s)+E_2(s)
 \left(\frac{G'}G(s)-\frac1{1+s}\right)\right).
\]
The factor $MG/(1+s)$ is $\ll P/(1+|t|)$ on $|t|\le X^2$ by \eqref{damping}, and $\ll Y/|t|$ elsewhere. Since $E_2$ and $E_2'$ are bounded, summing \eqref{oddlocal} over unit intervals with the squares of these weights yields
\begin{equation}\label{derivbound}
 \int_\R |M T_1'|^2\dd t\ll YP^2+Y^3/X^2\ll YP^2 .
\end{equation}

The second application of $M$ ensures that a factor $M$ remains when we differentiate the multiplier. Since $|M'|\ll hN\ll V$, \eqref{shiftmass} and \eqref{derivbound} give
\begin{align*}
 \int_\R v^2 |D^*(v)|^2\ee^{-2v/Y}\dd v
 &=\frac1{2\pi}\int_\R |(M^2T_1)'|^2\dd t\\
 &\ll\int_\R |M T_1'|^2\dd t
     +V^2\int_\R |MT_1|^2\dd t
 \ll YP^2+V^2P .
\end{align*}
Cauchy's inequality now gives
\[
 \int_{Y/2}^Y |D^*(v)|\dd v\ll P+V\sqrt{P/Y}.
\]
On the initial interval we apply \eqref{shiftmass} with $Y=V$ and $|M|\ll1$ to obtain
\[
 \int_{-\infty}^V |D^*(v)|\dd v
 \le \left(\int_{-\infty}^V\ee^{2v/V}\dd v\right)^{1/2}
     \left(\int_\R |D^*(v)|^2\ee^{-2v/V}\dd v\right)^{1/2}
 \ll \sqrt{VP}.
\]
Take $Y=X,X/2,\ldots$ down to the last value at least $V$. There are $O(1+\log(X/V))=O(T)$ such intervals and the terms $V\sqrt{P/Y}$ sum to $O(\sqrt{VP})$. Together these estimates give
\begin{equation}\label{filteredmass}
 \int_{-\infty}^X |D^*(v)|\dd v\ll TP+\sqrt{VP}\ll hT .
\end{equation}

\smallskip
\noindent\emph{Recovering the value at $X$.}
Let $\nu_2(n)$ denote the exponent of $2$ in $n$. Comparing the coefficients in $(-G'/G)F(1+s)=-E_2G'$ gives
\[
 \sum_{d\mid n}\Lambda_G(d)f(n/d)
 = f(n)(\log n-\nu_2(n)\log2).
\]
For $v\ge0$, put $R(v)=(\log2)\ee^{-v}\sum_{n\le\exp v}f(n)\nu_2(n)$. Then $|R(v)|\le(\log2)\sum_{a\ge1}2^{-a}=\log2$. Summing the identity and accounting for $v-\log n$ by integration yields
\[
 v A_f(v)
 =\sum_{d\ge1}\frac{\Lambda_G(d)}d A_f(v-\log d)
 +\int_{-\infty}^v\ee^{-(v-u)}A_f(u)\dd u+R(v).
\]
Multiply this identity at $v=X+jh$ by $c_j$ and sum. The contribution of $R$ is $O(\sqrt N)$ by \eqref{coefftail}. Thus
\begin{align*}
 X D^*(X)
 &=\sum_{d\ge1}\frac{\Lambda_G(d)}d D^*(X-\log d)
   +\int_{-\infty}^X\ee^{-(X-u)}D^*(u)\dd u\\
 &\quad -h\sum_{j\ge1}j c_j A_f(X+jh)+O(\sqrt N).
\end{align*}
All rearrangements are absolute since $\sum_{d\le\exp v}|\Lambda_G(d)|/d\ll1+v$ for $v\ge0$ and $\sum(1+j)|c_j|<\infty$. In particular the translated functions in the integral are retained also for $u<0$. The integral is $O(hT)$ by \eqref{filteredmass}.

Since $|D^*|\ll\sqrt N$, the terms $d=p^a$ with $a\ge2$ contribute $O(\sqrt N)$ in total. The primes with $\log p\le W=C_1\log^2(2X)$ contribute $O(\sqrt N W)\ll hT$, where $C_1$ is a sufficiently large absolute constant. On $(W,\infty)$ take consecutive intervals $I$ of length $\Delta=X^{-3}$. The prime number theorem gives
\[
 \sum_{\log p\in I}\frac{\log p}{p}\ll \Delta+\exp(-c\sqrt W)\ll\Delta .
\]
For $U\ge0$ the total variation of $A_f$ on $(-\infty,U]$ is $O(1+U)$, since its jumps have moduli at most $1/n$ at $\log n$ and its derivative between jumps is $-A_f$. Hence \eqref{coefftail} gives
\[
 \operatorname{Var}_{(-\infty,X]}D^*
 \ll\sum_{j\ge0}|c_j|(1+X+jh)
 \ll\sqrt N(1+X)+hN^{3/2}\ll TX ,
\]
using $hN\ll V<X$. The supremum of $|D^*|$ on the reflected interval $X-I$ is at most its average plus its variation there. Multiplying by the prime weight on $I$ and summing, we find that the remaining prime contribution is
\[
 \ll \int_{-\infty}^X|D^*(u)|\dd u+\Delta TX\ll hT .
\]

Finally put $E=\max_{1\le j\le J}|A_f(X+jh)|$. Splitting at $J$ in \eqref{coefftail} and using $|A_f|\le1$ beyond $J$ gives, for $a=0,1$,
\[
 \sum_{j\ge1}j^a|c_j A_f(X+jh)|\ll N^{a+1/2}(E+h/X).
\]
Use $a=1$ in the identity for $XD^*(X)$ and $a=0$ to bound $|D^*(X)-A_f(X)|$, recalling $c_0=1$. Since $hN\ll X$ and $\sqrt N\ll T$, we obtain
\[
 |A_f(X)|\ll \frac{hT}X+
 \left(\sqrt N+\frac{hN^{3/2}}X\right)\left(E+\frac hX\right)
 \ll T\left(E+\frac hX\right).\qedhere
\]
\end{proof}

\subsection{Application at the Burgess threshold}

Let $q$ be a sufficiently large prime and $\chi$ a nonprincipal character modulo $q$. Put
\[
 L=\log q,\qquad w=\log L,\qquad
 h_0=\sqrt{2L(w-\log w)},\qquad x_0=q^{1/4}\exp(h_0/2).
\]
Trevi\~no's Burgess bound \cite[Corollary 1]{Trev} holds for $q\ge10^7$ and all positive integers $m,N$ with the same constant,
\[
 |S_\chi(N)|\le 2.74 N^{1-1/m}q^{(m+1)/(4m^2)}L^{1/m}.
\]
Take $m=\lceil L/h_0\rceil$ and $N=\lfloor z\rfloor$. At $z=x_0$ the logarithm of the bound for $|S_\chi(z)|/z$ is at most
\[
 \log 2.74+\frac{L}{4}\left(\frac1m-\frac{h_0}L\right)^2
       -\frac{h_0^2}{4L}+\frac wm
 =-\frac{w-\log w}{2}+O(1).
\]
Indeed $|1/m-h_0/L|\le h_0^2/L^2$ and $wh_0/L=o(1)$. Exponentiating gives $O(\sqrt{w/L})=O(h_0/L)$. Keeping the decay in $z$ and integrating by parts gives, for $z\ge x_0$,
\begin{equation}\label{above}
 \frac{|S_\chi(z)|}{z}\ll\frac{h_0}L(x_0/z)^{1/m},\qquad
 |H_\chi(z)-L(1,\chi)|\ll(1+m)\frac{h_0}L\ll1 .
\end{equation}

Take $h\ge h_0$ and write $T=1+\log^+(L/h)$. Suppose $\max(3,q^{1/4}\ee^{-h/2})\le x<x_0$. We claim that
\[
 \frac{|S_\chi(x)|}x\ll\frac{hT}L .
\]
For $h\ge L/8$ this is trivial. Otherwise $X=\log x\asymp L$, $h\ge\log^2(2X)$ and $1+\log^+(X/h)\le T$ for large $q$. As $\log(x_0/x)\le h$, every $x\ee^{jh}$ with $j\ge1$ lies in the range of \eqref{above}. Lemma~\ref{finiteshift} applied to $f=\chi$ therefore gives
\[
 \frac{|S_\chi(x)|}x=|A_\chi(X)|\ll T(h/X+h_0/L)\ll hT/L .
\]

For $x<x_0$ this bound holds with the same $h$ throughout $[x,x_0]$. By Abel summation and \eqref{above},
\begin{align*}
 |H_\chi(x)-L(1,\chi)|
 &\le |H_\chi(x_0)-L(1,\chi)|+
 \frac{|S_\chi(x)|}x+\frac{|S_\chi(x_0)|}{x_0}
 +\int_x^{x_0}\frac{|S_\chi(z)|}{z^2}\dd z\\
 &\ll 1+\big(1+\log(x_0/x)\big)\frac{hT}L
 \ll \frac{h^2T}L .
\end{align*}
For $x\ge x_0$ both estimates follow directly from \eqref{above}, as $h^2T/L\gg1$. This proves \eqref{edge} and completes the proof of Theorem~\ref{thburg}.

\subsection{Consequences of a bound for general moduli}\label{sec:li}

We record separately what follows from Li's preprint \cite[Theorem~1.1]{Li}. The input for a nonprincipal character $\psi$ modulo $d$ of conductor $f$, with $0<\eps\le1$, is
\[
 \left|\sum_{n\le M}\psi(n)\right|\ll M d^{-c\eps^2}
 \qquad(M\ge f^{1/4}d^\eps)
\]
with absolute constants. In the Gram matrix argument above, $Q<d\le4Q^2$ and $f\le d$. If $k\kappa_0>1/2$, choose $0<2\eps<k\kappa_0-1/2$ with $\eps\le1$. Then $H\ge Q^{k\kappa_0}\ge d^{1/4+\eps}$ for large $Q$, so the off-diagonal estimate holds for all conductors. The rest of the exceptional set argument is unchanged.

For a single primitive character and $\kappa>1/4$, choose a fixed $0<\eps<\min(1,\kappa-1/4)$. The input gives a power saving in $|S_\chi(z)|/z$ for $q^\kappa\le z\le q^3$. Partial summation costs $O(\log q)$, and periodicity bounds the logarithmic tail beyond $z\ge q^3$ by $O(q/z)$. Together with \eqref{lineupper} this removes the exceptional set.

Finally let $q$ be arbitrary and $\chi$ nonprincipal modulo $q$. Take
\[
 h_1=2K\sqrt{Lw},\qquad x_1=q^{1/4}\ee^{h_1/2},
 \qquad \eps=\tfrac12 K\sqrt{w/L}.
\]
For large $q$ and $z\ge x_1$, $\lfloor z\rfloor\ge q^{1/4+\eps}$. With a sufficiently large absolute $K$ the bound is $|S_\chi(z)|/z\ll L^{-90}$. Integrating up to $q^3$ and using periodicity thereafter gives $|H_\chi(z)-L(1,\chi)|\ll L^{-89}$ throughout $z\ge x_1$. For $h\ge h_1$, the argument following \eqref{above} now gives \eqref{edge} with $x_1$ in place of $x_0$ in the proof.

\section{The comparison at 1 for simultaneous large sums}\label{sec:refinement}

We prove Theorem~\ref{strongL}, sharpening Corollary~\ref{three}. We use $L=\log q$, $R_\chi=M(\chi)/\sqrt q$ and the notation $D_t(Y)$ of Section~\ref{sec:even}. When $R_\chi\gg L$ the loss stays bounded, recovering \cite[Corollary~1.2]{GM}.

\subsection{Removing the additive phase}
By Corollary~\ref{three}, $\chi$ is odd. Its proof gives a frequency $t_0$ with $|t_0|<1$ and $D_{t_0}(L)\ll_{c,\kappa}1$ before distinguishing between real and nonreal characters. Hence any minimizer $t$ on $[-1,1]$ satisfies $d^2=D_t(L)\le D_{t_0}(L)\ll_{c,\kappa}1$. As in Lemma~\ref{conv}, write $\chi=n^{it}*k_t$. Then
\[
 B=\sum_{a\le q}\frac{|k_t(a)|}{a}\le\exp(O_{c,\kappa}(\sqrt{\log L})),\qquad
 \sum_{a\le q}\frac{|k_t(a)|^2}{a}\ll_{c,\kappa}1.
\]
The second estimate follows by the Euler product and $\sum_{p\le q}|k_t(p)|^2/p\le2d^2$. We claim uniformly in $\alpha$ that
\begin{equation}\label{phasebound}
 \abs{\sum_{n\le q}\frac{\chi(n)e(n\alpha)}n}
 \le 2\cH_\chi(q)+O_{c,\kappa}(B\log L).
\end{equation}
Split $n=ab$ by the convolution. If $\|a\alpha\|_{\R/\Z}>L^{-40}$ the $b$-sum is $O(\log L)$ by summing trivially to $1/\|a\alpha\|_{\R/\Z}$ and using partial summation thereafter. Any set of $a$ with reciprocal mass $\ll L^{-3}$ costs $O_{c,\kappa}(1)$ by Cauchy's inequality and the trivial $O(L)$ bound for the inner sum.

If no $m\le L^8$ satisfies $\|m\alpha\|_{\R/\Z}\le L^{-32}$, the remaining $a$ start above $L^8$ and are spaced by at least $L^8$. Their reciprocal mass is $O(L^{-7})$. Otherwise write $\alpha=b_0/m+\beta$ in reduced form with $m\le L^8$ and $|\beta|\le L^{-32}/m$. Set $A=1/(2m|\beta|)$ and $N=\min(q,1/|\beta|)$, using infinity if needed. For $a\le A$ with $m\nmid a$ the inner sum is $O(\log(2m))$ since $\|a\alpha\|_{\R/\Z}\ge1/(2m)$. For $m\mid a$ and $a\le A$ it is
$\sum_{b\le N/a} b^{it-1}+O(1)$ by removing the phase through $N/a$ and using the geometric sum bound afterwards.

For $a>A$ split into dyadic intervals $(D,2D]$, $D\ge A$, and set $\eps_0=L^{-40}$. Within each residue class modulo $m$ the lifted progression of phases has step $m|\beta|$ in absolute value and spans $O(D|\beta|)$. Hence the number with $\|a\alpha\|_{\R/\Z}\le\eps_0$ is
$\ll (1+D|\beta|)(m+\eps_0/|\beta|)$.
Dividing by $D$ gives $O(m^2|\beta|+m\eps_0)\ll L^{-24}$. Summing over $O(L)$ intervals gives negligible reciprocal mass. All other large $a$ cost $O(B\log L)$. Extend the main sum over $m\mid a$ up to $a\le N$ at cost $O(B\log(2m))$, since $N/A\le2m$ when $\beta\ne0$.

Finally $(k_t\ind_{m\mid\,\cdot})*n^{it}=\chi*u_m$, where
\[
 \sum_{n\ge1}\frac{u_m(n)}{n^s}
  =\prod_{p^j\parallel m}\frac{k_t(p^j)p^{-js}}{1-p^{it-s}} .
\]
This follows by summing the geometric tail of each $k_t$ factor at primes dividing $m$. The absolute mass of $u_m$ at $1$ is at most $\prod_{p^j\parallel m}2/(p^{j-1}(p-1))\le2$. The main sum is therefore bounded by $2\cH_\chi(q)$, proving \eqref{phasebound}. P\'olya's formula and the assumed threshold now give $R_\chi\ll_{c,\kappa}\cH_\chi(q)$.

\subsection{Recovering the maximum on the real axis}
Let $\mathcal A=\cA_\chi(q)$ and $Y_0=L/(1+|t|L)$. By \eqref{convolution} we may assume $|t|\le1/2$, so $Y_0\ge1$. Removing $p^{-it}$ up to $\exp Y_0$ costs $O(1)$ in the distance sum. Hence $Y_0\ll_{c,\kappa}\mathcal A$ by \eqref{ep}. For $1\le Y\le L$ and $|v|\le1$,
\[
 |T_0(1/Y+iv)|\asymp Y^2\ee^{-D_v(Y)}/(1+|v|Y).
\]
If $|v|\ge |t|/2$ this is $\ll YY_0$. Otherwise put $z_p=\chi(p)p^{-it}$. Replacing $z_p$ by $1$ in $D_0(Y)-D_v(Y)$ leaves a difference of cosine sums of size $O(1)$ by Lemma~\ref{period}, since $|t-v|\asymp|t|$. The cost of replacing it is at most
\[
 \left(\sum_{p\le\ee^Y}\frac{|z_p-1|^2}p\right)^{1/2}
 \left(\sum_{p\le\ee^Y}\frac{|p^{-iv}-1|^2}p\right)^{1/2}
 \ll d\sqrt{1+\log(1+|v|Y)}.
\]
The denominator $1+|v|Y$ absorbs the exponential of this error with a constant depending on $d$. Hence $|T_0|\ll_{c,\kappa}Y\mathcal A$. For $|v|>1$ use $O(Y/|v|)$. Lemma~\ref{transfer} at every scale up to $L$ gives $\cH_\chi(q)\ll_{c,\kappa}\mathcal A$ since $\mathcal A\gg1$. The reverse estimate $\mathcal A\ll R_\chi$ is \eqref{fejer} integrated along the positive real axis.

\subsection{The remaining loss}
For a real character the second assertion follows from \cite[Proposition 1.1]{GM}. For a nonreal character write $a=\log(L/Y_0)$ and $z_p=\chi(p)p^{-it}$. In maximizing $|L(1+1/Y,\chi)|$ over $1\le Y\le L$, we may restrict to $Y\ge Y_0$ up to a bounded factor, since the value at $Y_0$ is $\gg_{c,\kappa}Y_0$. By \eqref{ep} and \cite[(4.3)]{GM},
\begin{equation}\label{tailphase}
 \log\frac{R_\chi}{|L(1,\chi)|}
 =\max_{Y_0\le Y\le L}
 \sum_{\ee^Y<p\le q}\frac{\operatorname{Im}(z_p)\sin(t\log p)}p+O_{c,\kappa}(1).
\end{equation}
Indeed the logarithm of the quotient at $Y$ is $-\sum_{\ee^Y<p\le q}\re\chi(p)/p+O(1)$. If $t=0$, then $Y_0=L$ and the sum is empty. Otherwise, by Lemma~\ref{period},
\[
 \sum_{\ee^Y<p\le q}\frac{\cos(t\log p)}p
 =\log\frac{\min(L,1/|t|)}{\min(Y,1/|t|)}+O(1)=O(1),
\]
since $Y\ge Y_0\ge\tfrac12\min(L,1/|t|)$. Replacing $\re z_p$ by $1$ in the cosine term costs at most $d^2$. Also
\[
 2\sum_{p\le q}\frac{\sin^2(t\log p)}p=a+O(1),\qquad
 \sum_{p\le q}\frac{(\operatorname{Im}z_p)^2}p\le2d^2.
\]
Consequently \eqref{tailphase} is at most $d\sqrt a+O_{c,\kappa}(1)$. Applying the same cosine expansion on the initial interval gives
$\log|L(1+1/Y,\chi)|\le\log Y_0+d\sqrt a+O_{c,\kappa}(1)$ for $Y\ge Y_0$. Hence $a\le\log(e+L/R_\chi)+d\sqrt a+O_{c,\kappa}(1)$. Solving this quadratic inequality for $\sqrt a$ completes the proof of Theorem~\ref{strongL}.

\section{Order statistics and the critical length}\label{sec:orderstats}

We prove Theorem~\ref{stats} and Corollary~\ref{freqratio}. Throughout, $g$ and the parity are fixed. Write $J=J(R)$ and $N=N(R)$, and put
\[
 X=\log x,\qquad R_-=R-3\log R,\qquad R_+=R+40\log R,
 \qquad y_\pm=\ee^{R_\pm},\qquad u_\pm=X/R_\pm .
\]
For \eqref{orderineq} we assume $u=X/R\to\infty$ with $u\log u\le A\log R$. Then $u_\pm\log u_\pm\ll_A\log R$ as well. Since $\Phi_g'(v)=b_g(v)\ll_g\log v$ for large $v$,
\[
 A_g(R_\pm,u_\pm)
 =A_g(R,u)+O_g\left((1+u\log u)\frac{\log R}R\right)
 =A_g(R,u)+o(1),\qquad \log u_\pm=\log u+o(1).
\]
Since $b_g(u_\pm)\sim b_g(u)\sim\log u$, these estimates give
\[
 \mathcal T_g(R_\pm,u_\pm)=(1+o(1))\mathcal T_g(R,u)
\]
however slowly $u$ tends to infinity. In the proof of \eqref{orderineq}, $C$ may increase from line to line and depends only on $g,A$.

\subsection{Exceptional primes at a prescribed rank}

For all $R\to\infty$ with $R\le Z$ we claim that \eqref{pblock} holds starting at $y_+$ with implied constant depending only on $g$, apart from $o(J)$ exceptional primes. Note that $J\ge Q^{1-1/Z}/\log Q$ and $J\le N$. Use the grid of Lemma~\ref{primetail}, with $O((\log z)^{24})$ tests per block and $\exp(O(Z))$ tests in all.

First suppose $s_R\ge Z$. For $y_+\le z\le Q^{c_0/2}$ use the proof of Lemma~\ref{primetail} with
\[
 k=\left\lfloor\min\left(\frac{c_0\log Q}{\log z},
                         \frac{z}{(\log z)^{22}}\right)\right\rfloor .
\]
The box argument for \eqref{highmoment} is valid for this smaller $k$. After Markov's inequality the contribution per test is at most a constant times
\[
 Q\left(\frac{C_g k(\log z)^{20}}{z}\right)^k+Q^{1-\nu_0/2},
\]
since $k\log_2 z=o(\log Q)$ uniformly. Every fixed power saving suffices even after summation over the tests.

For $z\le(\log Q)^2$, the first entry in the minimum is $\gg_g\ee^Z/Z$, and the second is $\gg \ee^R R^{18}$ by monotonicity of $z/(\log z)^{22}$. Hence $k\gg_g\ee^R/R$ and the bracket is $\ll_g(\log z)^{-2}$. After summing these contributions and dividing by $J$, the logarithm of the resulting bound is at most
\[
 O(Z)-(c_g\log R-1)\ee^R/R\longrightarrow-\infty .
\]
Here we used $s_R\ge Z$. For $(\log Q)^2<z\le Q^{c_0/2}$ the first entry is the smaller one. The bracket is $\ll_g z^{-1/3}$ since $\log Q\le\sqrt z$, and $k\log z\ge(c_0/2)\log Q$. For $z>Q^{c_0/2}$ apply the large sieve as in Lemma~\ref{primetail}. These two power savings for $z>(\log Q)^2$ hold without the restriction on $s_R$.

Now suppose $s_R<Z$ and $y_+\le z\le(\log Q)^2$. Put $k=\lfloor s_R\rfloor$. We estimate the moment over prime ideals of $K$ of norm in $(Q,2Q]$, normalized by $Q/\log Q$. Each order $g$ character of prime conductor in question occurs at a degree-one ideal. In the expansion, for each tuple of $2k$ primes adjoin to $K$ only the $g$th roots of the distinct primes in the tuple. The coordinates are independent by Lemma~\ref{prescribe}. The argument for \eqref{conductorparameter} gives $\log\mathfrak A\ll_g 1+kZ\ll_g Z^2$. Thus \eqref{TZform} holds with $\Delta_Q=\exp(-c_g\sqrt{\log Q})$.

Let $e_p$ be the difference of the two multiplicities of $p$. Summing the weight $\prod_p z_p^{e_p}$ over the group kills both main terms unless
\[
 g'\mid e_p\quad\text{for every }p,\qquad g'=\frac g{(g,2)}\ge2 .
\]
Indeed the possible exceptional character restricts to a character of order at most two in each coordinate. All main terms together for a retained tuple are $O_g(1)$ after normalization. By the independent moment estimate in Lemma~\ref{primetail} with $\mu_{g'}$ in place of $\mu_g$, the retained tuples have total weight at most $(C_g k/z)^k$. The relative errors cost $O_g(\Delta_Q)$ in all since the main terms before weighting are nonnegative and $\sum_{p\in I}1/p<1$. Deletion of ideals of higher degree costs $O_g(Q^{-1/3})$. Markov's inequality therefore bounds the number of exceptional primes for one test, divided by $Q/\log Q$, by a constant times
\[
 \left(\frac{C_g k(\log z)^{20}}z\right)^k
 +(\log z)^{20k}\big(\ee^{-c_g\sqrt{\log Q}}+Q^{-1/3}\big).
\]
The second term summed over all tests is $o(\ee^{-s_R})$, since $k\le Z$. After multiplication by $(\log z)^{24}$ the first decreases geometrically over consecutive dyadic blocks, as the ratio is at most
$2^{-k}(1+\log 2/\log z)^{20k+24}$. At $z=y_+$ it is $\ll_g R^{24}(C_g R^{-21})^k=o(\ee^{-s_R})$. This proves the claim also for slowly growing $R$.

Since $R_+\le X\le3\log Q$ implies $y_+\le x\le Q^3$ for large $R$, we may use \eqref{tailcompare} and \eqref{dcompare} outside this set. Write $P_+=R_+\ee^{-D_\chi(y_+)}$. Simultaneously for all admissible $\chi$ at every remaining prime we have
\begin{equation}\label{rankapprox}
 \begin{aligned}
 H_\chi(x)&=H_\chi(x,y_+)+O_g(R_+^{-8}),\\
 X\ee^{-D_\chi(x)}&=P_+(1+O_g(R_+^{-9})).
 \end{aligned}
\end{equation}

\subsection{Comparison with a finite maximum}

Let $j$ be any of the ranks in Theorem~\ref{stats}. For each admissible prescription through $y_-$, apply \eqref{patterncount} with auxiliary length $x'=y_-$, using Lemma~\ref{fibremoment}. Since there are at most $[K:\mathbb Q]$ prime ideals over a prime, the number $M$ of distinct primes realizing the prescription satisfies
\begin{equation}\label{rankrealize}
 M\gg_g \frac Q{\log Q}\exp(-C_g y_-),\qquad y_-=\frac{s_R}{R^2}.
\end{equation}
Thus $\log(M/J)\ge s_R(1-C_g/R^2)-O_g(1)\to\infty$. When $R\ge\theta_0 Z$, replacing $J$ by $N$ costs a further $Z+o(1)=o(s_R)$. The ceilings contribute $o(1)$ to these logarithms. In all cases $M/j\to\infty$.

If $X\le R_-$, then $x<q$ and every character under consideration gives an admissible pattern through $x$. Conversely, extend a pattern attaining $\mathcal B_g(X,x)$ to $y_-$ and apply \eqref{rankrealize}. This proves the exact equality.

Suppose next that $R_-<X\le3\log Q$. Put $Y_+=\min(X,R_+)$. For a pattern through $\exp Y_+$ write $D_-=D_f(y_-)$, $P_-=R\ee^{-D_-}$ and $B_f(Y)=|H_f(x,\ee^Y)|/(1+P_f(Y))$. Uniformly for $R_-\le Y_1\le Y_2\le Y_+$,
\[
 \sum_{\ee^{Y_1}<p\le\ee^{Y_2}}\frac1p\ll\frac{\log R}R,\qquad
 P_f(Y_i)=R\ee^{-D_-}\left(1+O\left(\frac{\log R}R\right)\right).
\]
Splitting by the largest prime factor gives
\[
 H_f(x,\ee^{Y_2})-H_f(x,\ee^{Y_1})
   =\sum_{\ee^{Y_1}<p\le\ee^{Y_2}}\frac{f(p)}p
                   H_f(x/p,\min(p,x/p)).
\]
For a prime in this sum let $v=\max(1,\log\min(p,x/p))$ and $r=\lambda_g$. Mertens' theorem gives
\[
 D_f(\ee^v)\ge D_- -2\log^+(R/v)-O(1).
\]
For $v>1$, combine the trivial bound with Theorem~\ref{thlog} to obtain
\[
 \frac{|H_f(x/p,\min(p,x/p))|}{1+P_-}
 \ll \min\{v,R^r v^{1-2r}\}\ll\sqrt R .
\]
Indeed $\ee^{-rD_-}=(P_-/R)^r$, $P_-^r/(1+P_-)\le1$ and $v\le R_+$. Split at $v=\sqrt R$ and use $r>1/2$. The case $v=1$ follows directly, even if $x/p<2$. If $X\ge(1+\eps)R$, then $v\gg_\eps R$ and the bound improves to $O_\eps(R^{1-r})$.

By \eqref{logbound}, each numerator divided by $1+P_-$ is $O(R^{1-r})$. Accounting for the relative change $O(\log R/R)$ in the denominators and summing the last estimates over $p$ with weight $1/p$ gives
\[
 |B_f(Y_2)-B_f(Y_1)|\ll_g R^{-1/2}\log R,
\]
with $O_{g,\eps}(R^{-r}\log R)$ in the longer range. Any shorter prescription can be extended arbitrarily for this comparison.

Outside $o(J)$ primes we have $\cR_\chi(x)=B_\chi(Y_+)+O_g(R^{-8})$. For $Y_+=X$ this is an identity, and otherwise it follows from \eqref{rankapprox} and $B_\chi(Y_+)\ll R^{1-r}$. Comparing with $\widehat R$ proves the upper bound at rank $j$. For the lower bound take a maximizing pattern at $\widehat R$, prescribe its restriction through $y_-$ and delete the same exceptions. By \eqref{rankrealize} more than $j$ realizations remain. Compare both patterns with their common restriction to $R_-$.

For $x\ge Q^3$ use the independent estimate \eqref{longcomparison} of Section~\ref{sec:alllengths}. Delete its $O_g(Q^{1-\nu})=o(J)$ exceptional primes as well as those in \eqref{rankapprox} at $Q^3$. On the remaining set $\cR_\chi(Q^3)\ll_g R^{1-r}$, hence
\[
 |\cR_\chi(x)-\cR_\chi(Q^3)|\ll_g Q^{-2}+Z^{-12}R^{1-r}.
\]
For each model the change in numerator is bounded by
\[
 \sum_{\substack{n>Q^3\\P^+(n)\le\ee^R}}\frac1n
 \le \ee^{-3\log Q/R}\prod_{p\le\ee^R}(1-p^{-1+1/R})^{-1}
 \ll R\ee^{-3\log Q/R},
\]
since $\sum_{p\le\ee^R}(p^{1/R}-1)/p\ll1$. The model denominator is unchanged. Thus both comparisons at $Q^3$ carry over pointwise, with $o(J)$ exceptions for the upper bound and more than $j$ surviving realizations for the lower bound. This proves \eqref{finiteextreme}.

\subsection{The lower bound from the saddle point}

For the remainder of the proof of \eqref{orderineq} assume $u\to\infty$ and $u\log u\le A\log R$. The auxiliary length $x'=y_-$ in \eqref{rankrealize} was used only to count primes. All second moments below are taken at the prescribed length $x$.

Apply Lemma~\ref{sharpblock} at $y_-$, choosing the values at $p\mid2g$ from a single $\sigma_0\in\Sigma_\varsigma$ as in Lemma~\ref{prescribe}. By \eqref{fineblock}, \eqref{fineD} and the comparison of the two cutoffs,
\begin{equation}\label{modelrank}
 |H_f(x,y_-)|\ge C^{-1}\mathcal T_g(R,u)\ge R^{-C},
 \qquad D_f(y_-)=\log R+O_g(1).
\end{equation}
Here $\Phi_g(u)\le ub_g(u)\ll_{A,g}\log R$.
For this lower bound we need the value of the full sum even when $\mathcal T_g(R,u)$ is smaller than the additive error in \eqref{finiteextreme}. Since $X\ll_A R\log R$ and hence $X\le Z^2$ for large $Q$, Lemma~\ref{fibremoment} at $y_-$, with the first power of $\chi$ and $\Delta_Q=\exp(-c_g R^3)$, gives for every fixed $B>0$
\[
 \mathbb E_\sigma\left(
 |H_\chi(x)-H_f(x,y_-)|^2+
 \abs{\sum_{y_-<p\le x}\frac{\chi(p)}p}^2\right)
 \ll_{g,B,A} R^{-B}.
\]
Taking $B$ sufficiently large in terms of the exponent in \eqref{modelrank}, Chebyshev's inequality shows that a proportion $1-o(1)$ of the prescribed ideals give
\[
 |H_\chi(x)|\ge\tfrac12 |H_f(x,y_-)|,\qquad
 X\ee^{-D_\chi(x)}=(1+o(1))R_-\ee^{-D_f(y_-)}\ll_g1 .
\]
For the second relation use the prime estimate of Section~\ref{sec:mean}. By \eqref{rankrealize} and the bounded multiplicity, more than $j$ distinct primes have these properties. This proves $B_{(j)}(x)\gg\mathcal T_g(R,u)$.

\subsection{The upper bound and the limiting constant}

We now use both estimates in \eqref{rankapprox}.

For $|z|=1$ the local factor in Section~\ref{intro} satisfies
\[
 \log d_p(z)=\sum_{j\ge2}\frac{\re(z^j)-1}{jp^j}\le0,
 \qquad |\log d_p(z)|\ll p^{-2}.
\]
We shall need the absolute error in the numerator at the limiting level. For any fixed $J>0$, the prime number theorem in Section~\ref{sec:mean} and Mertens' product formula give
\[
 \frac1Y\prod_{p\le\exp Y}(1-1/p)^{-1}
 =\ee^\gamma+O_J(Y^{-J}).
\]
Indeed the terms with exponent at least two in the logarithm of the product have a tail $O(\ee^{-Y})$, and the prime term has an exponentially small error in $\sqrt Y$. Thus, uniformly in $\chi$,
\begin{equation}\label{localratio}
 \frac{|F_{y_+}(1)|}{P_+}
 =\frac1{R_+}\prod_{p\le y_+}(1-1/p)^{-1}
       \prod_{p\le y_+}d_p(\chi(p))
 =\left(\ee^\gamma+O(R_+^{-10})\right)\prod_{p\le y_+}d_p(\chi(p)).
\end{equation}
Here $F_{y_+}$ is the Euler product for $\chi$. As in the proof of Lemma~\ref{primetail}, every $\chi\in\mathcal C_g(q)$ is obtained from a degree-one prime of $K$ over $q$. Its Frobenius $\sigma_0$ in $E_g/K$ has
\[
 \sigma_0(\zeta_{2g})/\zeta_{2g}=(-1)^{(q-1)/g}=\varsigma,
 \qquad \chi(p)=z_p(\sigma_0)\quad(p\mid 2g).
\]
Dropping the factors with $p\nmid 2g$ in \eqref{localratio} bounds this quotient by $C_{g,\varsigma}+O(R_+^{-10})$. Since $P_+\le R_+$, we have
\[
 |F_{y_+}(1)|\le C_{g,\varsigma}P_++O(R^{-9}),\qquad
 1+X\ee^{-D_\chi(x)}=1+P_++O_g(R^{-8}).
\]
By \eqref{sharpdelay}, the relative estimate for the denominator in \eqref{rankapprox} and the comparison of the cutoffs,
\begin{align*}
 \cR_\chi(x)
 &\le C_{g,\varsigma}\frac{P_+}{1+P_+}
       +O_g(R^{-8})+C\mathcal T_g(R_+,u_+)\\
 &\le C_{g,\varsigma}+O_g(R^{-8})+C\mathcal T_g(R,u).
\end{align*}
This holds for every admissible character at each of the remaining primes. Empty families contribute zero and only $o(J)$ primes were discarded.

For the constant lower bound choose $\sigma_0\in\Sigma_\varsigma$ attaining the maximum in $C_{g,\varsigma}$. At primes $p\mid 2g$ prescribe $z_p(\sigma_0)$, and at all other primes $p\le y_-$ prescribe $1$. Lemma~\ref{prescribe} permits this choice. By \eqref{rankrealize}, the number of distinct primes realizing this prescription divided by $j$ tends to infinity, so at least $j$ survive deletion of the $o(J)$ exceptions.

For each surviving prime take a character realizing the prescription. Since
\[
 \sum_{y_-<p\le y_+}\frac1p\ll\frac{\log R}{R},\qquad
 \sum_{y_-<p\le y_+}|\log d_p(\chi(p))|\ll 1/y_-,
\]
we have $D_\chi(y_+)=O_g(1)$, $P_+\asymp_g R$ and
$|F_{y_+}(1)|/P_+=C_{g,\varsigma}+o(1)$ by \eqref{localratio}. As $u_+\to\infty$, Lemma~\ref{delay} gives $H_\chi(x,y_+)=F_{y_+}(1)+o(R)$. Thus
\[
 \cR_\chi(x)=\frac{|F_{y_+}(1)|+o(R)}{1+P_+(1+o(1))}
 =C_{g,\varsigma}+o(1).
\]
This completes \eqref{orderineq}. Since $C_{g,\varsigma}>0$, the two lower bounds and the upper bound give $B_{(j)}(x)\asymp 1+\mathcal T_g(R,u)$. Taking logarithms yields the stated bounded error. When $\mathcal T_g(R,u)\to0$, the two constant terms in \eqref{orderineq} give the limit.

\subsection{Evaluation of the local constants}\label{sec:localconstants}

The identity automorphism attains the maximum for $\varsigma=+1$, since $d_p(1)=1$ and $d_p(z)\le1$ for $|z|=1$. This gives $C_{g,+1}=\ee^\gamma$. Now let $g$ be even and $\varsigma=-1$. Set $F=\mathbb Q(\zeta_{2g})$ and let $\iota$ denote the nontrivial automorphism of $F/K$. We determine the possible multipliers of a lift of $\iota$ to $E_g$.

Let $\mathcal P$ be the set of primes dividing $2g$. Over $F$ the multipliers identify $\Gal(E_g/F)$ with a subgroup $H$ of $\mu_g^{\mathcal P}$. An exponent vector $(e_p)_{p\in\mathcal P}$, with $0\le e_p<g$, annihilates $H$ precisely when
\[
 \alpha=\prod_{p\in\mathcal P}p^{e_p/g}\ \in F.
\]
In fact $\prod_p z_p(\sigma)^{e_p}=\sigma(\alpha)/\alpha$. Every conjugate of such an $\alpha$ is real, since complex conjugation commutes with every automorphism of $F/\mathbb Q$. As $\alpha^g$ is rational, the conjugates are $\pm\alpha$. Thus $\alpha^2\in\mathbb Q$ and $e_p\in\{0,g/2\}$ for every $p$.

For odd $p\mid g$, the quadratic Gauss sum in $\mathbb Q(\zeta_p)$ has square $(-1)^{(p-1)/2}p$. As $i\in F$, this puts $\sqrt p$ in $F$. It lies in $K$ if $p\equiv1\bmod4$ or $4\mid g$. When $p\equiv3\bmod4$ and $v_2(g)=1$, it cannot lie in $K$, since then $i$ would also lie in $K$ and $[F:K]=2$. For $p=2$, the identity $\zeta_8=(1+i)/\sqrt2$ shows that $\sqrt2$ lies in $F$ precisely when $8\mid 2g$. Indeed, when $v_2(g)=1$, adjoining $\zeta_8$ to $F$ doubles the degree. In the case $v_2(g)=2$ the same argument over $K$ shows that $\sqrt2\notin K$. For $v_2(g)\ge3$ we have $\sqrt2\in K$.

It follows that the annihilator of $H$ is generated by the individual relations from $\sqrt p\in F$. In the only case where $\sqrt2\notin F$, a relation involving $\sqrt2$ would put it in $F$ on dividing by the other square roots. By character orthogonality a subgroup of a finite abelian group is the annihilator of its annihilator. Thus the coset of lifts of $\iota$ consists of precisely the tuples satisfying
\[
 z_p^{g/2}=\iota(\sqrt p)/\sqrt p\qquad(\sqrt p\in F).
\]
The right side is $-1$ exactly at the primes in $\mathcal S_g$. At those primes the exponent of $\zeta_g$ must be odd, and all other multipliers can simultaneously be $1$. This proves the formula for $C_{g,-1}$ in the introduction. In particular, for $g=4$ the only constrained prime is $2$ and $d_2(\pm i)=\ee^{1/2}/\sqrt5$.

\subsection{Expansion of the saddle point}

For use both here and at the limiting level, fix $d,\mu>0$. Let $\lambda>0$ solve $\mu I'(\lambda)=u$, with $u$ tending to infinity. Write $l=\log u$ and $j=\log l-\log\mu$. The identity
$\lambda=l-\log\mu+\log\lambda+\log(1+\mu/(u\lambda))$
first gives $\lambda\sim l$. Two successive substitutions then give
\[
 \lambda=l+j+j/l+O_\mu(j^2/l^2).
\]
Integrating by parts three times on $[\lambda/2,\lambda]$ and bounding the initial interval trivially yields
\[
 \frac{\mu I(\lambda)}{u}
 =1+\frac1\lambda+\frac{2}{\lambda^2}+O_\mu(\lambda^{-3}).
\]
Together these formulas prove the expansion following \eqref{shape}.

Write $U=U_Q=\ee^D/D$ and set
\[
 u=\frac{d\ee^D}{D+t},\qquad \tau=\log d-1-\log\mu,\qquad q_0=1+\tau .
\]
Uniformly for bounded $t$, the saddle point equation gives
\[
 \lambda=D+q_0+\log\frac{\lambda}{D+t}+O_{d,\mu}(\ee^{-D}).
\]
The derivative of the logarithm with respect to $\lambda$ is $O(1/D)$ near the solution. Expanding it gives
\[
 \lambda=D+q_0+\frac{q_0-t}{D}
 +\frac{q_0-t-q_0^2/2+t^2/2}{D^2}+O_{d,\mu}(D^{-3}).
\]
Here and below the constants are uniform for $t$ in any fixed compact interval. Combining this with the integral estimate and expanding $D/(D+t)$ through the cubic term, we obtain
\begin{equation}\label{genericexpansion}
 \frac{d\log Z-u\lambda+\mu I(\lambda)}{dU}
 =(t-\tau)\left(1+\frac{1-t}{D}\right)
      +\frac{G_\tau(t)}{D^2}+O_{d,\mu}(D^{-3}),
\end{equation}
where
\[
 G_\tau(t)=(t-\tau)t^2+(\tau-t)t-\tau+\tfrac12+t+
              \tfrac12\tau^2-\tfrac12 t^2 .
\]
In particular $G_\tau(0)=(1-\tau)^2/2$ and $G_\tau(\tau)=1/2$.

Take $\mu=\mathfrak m_g$ and use the notation of Corollary~\ref{freqratio}. For $R=R(t)=\theta Z(1+t/D)$ we have $u=X/R=d\ee^D/(D+t)$ and
$a_g\log R-b\log Z=d\log Z+O_{g,b,c}(1)$. As $1/U=o(D^{-3})$, this gives
\begin{equation}\label{rankexpand}
 \frac{A_g(R,u)-b\log Z}{dU}
 =F_D(t)+O_{g,b,c}(D^{-3}),\qquad
 F_D(t)=(t-\tau)\left(1+\frac{1-t}D\right)+\frac{G_\tau(t)}{D^2}.
\end{equation}
Whenever $R\le Z$, we may use Theorem~\ref{stats} with $\theta_0=\theta/2$ and $A=2$. The logarithmic correction in that theorem satisfies
\[
 \log\mathcal T_g(R,u)-A_g(R,u)
 =-\tfrac12\log u+(\mathfrak m_g-1-a_g)\log b_g(u)
 =O_g(\log u)=o(U/D^3).
\]
Thus \eqref{rankexpand} holds with $\log\mathcal T_g(R,u)$ in place of $A_g(R,u)$. At $b=0$, $d=c=a_g$ and $t=0$, we have $\tau=-\kappa_g$ and $A_g(Z,a_gU)\sim a_g\kappa_g U$. Substitution of $G_\tau(0)$ in \eqref{rankexpand} now gives \eqref{crit}.

\subsection{Inversion above the limiting value}

\begin{proof}[Proof of Corollary~\ref{freqratio}]
Write $r=\lambda_g$, $a=1-r=a_g$, $\mu=\mathfrak m_g$, $C=C_{g,\varsigma}$
and $\delta=V-C$. We use the functions
\[
 \begin{gathered}
 u=X/R,\qquad A(R)=A_g(R,u),\qquad T_*(R)=\mathcal T_g(R,u),\\
 H_*(R)=\tfrac12\log u+(1+a-\mu)\log b_g(u).
 \end{gathered}
\]
Thus $\log T_*=A-H_*$. We first locate the roots and then compare
the ordered values with $V$ on either side of $\widetilde R$.

\smallskip\noindent\emph{The roots.}
By \eqref{shape}, $\Phi_g'(u)=b_g(u)$ and $b_g'(u)\sim 1/u$.
With dots denoting differentiation with respect to $\log R$,
\[
 \dot A=a+u b_g(u),\qquad \ddot A=-u b_g(u)-u^2 b_g'(u).
\]
Whenever $R\sim\theta Z$ we have $u\sim dU_Q$, so
\[
 \dot A\sim d\log Z,\qquad |\ddot A|\ll_{g,b,c}\log Z,\qquad
 H_*=O_g(D),\qquad |\dot H_*|\ll_g1 .
\]
For any small fixed $\eps>0$, \eqref{rankexpand} at $t=\tau\pm\eps$
brackets $\log V$ for both $A$ and $\log T_*$.
Hence the root $R_0$ of $A=\log V$ and the root $R_1$ of
$\log T_*=\log V$ are unique near $\theta Z$ and satisfy
\[
 D\left(\frac{R_j}{\theta Z}-1\right)=\tau+o(1)\qquad(j=0,1).
\]
Since $\ell=o(\log Z)$, decreasing the target by $r\ell$ moves $R_1$
to a unique $\widetilde R\sim\theta Z$ with
$0\le\log(R_1/\widetilde R)\ll_{g,b,c}\ell/\log Z$.
Indeed the derivative of $\log T_*$ with respect to $\log R$ is at
least $(d/2)\log Z$ on this scale, so a decrease of $2r\ell/(d\log Z)$
in $\log R$ suffices. In particular $Z-\widetilde R\ge Z-R_1\gg_{g,b,c} Z/D$
even when $c=d$, since $\tau<0$.

\smallskip\noindent\emph{Comparison at a given radius.}
We claim that for $R\sim\theta Z$, $R\le Z$, there are constants
$0<\epsilon_1<\epsilon_2$ depending only on $g,b,c$ such that
\begin{equation}\label{levelcomparison}
 \begin{aligned}
 T_*(R)\le\epsilon_1 V\ee^{-r\ell}&\ \Longrightarrow\
      B_{(N(R))}(x)< V,\\
 T_*(R)\ge\epsilon_2 V\ee^{-r\ell}&\ \Longrightarrow\
      B_{(N(R))}(x)> V .
 \end{aligned}
\end{equation}
Here $u\le2U_Q$ and $u\log u\sim d\log R$.
If $\delta\ge1$, then $\ell=0$ and $V/\delta\le1+C$, so both
implications follow from \eqref{orderineq}. It remains to consider
$0<\delta<1$. This case can persist only for $b=0$, whence $d=a$.
Put
\[
 P=1/\delta=\ee^\ell=R^{o(1)},\qquad y=\ee^R,\qquad
 \Pi=P_f(R)=R\ee^{-D_f(y)}.
\]
Since $V\asymp_g1$, it suffices to compare $T_*(R)$ with constant
multiples of $P^{-r}$. The error in \eqref{finiteextreme} is $o(\delta)$,
so we can work with the finite maximum $\mathcal B_g(R,x)$.

\smallskip\noindent\emph{Upper bound.}
For every admissible choice the identity in \eqref{localratio} gives
$|F_y(1)|\le C\Pi+O_g(R^{-9})$, since $d_p(f(p))\le1$.
When $\Pi>R^{1-a/2}$, majorizing the tail by the one for $f=1$ in
\eqref{delaybd} gives
\[
 \frac{|F_y(1)-H_f(x,y)|}{1+\Pi}
 \ll \frac{R^{1-a+o(1)}}{1+\Pi}
 \le R^{-a/2+o(1)}=o(\delta).
\]
For $\Pi\le R^{1-a/2}$ we need the stronger form
\begin{equation}\label{tailwithdistance}
 |F_y(1)-H_f(x,y)|\ll_g (1+\Pi)^r T_*(R).
\end{equation}
To see this, put $B=b_g(u)$, $W=R/B$ and
$J=I(B)+\log B-I(1)$. In the proof of Lemma~\ref{sharpdelaylemma}
take $2$ as the constant in $u\log u\le2\log R$ and use
\[
 \mathcal B_*=(1+\Pi)^r W^{1+a}\ee^{\mu J}.
\]
In the intermediate range $\ee^B/R<|t|\le R^5$,
Mertens' theorem gives
\[
 (W\ee^{-D_f(\ee^W)})^r
 \ll_g (1+\Pi)^r\exp\left(-r\sum_{\ee^W<p\le y}\frac{\re f(p)}p\right)
\]
by $\Pi^r\le(1+\Pi)^r$. Thus the estimate involving $\Delta(t)$
in \eqref{shiftproduct} holds with this choice of $\mathcal B_*$.
For $|t|R\le\ee^B$ the bound for $|G(s)|/(\mathcal B_*L_0(t))$
becomes
\[
 R^{-a+o(1)}(1+\Pi)^a\ll R^{-a^2/2+o(1)}=o(u^{-6}).
\]
For $|t|>R^5$ the absolute product estimate uses only $(1+\Pi)^r\ge1$.
The diameter estimate depends only on $\Delta$, so \eqref{weightedint}
follows unchanged. In the recovery of the point value we have
$M=R\ee^{-rD_f(y)}=R^a\Pi^r\le R^a(1+\Pi)^r$.
Thus the terms bounded using $M$ and $M_B$ are still $o(\mathcal B_*)$.
The resulting bound $\ee^{-uB}\mathcal B_* /(R\sqrt u)$ gives
\eqref{tailwithdistance}.

Consequently, with $z=(1+\Pi)^{-1}$, in this second range
\[
 \frac{|H_f(x,y)|}{1+\Pi}-C
 \le C_1 T_*(R)z^a-Cz+O_g(R^{-9})
 \le C_2\big(T_*(R)^{1/r}+R^{-9}\big).
\]
Indeed the maximum of $C_1 T_*(R)z^a-Cz$ over $z\ge0$ occurs at
$z=(aC_1 T_*(R)/C)^{1/r}$. Together the two ranges give the first
implication of \eqref{levelcomparison} on taking $\epsilon_1$
sufficiently small.

\smallskip\noindent\emph{Matching the direction of the Euler product.}
For the lower bound we shall construct a choice with $\Pi\asymp_g P$
and
\begin{equation}\label{alignedblock}
 |H_f(x,y)|\ge C\Pi+c_* P^r T_*(R)-o(1)
\end{equation}
for a constant $c_*>0$ depending only on $g$. For this purpose we
must control the direction of the large Fourier coefficients in the
proof of Lemma~\ref{sharpblock} relative to the constant term.
We use the notation of that proof with $B$ in place of $b$.
In particular
\[
 y_0=\ee^W,\qquad k_0=\lfloor\mu J+1/2\rfloor,\qquad
 H=\lfloor\sqrt u/B\rfloor,\qquad m=2\lceil\sqrt u\rceil .
\]
Let $z(\theta)$ be the maximizing vertex for $h_{g,r}$ used in
\eqref{tune}, and put $d_0=\av(1-\re z)>1$. For $p\mid 2g$ prescribe
a single pattern attaining $C$. At all other primes $p\le y_0$
choose $f(p)=z(t\log p)$, where
\[
 t=W^{-1}(W/P)^{1/d_0},\qquad Wt=W^{1/d_0+o(1)}.
\]
Since $1/W<t<1$, the periodic sum estimate in \eqref{tune} yields
\[
 D_f(y_0)=d_0\log(Wt)+O_g(1)=\log(W/P)+O_g(1),\qquad
 \Pi_0=W\ee^{-D_f(y_0)}\asymp_g P .
\]
The vertex is $1$ near zero. Thus at free primes with
$\log p\le c_g/t$ we have $f(p)=1$ for some fixed $c_g>0$.
Writing $F_0=F_{y_0}$, we obtain from \eqref{localratio} and
$\log d_p(f(p))=O(p^{-2})$ that
\[
 |F_0(1)|=C\Pi_0+O_g\big(P(W^{-10}+\ee^{-c_g/t})\big)
          =C\Pi_0+o(1).
\]

Set $A_0(v)=H_f(\ee^v,y_0)$, zero for $v<0$, and
$U(v)=\ee^{v/W}(F_0(1)-A_0(v))$. The analogue of \eqref{smallpeak} is
\begin{equation}\label{tunedintegral}
 \begin{aligned}
 |\widehat U(t)|&\asymp_g W^{2-r}P^r,\qquad \norm{U}_1\ll_g W^{2-r}P^r,\\
 \int_{|v|>LW}|U(v)|\dd v&\ll_g\ee^{-L}W^{2-r}P^r\qquad (L\ge1).
 \end{aligned}
\end{equation}
Indeed $\widehat U(t)=F_0(1-1/W+it)/(1/W-it)$.
In the small-frequency proof of \eqref{major0} with $Y=W$ and
$y=y_0$, the support function inequality is an equality except at
$p\mid2g$, whose total cost is $O_g(1)$ in the logarithm.
Changing $1/W$ to $-1/W$ in the Euler product also costs $O(1)$
in the logarithm of the modulus, as in \eqref{smallpeak}.
Hence the modulus of the transform is comparable to
$W^2\ee^{-rD_f(y_0)}$. For $1\le v\le W$ we use
\[
 D_f(\ee^v)\ge \log(W/P)-2\log(W/v)-O_g(1),\qquad
 |A_0(v)|\ll_g W^r P^r v^{1-2r}
\]
by Mertens' theorem and \eqref{logbound}. The last bound is integrable
down to zero since $r<1$, and $A_0(v)=O(1)$ on $[0,1]$.
The constant term on $(-\infty,W]$ costs $O_g(WP)$, which is
$O_g(W^{2-r}P^r)$ since $P\le W$. For $v\ge W$, the estimate for
$M_3$ in Lemma~\ref{delay} gives
$|F_0(1)-A_0(v)|\ll_g W^aP^r\ee^{-3v/W}$. These bounds prove
\eqref{tunedintegral}.

For $y_0<p\le y$ use the same independent choices as in
Lemma~\ref{sharpblock}, with means $Z_m(\alpha+t\log p)$ and
coefficients $c_j$. Put
\[
 S=\sum_{y_0<p\le y}\frac{f(p)}p,\qquad
 \mathcal E=\{|S|\le W^{-1/(2d_0)}\}.
\]
The same partial summation and independence estimates, uniform in
$\alpha$, give
\[
 |\mathbb E S|\ll_g m/(Wt)+R^{-10}\ll W^{-1/d_0+o(1)},\qquad
 \mathbb E|S-\mathbb E S|^2\ll\ee^{-W}.
\]
It follows that $\mathbb P(\mathcal E^c)\ll\ee^{-W/2}$. On
$\mathcal E$, Mertens' theorem gives
\[
 \Pi=\Pi_0\exp\{\re S+O(W^{-10})\}=\Pi_0+o(1),
\]
with an absolute $o(1)$ because $P=W^{o(1)}$.

\smallskip\noindent\emph{Three ranges of Fourier coefficients.}
Let $G(\alpha)=\mathbb E[H_f(x,y)\ind_{\mathcal E}]-F_0(1)$ and
write $\widehat G(k)$ for the coefficient of $\ee^{ik\alpha}$.
With $\mathcal M$ as in \eqref{mainmagnitude} set
\[
 \mathcal M_P=P^r\mathcal M=\frac{W^aP^r}{u}\exp(-uB+\mu J).
\]
Thus $(H+1)\mathcal M_P\asymp_g P^r T_*(R)$ and
$\mathcal M_P\ge R^{-O_g(1)}$. We claim that
\begin{gather}
 \widehat G(k)=-\ee^{itX}\widehat U(t)
       \frac{c_1^k L_k}{W\sqrt k}\phi(z_k)+o(\mathcal M_P)
         \qquad (|k-k_0|\le H),\label{positivecoeff}\\
 \sum_{|k|\le H}|\widehat G(k)|+
 \sum_{|k+k_0|\le H}|\widehat G(k)|
   =o((H+1)\mathcal M_P)+o(1).\label{othercoeff}
\end{gather}
In \eqref{positivecoeff} the main terms have a common argument
and moduli $\asymp_g\mathcal M_P$.

Indeed, inserting $\ind_{\mathcal E}$ costs at most
$O((1+X)\ee^{-W/2})$ in each coefficient.
The expansion \eqref{modeexp} applies with $n\ge1$, $nm\ge|k|$,
and the additional term $A_0(X)-F_0(1)$ for $k=0$.
Its prime sum approximation is uniform here, since $t\le1$ and the
variation bound and the count $(2m)^n$ are independent of $k$.
The additional term is $O_g(W^aP^r\ee^{-3uB})=o(1)$ because
$uB\sim a\log R$. For $n\ge1$ the contribution of the constant part
of $A_0$ is
\[
 \ll_g P\sum_{n\ge\max(1,|k|/m)}\frac{(C'm/(Wt))^n}{n!}
\]
by integration by parts. This is $o(\mathcal M_P)$ in the positive
range, since $|k|/m\to\infty$, and $O_g(Pm/(Wt))$ per coefficient
elsewhere, giving $o(1)$ after summation.

For the terms involving $U$, the tuple with all indices $1$ in the
positive range gives \eqref{puremode}. The density and the normalized
arguments $z_k$ are unchanged. The local limit estimate there and
\eqref{tunedintegral} give the main term in \eqref{positivecoeff}
with error $o(\mathcal M_P)$, and \eqref{mainmagnitude} gives its size.
All other contributing tuples with a single common index in the three
ranges satisfy $1\le n\le(k_0+H)/2$. Indeed $k$ is $n$ times that
index, $H=o(k_0)$, and $c_{-1}=0$ since rotation by $2\pi/g$ forces
$c_j=0$ unless $j\equiv1\bmod g$, with $g\ge3$.
For $n\ge1$ the absolute convolution is bounded by
$\norm{U}_1\norm{h}_\infty\ll_g W^aP^r$, including $n=1$.
As in Lemma~\ref{sharpblock}, Stirling's formula gives
\[
 \log\frac{J^n/n!}{\ee^{\mu J}}
 \le \frac{k_0}2\left(\log\frac2\mu-1\right)+O_g(H+\log u).
\]
Since $\mu>2/\ee$, the contribution of these at most $2m$ tuples per
coefficient is $o(\mathcal M_P)$.

For a tuple with at least two distinct indices let $\nu$ be $n$ minus
the largest multiplicity. The Fourier estimate for $h_j$ in
Lemma~\ref{sharpblock} applies with our value of $t$. At every
frequency at least $\nu$ factors are bounded by $2C'/(Wt)$.
Taking a fourth root of the product saves a factor
$\rho^\nu$, where $\rho=(2C'/(Wt))^{1/4}$. By H\"older's inequality
the integral of the remaining three quarters is bounded by
\[
 \int_\R\min\left(1,\frac{C'}{W|v|}\right)^{3n/4}\dd v
 \ll 1/W
\]
uniformly even for $n=2$. Thus a tuple contributes
$O_g(W^aP^r L_n\rho^\nu)$. Counting at most
$2m\binom n\nu(2m)^\nu$ tuples and summing over $n,\nu$, we see that
their total per coefficient, divided by $\mathcal M_P$, is
\[
 \ll_g m u\,\ee^{(1-\mu)J}\big(\ee^{2mJ\rho}-1\big)=o(1).
\]
Here $J\asymp_g u=o(\log W)$ and
$\rho=W^{-1/(4d_0)+o(1)}$. This proves
\eqref{positivecoeff} and \eqref{othercoeff}.

Now use the nonnegative weight
\[
 F_H(\alpha)\big(1+\cos(k_0\alpha+\varphi)\big),
\]
where $F_H$ is the Fej\'er kernel of Lemma~\ref{sharpblock}.
It has mean one since $k_0>H$. In the weighted mean of $G$ the
positive range contributes
\[
 \frac{\ee^{-i\varphi}}2\sum_{|j|\le H}
 \left(1-\frac{|j|}{H+1}\right)\widehat G(k_0+j).
\]
By \eqref{positivecoeff} the modulus of this contribution is
$\gg_g(H+1)\mathcal M_P$. Choose $\varphi$ to give it the argument
of $F_0(1)$. By \eqref{othercoeff} the remaining terms cost
$o((H+1)\mathcal M_P)+o(1)$. Restoring $F_0(1)$ and projecting onto
its direction, we obtain a realization in $\mathcal E$ with
\[
 |H_f(x,y)|\ge |F_0(1)|+c_*(H+1)\mathcal M_P-o(1)
\]
for some $c_*>0$, since the weighted mean of the projection with
$\ind_{\mathcal E}$ is bounded by the largest modulus on $\mathcal E$.
This proves \eqref{alignedblock} after adjusting $c_*$.
Since $\delta(1+\Pi)\ll_g1$, taking $\epsilon_2$ sufficiently large
in \eqref{levelcomparison} makes the right side of \eqref{alignedblock}
larger than $(C+2\delta)(1+\Pi)$. Applying \eqref{finiteextreme}
proves the second implication.

\smallskip\noindent\emph{Inverting the ranks.}
Take $R^\pm=\widetilde R\exp(\pm K/\log Z)$ with $K$ fixed and
sufficiently large in terms of $g,b,c$. Both radii are at most $Z$
by the bound for $Z-R_1$. The derivative estimates give
\[
 \log T_*(R^\pm)=\log V-r\ell\pm dK+o(1).
\]
It follows from \eqref{levelcomparison} that
$N(R^+)\le\mathcal N_V<N(R^-)$. At both radii the rounding in $N(R)$
gives
\[
 \log\log(Q/N(R))=R-\log R+o(1).
\]
Since $\log Z=o(Z/\log Z)$, monotonicity gives \eqref{refinedinverse}.

To compare with $R_0$, put $h=\log(\widetilde R/R_0)$.
The derivative bounds and the defining equations give
$h\ll_{g,b,c}(D+\ell)/\log Z$ in absolute value. Taylor's formula yields
\[
 (a+u_0 b_0)h=H_*(R_0)-r\ell+
             O_{g,b,c}\big(|h|+h^2\log Z\big).
\]
Using $\ee^h=1+h+O(h^2)$ in \eqref{refinedinverse} gives
\[
 \frac{\log\log(Q/\mathcal N_V)}{R_0}
 =1+\frac{H_*(R_0)-r\ell}{a+u_0 b_0}
   +O_{g,b,c}\left(\frac1{\log Z}+
               \frac{(D+\ell)^2}{(\log Z)^2}\right).
\]
Since $D^2=o(\log Z)$ and $\ell=o(\log Z)$, this implies
\eqref{sharpinverse}.

Finally suppose $L_V=o(U_Q)$. Then
$\widetilde t=D(\widetilde R/(\theta Z)-1)=\tau+o(1)$.
By \eqref{rankexpand} for $\log T_*$ and the defining equation for
$\widetilde R$,
\[
 F_D(\widetilde t)=\xi+O_{g,b,c}(D^{-3}).
\]
Set $t_0=\tau+\xi$ and $t_*=t_0+\alpha/D+\beta/D^2$. The coefficients
of $D^{-1}$ and $D^{-2}$ in $F_D(t_*)-\xi$ vanish for
\begin{align*}
 \alpha&=-\xi(1-t_0),\\
 \beta&=-\alpha(1+\tau-2t_0)-G_\tau(t_0)
       =\xi^2(\tau+\xi-3/2)-1/2 .
\end{align*}
As $\xi=o(1)$ and $F_D'(t)=1+O_{g,b}(1/D)$ near $\tau$,
we get $\widetilde t=t_*+O_{g,b,c}(D^{-3})$.
The error in \eqref{refinedinverse} contributes only
$O_{g,b,c}(D/\log Z)=o(D^{-3})$ on this scale, proving
\eqref{countcomp}. When $L_V=o(U_Q/D^3)$ the term $r\ell/(dU_Q)$
in $\xi$ is $o(D^{-3})$, so the same expansion holds with
$(\log V-b\log Z)/(dU_Q)$ in place of $\xi$.
\end{proof}

\section{The transition at the limiting value}\label{sec:thresholds}

We prove \eqref{transitionfine}, \eqref{levelposition}, \eqref{equalcount} and \eqref{subcriticalcount}
of Theorem~\ref{plateaucount}. Write $C=C_{g,\varsigma}$, $X=\log x=cZU_Q$
with $c>0$ fixed, and let $Y\asymp Z$, $y=\ee^Y$, $u=X/Y$. In this section
$\lambda=\lambda_+(u)$ solves $I'(\lambda)=u$. Thus
$\lambda\sim\log u$ and $\ee^\lambda=1+u\lambda$.
The positive tail has size $\mathcal A_+(Y)$, where
\[
 \mathcal A_+(Y)=\frac{\ee^\gamma Y}{\lambda\sqrt{2\pi u}}\,
                  \exp\{I(\lambda)-\lambda u\}.
\]
To determine the first correction to $C$ we need the projection of the
complex tail on the direction of the Euler product.

\subsection{A local estimate with complex weights}

For $0\le b\le\lambda$ put
\[
 r_p(b)=p^{-1+b/Y},\quad
 Z_b=\prod_{p\le y}(1-r_p(b))^{-1},\quad
 M_b(f)=\prod_{p\le y}\frac{1-r_p(b)}{1-f(p)r_p(b)} .
\]
In particular $Z_0 M_0(f)=F_y(1)$, the Euler product for $f$.

\begin{lem}\label{phasetail}
Uniformly over all completely multiplicative $f$ with values in $\mu_g$,
\begin{equation}\label{absolutetail}
 F_y(1)-H_f(x,y)=\mathcal A_+(Y)\big(M_\lambda(f)+o(1)\big).
\end{equation}
\end{lem}

\begin{proof}
Give each $y$-smooth integer $n$ probability $n^{-1+\lambda/Y}/Z_\lambda$
and write $\mathbb E_\lambda$ for expectation. Set
\[
 S=\frac{\log n}{Y},\qquad v_p=\frac{\log p}{Y},\qquad
 r_p=r_p(\lambda),\qquad
 \phi_f(w)=\mathbb E_\lambda\big[f(n)\ee^{iw(S-u)}\big].
\]
The independent geometric prime exponents give
\begin{equation}\label{phasefourier}
 \phi_f(w)=\exp\left\{-iwu+\sum_{p\le y}\sum_{l\ge1}
    \frac{r_p^l}{l}\big(f(p)^l\ee^{ilwv_p}-1\big)\right\}.
\end{equation}
In particular $\phi_f(0)=M_\lambda(f)$.

We have
\begin{align*}
 \log Z_\lambda&=\log Y+\gamma+I(\lambda)+O(\ee^\lambda/Y),\\
 \mathbb E_\lambda S&=I'(\lambda)+O(\ee^\lambda/Y)=u+o(1),\\
 \operatorname{Var}_\lambda S&=I''(\lambda)+O(\ee^\lambda/Y)\sim u .
\end{align*}
Indeed, use $\sum_{\log p\le v}(\log p)/p=v+O(1)$ with the increasing
weights $(\ee^{\lambda v/Y}-1)/v$, $\ee^{\lambda v/Y}/Y$ and
$v\ee^{\lambda v/Y}/Y^2$ in the prime terms of
$\log(Z_\lambda/Z_0)$, the mean and the variance, respectively.
The higher powers contribute $O(\lambda/Y)$, $O(1/Y)$ and $O(1/Y^2)$,
respectively, by absolute convergence since $\lambda/Y<1/4$.
Use also Mertens' product formula with the error in
Section~\ref{sec:orderstats}. The third derivative in $w$ of the exponent
in \eqref{phasefourier} is bounded in modulus by
$\sum_{p\le y}\sum_{l\ge1}l^2v_p^3 r_p^l\ll u$.
Taylor's formula therefore gives $\phi_1(t/\sqrt u)\to\ee^{-t^2/2}$
for fixed real $t$.

To include the weights set $D_\lambda=\sum_{p\le y}(1-\re f(p))r_p$.
For $z\in\mu_g$ we have $|1-z|\ll_g 1-\re z$. Subtracting the exponents
in \eqref{phasefourier} at $w$ and $0$ for $f$ and for $1$, we obtain
\[
 \phi_f(w)=M_\lambda(f)\phi_1(w)\exp\{O_g(|w|D_\lambda)\}.
\]
Indeed $|1-f(p)^l|\le l|1-f(p)|$ and $\sum_{l\ge1}l r_p^l\ll r_p$.
The error in the exponent may be complex. This proves
\begin{equation}\label{phaseclt}
 \phi_f(t/\sqrt u)=M_\lambda(f)\ee^{-t^2/2}+o(1)
\end{equation}
when $D_\lambda$ stays bounded. If $D_\lambda\to\infty$, then
$|M_\lambda(f)|\le\ee^{-D_\lambda}$, and for $|z|=1$ we have
\[
 1-\re(z\ee^{iv})\ge\tfrac12(1-\re z)-(1-\cos v).
\]
Keeping only $l=1$ in the real part of \eqref{phasefourier} now gives
$|\phi_f(t/\sqrt u)|\le\exp\{-D_\lambda/2+O(t^2)\}$.
Since any sequence admits a subsequence of one of these two types,
\eqref{phaseclt} holds uniformly in $f$ for each fixed $t$.

The finite order of $f$ also gives a common bound away from the origin.
For $|z|=1$ we have $1-\re(z^g)\le g^2(1-\re z)$.
Using $f(p)^g=1$ and keeping the primes with $v_p>1-1/\lambda$ yields
\[
 |\phi_f(w)|\le\exp\left\{-\frac1{g^2}
   \sum_{1-1/\lambda<v_p\le1}r_p(1-\cos(gwv_p))\right\}.
\]
For $|w|\le u$ the sum equals
\[
 \int_{1-1/\lambda}^1(1-\cos(gwv))\ee^{\lambda v}\frac{\dd v}{v}
   +O_g((1+u)\ee^\lambda/Y)
\]
by partial summation, with an error $o(1)$. When $|w|\le1/g$ the integral
is $\gg_g uw^2$. Otherwise the unweighted mean of $1-\cos(gwv)$
on this interval is at least $1-|\sin z/z|$ with $z=gw/(2\lambda)$.
As $1-|\sin z/z|\gg\min(1,z^2)$, the integral is $\gg_g u/\lambda^2$
for $1/g\le|w|\le u$.

For $h\in C_c^\infty(\R)$ put $\widehat h(t)=\int_\R h(v)\ee^{-itv}\dd v$.
For every real $a$ Fourier inversion gives
\[
 \mathbb E_\lambda\big[f(n)h(\lambda(S-u)-a)\big]
   =\frac1{2\pi\lambda}
     \int_{\R}\phi_f(w)\widehat h(w/\lambda)\ee^{-iwa/\lambda}\dd w.
\]
After multiplication of the integral by $\sqrt u$, the part with
$1/g<|w|\le u$ is $O_{g,h}(u^{3/2}\ee^{-c_g u/\lambda^2})$.
The part with $|w|>u$ is $o(1)$ by rapid decay of $\widehat h$
and $\lambda\sim\log u$. In the remaining interval, $w=t/\sqrt u$
gives the integrable majorant $O_{g,h}(\ee^{-c_gt^2})$.
The expectation is thus $O_{g,h}(1/(\lambda\sqrt u))$ uniformly in $a$.
For fixed $a$, \eqref{phaseclt} and dominated convergence give
\begin{equation}\label{phasetest}
 \lambda\sqrt{2\pi u}\,\mathbb E_\lambda\big[f(n)h(\lambda(S-u)-a)\big]
  = M_\lambda(f)\int_\R h(v)\dd v+o(1).
\end{equation}

We may replace $h(v)$ in \eqref{phasetest} at $a=0$ by
$\ee^{-v}\ind_{v>0}$. To see this, majorize $\ind_{[0,1]}$ by a
fixed nonnegative smooth function of compact support. Its integer
translates and the uniform estimate for $f=1$ bound the normalized
contribution from $v>K$ in modulus by $O(\ee^{-K})$.
On $0<v\le K$ take smooth upper and lower approximations to
$\ee^{-v}\ind_{0<v\le K}$ with arbitrarily small integral difference.
The error for $f$ is bounded by the expectation of their difference
for $f=1$. This also accounts for a possible atom at $v=0$.
The resulting test function has integral one. Multiplication of its
weighted expectation by $Z_\lambda\ee^{-\lambda u}$ recovers precisely
the tail in \eqref{absolutetail}, proving the lemma.
\end{proof}

\subsection{The optimal angle}

Put $\alpha=\pi/g$ and
\[
 T_f=\sum_{p\le y}(r_p(\lambda)-1/p)(f(p)-1).
\]
Expanding the logarithms in their Euler series, we obtain
\[
 M_\lambda(f)=M_0(f)\exp\{T_f+O_g(\lambda/Y)\}.
\]
Indeed, differentiating the terms of degree at least two with respect
to $b$ on $[0,\lambda]$ costs $O(Y^{-1}\sum_p(\log p)p^{-3/2})$.
Each $z\in\mu_g$ satisfies $1-\re z\ge\tan\alpha\,|\operatorname{Im} z|$.
The coefficients $r_p(\lambda)-1/p$ are nonnegative, so
$-\re T_f\ge\tan\alpha\,|\operatorname{Im}T_f|$. Put $v=|\operatorname{Im}T_f|$. For $\cos v\ge0$ we have $-\re\ee^{T_f}\le0$. For $\cos v<0$ we may bound the exponential factor by $\ee^{-v\tan\alpha}$. Thus
\begin{equation}\label{bestangle}
 -\re\ee^{T_f}\le\max_{v\ge0}(-\cos v)\ee^{-v\tan\alpha}
   =\cos\alpha\,\ee^{-(\pi-\alpha)\tan\alpha}=\omega_g .
\end{equation}
The maximum occurs at $v=\pi-\alpha$, since the later positive peaks
decrease geometrically.

Choose an automorphism attaining both $C$ and the minimum $D_*$
among the maximizers of $C$. Prescribe its values at $p\mid2g$.
Put $f(p)=1$ at every other prime up to $y$, except that independently
at each $\sqrt y<p\le y$ we change the value to
$\zeta_g=\ee^{2\pi i/g}$ with probability
\[
 \frac{\pi-\alpha}{u\sin(2\alpha)} .
\]
This lies in $(0,1)$ for large $Q$. Partial summation gives
\[
 \sum_{\sqrt y<p\le y}(r_p(\lambda)-1/p)
   =\int_{1/2}^1(\ee^{\lambda v}-1)\frac{\dd v}v+o(1)
   \sim\frac{\ee^\lambda}{\lambda}\sim u .
\]
Also $\sum_{\sqrt y<p\le y}r_p(\lambda)^2=o(1)$, so the variance
of $T_f$ tends to zero. The primes dividing $2g$ contribute
$O_g(\lambda/Y)$ to $T_f$. Since
$(\zeta_g-1)/\sin(2\alpha)=-\tan\alpha+i$, the expectation of $T_f$
tends to $(\pi-\alpha)(-\tan\alpha+i)$.
The nonnegative difference $D_f(y)-D_*$ has expectation $O_g(1/u)$. By Markov's inequality it is at most $u^{-1/2}$ with probability $1-O_g(u^{-1/2})$. Intersecting this event with the concentration event for $T_f$ gives a deterministic choice with
\begin{equation}\label{anglechoice}
 T_f=(\pi-\alpha)(-\tan\alpha+i)+o(1),\qquad 0\le D_f(y)-D_*\le u^{-1/2}.
\end{equation}

\subsection{The correction to the ordered ratio}

Take $R\asymp Z$, $R\le Z$, with $\mathcal A_+(R)=O(1)$, and retain
$R_-,R_+,y_-,y_+$ from Section~\ref{sec:orderstats}. Differentiation
at fixed $X$ gives, with $u=X/Y$,
\begin{equation}\label{positiveslope}
 \frac{\dd\log\mathcal A_+(Y)}{\dd\log Y}
  =\tfrac32+u\lambda+\frac{u\lambda_+'(u)}{\lambda}
  \asymp\log Z,
\end{equation}
since $\lambda_+'(u)=1/I''(\lambda)\sim1/u$.
Thus $\mathcal A_+(R_\pm)=\mathcal A_+(R)(1+O_c((\log R)^2/R))$.

Let $Y=R_+$ or $R_-$ and consider a choice of values compatible with
the prescribed sign. Write $P=Y\ee^{-D_f(y)}$, $F=F_y(1)$ and
$H=H_f(x,y)$. Here $X/R\to\infty$, but even the error $O_g(R^{-\lambda_g}\log R)$ in \eqref{finiteextreme} is too large at the scale $1/R$. We therefore work directly at the two cutoffs. By the identity underlying \eqref{localratio},
\[
 |F|/P=(\ee^\gamma+O_g(Y^{-10}))\prod_{p\le y} d_p(f(p)).
\]
It follows that $|F|\le CP+O_g(R^{-9})$ and $|F|\asymp_g P$, by
$|\log d_p(z)|\ll p^{-2}$ for $|z|=1$. Also
$|M_0(f)|=(1+O_g(R^{-10}))|F|/(\ee^\gamma Y)$.

For the upper bound it suffices to consider choices with
$|H|/(1+P)\ge C-K/R$ for a fixed $K>K_*+1$. For all such choices
$P\asymp R$. Otherwise, along a subsequence with $P=o(R)$ we would
have $M_0(f)=o(1)$ and hence $M_\lambda(f)=o(1)$ since $\re T_f\le0$.
Lemma~\ref{phasetail} would then imply $|H|\le CP+o(1)$, whereas
our inequality gives $|H|\ge CP+C-o(1)$.
As $|H-F|=O(1)$, we deduce $|F|/P=C+O(1/R)$.
The finitely many local patterns at $p\mid 2g$ which fail to attain
$C$ have a fixed gap below it, and every further factor is at most one.
Thus the pattern at $p\mid 2g$ attains $C$, giving $P\le Y\ee^{-D_*}$.

By $|F|\asymp R$ and $F=Z_0 M_0(f)$ we may expand the modulus. Lemma~\ref{phasetail} and the expansion of $M_\lambda$ above give
\begin{align*}
 |H|-|F|
 &= -\re\left((F-H)\frac{\overline F}{|F|}\right)+O(1/R)\\
 &= -\mathcal A_+(Y)|M_0(f)|\re\ee^{T_f}
              +o(\mathcal A_+(Y))+O(1/R).
\end{align*}
Here the $O_g(\lambda/Y)$ error in the exponent contributes $o(\mathcal A_+(Y))$ since $\re T_f\le0$. The bounds for $P$ and $|F|$ give
\[
 \frac{RC}{1+P}\ge K_*-O_g\left(\frac{\log R}R\right),\qquad
 \frac{R|M_0(f)|}{1+P}\le C\ee^{-\gamma}
              \left(1+O_g\left(\frac{\log R}R\right)\right).
\]
Putting $L_g=C\ee^{-\gamma}\omega_g$ and using \eqref{bestangle} yields
\[
 R\left(\frac{|H|}{1+P}-C\right)
 \le L_g\mathcal A_+(R)-K_*+o(\mathcal A_+(R))
             +O_g\left(\frac{\log R}R\right).
\]
This also holds for the choices discarded at the start of the upper bound. At $Y=R_+$, \eqref{rankapprox} changes the ratio by $O_g(R^{-8})$ outside $o(J(R))$ primes.

For the lower bound take $Y=R_-$ and the choice \eqref{anglechoice}.
Then $P=Y\ee^{-D_*}(1+O(u^{-1/2}))$. Outside $2g$ the only primes at which $f(p)\ne1$ exceed $\sqrt y$, so their total logarithmic contribution to the local factors is $O(1/\sqrt y)$. Hence $|F|=CP+O_g(R^{-9})$. The phase attains \eqref{bestangle} up to $o(1)$, giving
\begin{align*}
 R\left(\frac{|H|}{1+P}-C\right)
 &=L_g\mathcal A_+(R)-K_*+o(\mathcal A_+(R))\\
 &\quad+O_g\left(u^{-1/2}+\frac{\log R}R\right).
\end{align*}
Since $u\asymp U_Q$, the last error is $o(1/D)$.

Condition on the prescribed pattern through $y_-$.
Here $X\le Z^2$ for large $Q$, so Lemma~\ref{fibremoment} applies
with $\Delta_Q=\exp(-c_g R^3)$. For every fixed $B>0$, \eqref{conditionalmoments} gives
\[
 \mathbb E_\sigma\left(
 |H_\chi(x)-H|^2+R^2\abs{\sum_{y<p\le x}\frac{\chi(p)}p}^2\right)
 \ll_g \frac{R^2}{y}+R^2(1+X)^2(\Delta_Q+Q^{-1/3})\ll_{g,B} R^{-B}.
\]
By the prime estimate in Section~\ref{sec:mean},
\[
 \log\frac{X\ee^{-D_\chi(x)}}P=
  \re\sum_{y<p\le x}\frac{\chi(p)}p+O(\ee^{-c_1\sqrt Y}).
\]
Taking $B>10$ and applying Chebyshev's inequality, we obtain
$H_\chi(x)=H+O_g(R^{-3})$ and $X\ee^{-D_\chi(x)}=P+O_g(R^{-3})$ for a proportion $1-o(1)$ of the selected ideals, since $P\le Y$.
The lower bound in \eqref{rankrealize} exceeds $N(R)$ by a factor
tending to infinity, even after allowing for the at most $\ph(g)$
ideals over each rational prime. The ratios thus attained differ
from $|H|/(1+P)$ by $O_g(R^{-4})$. This proves \eqref{transitionfine} simultaneously for $J(R)\le j\le N(R)$, including the remainder $o(1/D)$ when $\mathcal A_+(R)\asymp1/D$.

\subsection{Inverting the transition}

Let $0<c\le1$ and $V=C+t/Z$. First suppose $t\ge-K_*/c$ is fixed. The logarithm of the right side of \eqref{rootlevel} is $O_{g,c,t}(1+\log D)$.
For bounded $s$ set $R(s)=cZ(1+s/D)$, so $X/R(s)=\ee^D/(D+s)$.
By \eqref{genericexpansion} with $d=\mu=1$ and $\tau=-1$,
\begin{equation}\label{phaseexpansion}
 \frac{\log\mathcal A_+(R(s))}{U_Q}
  =(s+1)\left(1+\frac{1-s}{D}\right)
    +\frac{G_{-1}(s)}{D^2}+O_c(D^{-3}).
\end{equation}
Indeed $\log(R(s)/Z)=O_c(1)$ and the other logarithmic factors
outside the exponential contribute $O_c(D)=o(U_Q/D^3)$.
At $s=-3/2$ and $s=-1/2$ the logarithms of $\mathcal A_+$ are asymptotic to $-U_Q/2$ and $U_Q/2$, respectively. By \eqref{positiveslope} there
is a unique root $R_*$ of \eqref{rootlevel} in
$(R(-3/2),R(-1/2))$,
with $R_*=cZ(1+(-1+o(1))/D)$.

Fix $\eps>0$ and put $Y_\pm=R_*\pm\eps Z/\log Z$.
Both lie in $[(c/2)Z,Z]$ for large $Q$, even when $c=1$.
On this interval between $Y_-$ and $Y_+$ the derivative in
\eqref{positiveslope} is $(1+o(1))\log Z$. Hence
\[
 \mathcal A_+(Y_\pm)/\mathcal A_+(R_*)\longrightarrow\ee^{\pm\eps/c}.
\]
For $t>-K_*/c$, \eqref{transitionfine} and \eqref{rootlevel} give
\[
 Y_\pm\big(B_{(N(Y_\pm))}(x)-V\big)
 \longrightarrow (K_*+ct)(\ee^{\pm\eps/c}-1).
\]
At $t=-K_*/c$ this limit vanishes. Now $L_g\mathcal A_+(R_*)=K_*/D$ and $D(Y_\pm/(cZ)-1)\to-1$. Using the finer remainder in \eqref{transitionfine} gives
\[
 D Y_\pm\big(B_{(N(Y_\pm))}(x)-V\big)
 \longrightarrow K_*(\ee^{\pm\eps/c}-1).
\]
In both cases the limits have opposite signs, so $N(Y_+)\le\mathcal N_V<N(Y_-)$. Since
\[
 \log\log(Q/N(Y_\pm))=Y_\pm-\log Y_\pm+o(1),
\]
letting $\eps$ tend to zero gives \eqref{levelposition}.

Finally, at the root the left side of \eqref{phaseexpansion}
is $O_{g,c,t}((1+\log D)/U_Q)=o(D^{-3})$. Writing $R_*=R(s_*)$ gives first
$s_*=-1+O(D^{-2})$, then
$s_*=-1-1/(2D^2)+O_{g,c,t}(D^{-3})$ since $G_{-1}(-1)=1/2$.
The error in \eqref{levelposition} contributes $o(D/\log Z)=o(D^{-3})$
to this scaled expansion. This proves \eqref{equalcount}.

Suppose now $t<-K_*/c$ and set $\alpha=-K_*/t$. For $R=\alpha Z+o(Z)$ we have
\[
 \mathcal A_+(R)=Z^{1-c/\alpha+o(1)}=o(1),
\]
since $u\sim(c/\alpha)U_Q$ and $\Phi_+(u)\sim u\log u$. We claim that
\[
 B_{(N(R))}(x)=C-\frac{K_*}R+
 O_g\left(\frac{\log R}{R^2}+\frac{\mathcal A_+(R)}R\right).
\]
Indeed \eqref{absolutetail} and $|M_\lambda(f)|\le1$ give $|H-F|\ll\mathcal A_+(R)$ at either cutoff. At $R_+$, a nonmaximizing local pattern has a fixed gap below $C$ for large $R$. Otherwise $P\le R_+\ee^{-D_*}$, and the bound $(CP+E)/(1+P)$ with $E\ll_g R^{-9}+\mathcal A_+(R)$ is increasing in $P$ for large $R$. Inserting the endpoint and using \eqref{rankapprox} gives the upper estimate. At $R_-$ take a maximizing local pattern with distance $D_*$ and all free values equal to $1$. Then $P=R_-\ee^{-D_*}$ and $|F|=CP+O_g(R^{-9})$. The same conditional second moment argument gives the reverse estimate on more than $N(R)$ primes.

Take $R=\alpha Z\pm Z^{1-\eta}$ with $\eta$ as in \eqref{subcriticalcount}. The error in the claim is $o(Z^{-1-\eta})$, whereas
\[
 C-K_*/R-V=\left(\pm K_*/\alpha^2+o(1)\right)Z^{-1-\eta}.
\]
The preceding comparison of ranks proves \eqref{subcriticalcount}, since $\log R=O(\log Z)$. When $c/\alpha>2$ the error in the claim is $O_g(\log Z/Z^2)$. Taking $R=\alpha Z\pm K\log Z$ for a sufficiently large fixed $K$ gives the last assertion.

\section{The limiting distribution and a uniform error term}\label{sec:distribution}

\subsection{Sampling primes and their characters}

Write $C=C_{g,\varsigma}$ and $\mathcal J=(\Z/g\Z)^\times$. At a prime
$q\equiv1\bmod g$ every character of exact order $g$ has sign
$(-1)^{(q-1)/g}$. Thus the eligible primes $\mathcal Q$ in $(Q,2Q]$
lie in the single class $1\bmod 2g$ for sign $+1$ and $1+g\bmod 2g$
for sign $-1$. The latter sign requires $g$ even. In both cases the
class is reduced and the prime number theorem gives
\begin{equation}\label{admissibleprimes}
 |\mathcal Q|\sim\frac{Q}{\ph(2g)\log Q}.
\end{equation}
Every $q\in\mathcal Q$ splits completely in $K=\mathbb Q(\zeta_g)$.
Let $\mathbb P_Q$ be the uniform law on the degree-one prime ideals
$\mathfrak q$ above these primes. Each $q$ occurs $\ph(g)$ times, so
its induced law is uniform. With $\chi=\chi_{\mathfrak q}$ as in
Section~\ref{sec:many} we have
\[
 \mathcal C_g(q)=\{\chi^j:j\in\mathcal J\},\qquad
 B_q(x)=\max_{j\in\mathcal J}\cR_{\chi^j}(x).
\]
We use positive representatives for powers. Changing the ideal above
$q$ merely permutes the powers. Conjugate characters give the same
ratio, so in the maximum we may keep just one representative of each
pair $\{j,-j\}$. Denote this set of representatives by $\mathcal J_0$,
taking $1\in\mathcal J_0$.

For $y\ge 2g$, Lemma~\ref{prescribe} identifies the elements of
$\Gal(E_y/K)$ of the required sign with
\[
 \Sigma_\varsigma\times\prod_{\substack{p\le y\\p\nmid 2g}}\mu_g .
\]
Under uniform measure on this set the multiplier at each $p\le y$ is
precisely $U_p$ in \eqref{randomlevel}. In particular all powers at a
prime are formed from the same multiplier. We call the primes
$p\nmid 2g$ free. When $y$ grows with $Q$ we will compare this uniform
measure with the law of Frobenius under $\mathbb P_Q$.

\subsection{The support of the limiting law}

For $j\in\mathcal J_0$ write
\[
 a_j=-B_1+\sum_p\frac{\re U_p^j}{p},\qquad
 b_j=\sum_p\log d_p(U_p^j),\qquad
 \mathbf V=(a_j,b_j)_{j\in\mathcal J_0}.
\]
The free summands in the first series are independent and centred with
summable variances. The second series converges absolutely, since for
$|z|=1$ we have
\[
 \log d_p(z)=\sum_{\ell\ge2}\frac{\re(z^\ell)-1}{\ell p^\ell},
 \qquad 0\le-\log d_p(z)\ll p^{-2} .
\]
Thus $\mathbf V$ exists almost surely. Denote its truncation at $p\le y$
by $\mathbf V_y(U)$, keeping $-B_1$ in each first coordinate, and use
$\mathbf V_y(v)$ for the same expression with $U_p$ replaced by $v_p$.
On $\R^d$, $d=2|\mathcal J_0|$, put
\[
 \cL((a_j,b_j)_j)=
 \max_j\big\{\gamma+b_j+a_j-\log(1+\ee^{a_j})\big\}.
\]
This map is $2$-Lipschitz in the sup norm and $\cL(\mathbf V)=\log Y_*$.
For each $j$, $\sigma_0^j$ belongs to $\Sigma_\varsigma$ since either
$\varsigma=1$ or $j$ is odd. Hence $\ee^{\gamma+b_j}\le C$, and
$0<Y_*<C$ almost surely.

Fix $0<V<C$. Choose a maximizing $\sigma_0$ in the definition of $C$
and prescribe $U_p=1$ at all free $p\le y$. For the resulting truncated
coordinates $a_j^{(y)},b_j^{(y)}$ we have
\[
 a_j^{(y)}=\log\log y+O_g(1),\qquad
 \max_j\ee^{\gamma+b_j^{(y)}}=C,
\]
where equality is attained at $j=1$. Consequently the continuous
function
\[
 t\longmapsto
 \max_j\ee^{\gamma+b_j^{(y)}}
 \frac{\ee^{a_j^{(y)}-t}}{1+\ee^{a_j^{(y)}-t}}
\]
decreases strictly from a value tending to $C$ at $t=0$ to zero at
infinity. For all sufficiently large $y$, choose $t\ge0$ giving value
$V$. Take $z\ge y$ with
$\sum_{y<p\le z}p^{-1}=(g-1)t+O(1/y)$, possible by divergence and the
bound on a single increment. Impose the further condition $U_p\ne1$
for $y<p\le z$. This finite event still has positive probability.
On that block each $\re U_p^j$ now has mean $-1/(g-1)$, while the
remaining free primes have their original law. Thus, conditionally,
$a_j-a_j^{(y)}$ has mean $-t+O(1/y)$ and variance $O(1/y)$, and
$|b_j-b_j^{(y)}|\ll1/y$ deterministically. Chebyshev's inequality and
a union bound over $j$ put $\cL(\mathbf V)$ in any given neighbourhood
of $\log V$ with positive probability for large enough $y$. Taking
closures proves that the support of $Y_*$ is $[0,C]$.

\subsection{Fourier estimates and smooth densities}

We give an estimate that will also control a possible exceptional
character in the finite model. For $\xi=(t_j,v_j)_{j\in\mathcal J_0}$
let $D_p(k)$ be the change in the phase $\xi\cdot\mathbf V$ when a
free coordinate $U_p$ changes from $1$ to $\zeta_g^k$. Write
$c_m=\cos(2\pi m/g)-1$. The series for $\log d_p$ gives
\begin{align*}
 D_p(k)&=\sum_{\ell=1}^{g+1}\frac{\alpha_{\ell,k}}{p^\ell}
          +O_g(\norm{\xi}_\infty p^{-g-2}),\\
 \alpha_{1,k}&=\sum_j t_j c_{jk},\qquad
 \alpha_{\ell,k}=\frac1\ell\sum_j v_j c_{jk\ell}
                     \quad(2\le\ell\le g+1).
\end{align*}
Set $M=\max_{\ell,k}|\alpha_{\ell,k}|^{1/\ell}$ with $0\le k<g$.
The functions $k\mapsto\cos(2\pi jk/g)$ for $j\in\mathcal J_0$ are
mutually orthogonal on $\Z/g\Z$ and orthogonal to constants. Taking
inner products at $\ell=1$ and $\ell=g+1$ therefore gives
\begin{equation}\label{freqsize}
 \norm{\xi}_\infty\ll_g\max(M,M^{g+1}),\qquad
 M\ll_g 1+\norm{\xi}_\infty .
\end{equation}

Fix a sufficiently large $K_0$ depending only on $g$. For large $M$
and $p\ge K_0M$ all $|D_p(k)|$ are at most $1/4$. Moreover there is an
interval in $[K_0M,2K_0M]$ of length $\gg_g M$ on which
$|D_p(k)|\gg_g1$ for some fixed $k$. Indeed, choose $k$ so that a
coefficient of
$\sum_{\ell=1}^{g+1}(\alpha_{\ell,k}/M^\ell)s^{-\ell}$ has modulus
one. All coefficients have modulus at most one. By compactness the
supremum of its absolute value on $[K_0,2K_0]$ is bounded away from
zero, since no such polynomial in $1/s$ vanishes identically. The
derivatives are uniformly bounded there, and the remainder for $p=Ms$
is $O_g(M^{-1})$ by \eqref{freqsize}. This proves the interval claim.

For every prime in this interval and any character $\theta_p$ of
$\mu_g$ we have
\[
 \left|\frac1g\sum_{k=0}^{g-1}
     \theta_p(\zeta_g^k)\ee^{iD_p(k)}\right|\le1-c_g
\]
with $c_g>0$. For the trivial character two of the phases are separated
by a fixed amount. For a nontrivial character we can subtract $1$ from
each exponential, giving a bound of $1/4$ whenever all
$|D_p(k)|\le1/4$. The prime number theorem supplies $\gg_g M/\log M$
primes in the interval. Multiplication over the independent coordinates
therefore bounds the modulus of the characteristic function by
\begin{equation}\label{jointdecay}
 \exp(-c_g M/\log M).
\end{equation}
This holds conditionally on $\sigma_0$ for the infinite vector without
a twist, and for $\mathbf V_y(U)$ with any product of character twists
on its free coordinates provided $2K_0M\le y$.

Write $m=|\mathcal J_0|$, so $d=2m$, and group the coordinates of
$\mathbf V$ as $(a,b)\in\R^m\times\R^m$. By \eqref{freqsize} and
\eqref{jointdecay} its conditional characteristic function decays
faster than every negative power of $\norm{\xi}_\infty$. Fourier
inversion yields a smooth joint density $f(a,b)$ with all derivatives
bounded, uniformly in $\sigma_0$. For each multi-index $\alpha$ we claim
\begin{equation}\label{densitytails}
 |\partial^\alpha f(a,b)|\ll_{g,\alpha}
     \exp(-c_{g,\alpha}\norm{a}_\infty^2),\qquad c_{g,\alpha}>0 .
\end{equation}
All these functions vanish outside a fixed bounded range of $b$ by
absolute convergence.

Indeed the free summands in each $a_j$ are centred and bounded by
$1/p$ in modulus. The bounded-variable exponential moment inequality
bounds the moment generating function of their sum at $s\in\R$ by
$\exp(O(s^2\sum_p p^{-2}))$, first for finite sums and then by Fatou's
lemma. Allowing for the bounded shifts and taking a union over $j$
gives
\[
 \mathbb P(\norm a_\infty>u\mid\sigma_0)\ll_g\exp(-c_g u^2)
 \qquad(u\ge0).
\]
If $f(a,b)=r>0$, boundedness of $f$ and its gradient gives a ball
of radius $c_g r\le1$ about $(a,b)$ on which $f\ge r/2$. Its mass
is $\gg_g r^{d+1}$. The tail estimate proves \eqref{densitytails}
for $\alpha=0$. To pass from $h=\partial^\alpha f$ to $\partial_i h$,
Taylor's formula at $v=(a,b)$ gives, for $0<s\le1$,
\[
 |\partial_i h(v)|\le 2s^{-1}\!\sup_{\norm{v'-v}_\infty\le1}|h(v')|
                   +s\norm{\partial_i^2 h}_\infty .
\]
The supremum is $O_{g,\alpha}(\exp(-c'\norm a_\infty^2))$ for some
$c'>0$ by the induction hypothesis. Choosing
$s=\exp(-c'\norm a_\infty^2/2)$ proves the induction step.

Averaging over $\sigma_0$ preserves \eqref{densitytails}. Continue to
write $f$ for the resulting density. Set
$\psi(t)=\gamma+t-\log(1+\ee^t)$ and apply $\psi$ coordinatewise.
The vector $(\log Y_j)_j=b+\psi(a)$ has density
\[
 h(w)=\int_{\R^m} f(a,w-\psi(a))\,\dd a .
\]
All $w$-derivatives pass under the integral by \eqref{densitytails}.
Whenever the differentiated integrand is nonzero,
$\norm w_\infty\le \norm a_\infty+O_g(1)$. Retaining half of the
Gaussian decay for integration shows that every derivative of $h$,
including $h$ itself, has a Gaussian bound in $\norm w_\infty$.

Let $\mathbf 1$ denote the vector of ones. The distribution function
of $\log Y_*$ is
\[
 F(t)=\int_{(-\infty,0]^m} h(t\mathbf 1+v)\,\dd v .
\]
On compact $t$-intervals the differentiated integrands have integrable
majorants by the preceding bounds. For $t<0$ the integration region
after translation lies in $\{\norm w_\infty\ge |t|\}$, so $F$ and
all its derivatives decay at least as fast as a Gaussian at $-\infty$.
Since $F(t)=1$ for $t\ge\log C$, the density $F'$ is a Schwartz
function. In particular
\begin{equation}\label{logconcentration}
 \sup_{w\in\R}\mathbb P\big(|\log Y_*-w|\le h\big)\ll_g h
 \qquad(h>0).
\end{equation}
The density of $Y_*$ is $F'(\log v)/v$ for $v>0$. Each derivative
there is a linear combination of derivatives of $F$ at $\log v$
times negative powers of $v$, and thus tends to zero as $v\downarrow0$.
Extension by zero to $v\le0$ gives a density in $C_c^\infty(\R)$.

\subsection{Truncation at moderate lengths}

Put $X=\log x$, $Z=\log_2 Q$ and
\[
 H=\min\{\sqrt X,Z/\log Z\},\qquad
 y=\ee^H,\qquad \delta=\ee^{-\eta H},\qquad T_0=\ee^{2\eta H}.
\]
Here $0<\eta<1/8$ is a sufficiently small constant depending only
on $g$, chosen below. We have $H\to\infty$. In this subsection and
the next assume $X\le Z^2$. Then $2g\le y\le x$ and
$y\le(\log Q)^{1/2}$ for all sufficiently large $H$. In the random
model the variance bound for the tails of $a_j$ and absolute
convergence for $b_j$ give
\begin{equation}\label{randomtruncate}
 \mathbb P\big(|\log Y_*-\cL(\mathbf V_y(U))|>2\delta\big)
 \ll_g \delta^{-2}/y .
\end{equation}

For the arithmetic model let $a_j^{(y)},b_j^{(y)}$ be the coordinates
of $\mathbf V_y(\chi)$ and put $F_{y,j}=\prod_{p\le y}(1-\chi^j(p)/p)^{-1}$.
We need the constant term in the logarithm of the product accurately.
The identity $\gamma-B_1=\sum_p\sum_{\ell\ge2}1/(\ell p^\ell)$ gives
\begin{equation}\label{finitecalibration}
 \log|F_{y,j}|=\gamma+b_j^{(y)}+a_j^{(y)}+O(1/y).
\end{equation}
In particular this step entails only the tail of an absolutely
convergent series. Also $|F_{y,j}|\gg1/\log y$ by Mertens' formula.
Rankin's bound with exponent $1/\log y$ gives
\[
 |H_{\chi^j}(x,y)-F_{y,j}|
 \le \ee^{-X/\log y}\prod_{p\le y}(1-p^{-1+1/\log y})^{-1}
 \ll (\log y)\ee^{-X/\log y},
\]
since $\sum_{p\le y}(p^{1/\log y}-1)/p\ll
(\log y)^{-1}\sum_{p\le y}(\log p)/p\ll1$. For the denominator we
apply the prime number theorem at $x$, obtaining
\[
 \log(X\ee^{-D_{\chi^j}(x)})
 =a_j^{(y)}+\re\sum_{y<p\le x}\frac{\chi^j(p)}p
       +O(\exp(-c\sqrt X)).
\]
Since $X/H\ge H$ and $\sqrt X\ge H$, the Rankin error is
$O(H\ee^{-H})=o(\delta/H)$ and the prime number theorem error is
$o(\delta)$ on taking $\eta<c/2$.

Apply \eqref{conditionalmoments} of Lemma~\ref{fibremoment} with
$\epsilon=1/2$ and average over the conditioning. Chebyshev's inequality
with thresholds $\delta/\log y$ for the harmonic sum and $\delta$ for
the prime sum gives, simultaneously for all $j$, an exceptional
probability
\[
 \ll_g \delta^{-2}(\log y)^4/y+
 \delta^{-2}(\log y)^2(1+X)^2
       \big(\exp(-c_g\sqrt{\log Q})+Q^{-1/3}\big)
 \ll_g \delta^2 .
\]
Indeed $\delta^{-4}H^4/y=H^4\exp(-(1-4\eta)H)=o(1)$, and the
second term is smaller since $X\le Z^2$.
Off this set the relative error in replacing $H_{\chi^j}(x)$ by
$F_{y,j}$ is $O(\delta)$. Using \eqref{finitecalibration} and the fact
that $s\mapsto\log(1+\ee^s)$ is $1$-Lipschitz gives
\begin{equation}\label{arithtruncate}
 \min_j|H_{\chi^j}(x)|\gg 1/\log y,\qquad
 |\log B_q(x)-\cL(\mathbf V_y(\chi))|\ll_g\delta .
\end{equation}
In particular any zero numerator is included in the exceptional set.

\subsection{Comparing the finite laws}

Apply \eqref{TZform} to $E_y/K$. With respect to the uniform model on
the allowed Frobenius elements the weights are proportional to
\[
 1-b_Q\theta,\qquad
 b_Q=\frac{\displaystyle\int_Q^{2Q}t^{\beta_1-1}\frac{\dd t}{\log t}}
           {\displaystyle\int_Q^{2Q}\frac{\dd t}{\log t}}\in[0,1],
\]
where we put $b_Q=0$ if there is no exceptional term. The total
variation error after normalization is
$O_g(\exp(-c_g\sqrt{\log Q})+Q^{-1/3})$. Indeed the relative errors
sum against nonnegative main terms, and removing the $O_g(\sqrt Q)$
prime ideals of higher degree costs $O_g(Q^{-1/3})$ by
\eqref{admissibleprimes}.

Suppose there is an exceptional character $\theta$. By the product
decomposition of the Galois group we may write
$\theta=\theta_0(\sigma_0)\prod_{p\le y,\,p\nmid 2g}\theta_p(U_p)$.
Let $\cP$ consist of the free primes on which the factor is nontrivial.
If $\sum_{p\in\cP}\log p\le c_0 Z$ for a sufficiently small positive
$c_0=c_0(g)$, the character factors through
$E_g(p^{1/g}:p\in\cP)/K$. Its primitive Hecke $L$-function is unchanged.
The conductor argument of Section~\ref{sec:many} bounds
$\log\mathfrak A$ for this subextension by
$O_g(1+\sum_{p\in\cP}\log p)$. The zero bound of
\cite[Theorem~3.3]{TZ} in this smaller extension gives
$(1-\beta_1)\log Q\gg_g\sqrt{\log Q}$, on decreasing $c_0$ if necessary.
Here the same zero occurs in the smaller Dedekind zeta function,
and a zero outside its exceptional region already satisfies the
required bound. Hence $b_Q\le Q^{\beta_1-1}$ is negligible.

It remains to consider $\sum_{p\in\cP}\log p>c_0 Z$. In this case
$\theta$ has mean zero even conditionally on $\sigma_0$, so
$1-b_Q\theta$ is already normalized. We claim that for some $c_1>0$
depending only on $g$ and independent of $\eta$,
\begin{equation}\label{twistedbox}
 \sup_{\norm{\xi}_\infty\le T_0}
 \left|\mathbb E\left[\theta\ee^{i\xi\cdot\mathbf V_y(U)}\right]\right|
 \ll_g \exp(-c_1 Z/\log Z).
\end{equation}
Choose $L=\epsilon_0 Z$ with $0<\epsilon_0<1$ small enough that
$\sum_{p<L}\log p\le c_0 Z/2$ by Chebyshev's estimate. For a fixed
small $\lambda>0$ consider first $M\ge\lambda Z$. Since
$M\ll_g 1+T_0$ by \eqref{freqsize}, we have $2K_0 M\le y$.
The decay in \eqref{jointdecay} gives \eqref{twistedbox} because
$M/\log M\gg_\lambda Z/\log Z$.

For $M<\lambda Z$ and $p\ge L$, the expansion of $D_p(k)$ and
\eqref{freqsize} give
\[
 |D_p(k)|\ll_g M/p\qquad(M/p\le1/2).
\]
The term of degree $\ell$ is at most $(M/p)^\ell$ in modulus. By
\eqref{freqsize} the remainder is $O_g(M/p^2)$ in this range.
Choose $\lambda$ small enough in terms of $g$ and $\epsilon_0$ to get
$|D_p(k)|\le L/(4p)$. If $p\in\cP$ and $p\ge L$, subtracting one
from each exponential bounds the local twisted average in modulus
by $L/(4p)$. Moreover, for $p\ge L$,
\[
 \log(4p/L)=\log4+\log(p/L)\ge\frac{\log p}{\log Z}
\]
for large $Z$, since $L\le Z$. The product of these bounds is at most
\[
 \exp\left(-\frac1{\log Z}\sum_{\substack{p\in\cP\\p\ge L}}\log p\right)
 \le\exp\left(-\frac{c_0 Z}{2\log Z}\right).
\]
This proves \eqref{twistedbox} in the remaining range.

For clarity we pass from this Fourier estimate to thresholds
uniformly in their location. Take a box $\mathcal B$ of side
$O_g(1+\log\log y)$ containing the support of both finite vectors with
a margin of one in each coordinate. Take a smooth nonnegative kernel
$\rho$ of mass one supported in the unit sup norm ball of $\R^d$ and
put $\rho_\delta(u)=\delta^{-d}\rho(u/\delta)$. For $w\in\R$ set
\[
 f^\pm_w=\big(\ind_{\mathcal B}\ind_{\{\cL\ge w\mp3\delta\}}\big)
                   *\rho_\delta .
\]
On the support these functions bound $\ind_{\{\cL\ge w\}}$ from
above and below respectively and differ only where
$|\cL-w|\le5\delta$, by the Lipschitz bound. The uniform model gives
this strip mass $O_g(\delta+\delta^{-2}/y)$ by \eqref{randomtruncate}
and \eqref{logconcentration}. Fourier inversion and \eqref{twistedbox}
give, for any $N>d$,
\[
 \left|\mathbb E\big[\theta f^\pm_w(\mathbf V_y(U))\big]\right|
 \ll_{g,N} (1+\log H)^d
 \left(T_0^d\ee^{-c_1 Z/\log Z}
                 +\delta^{-d}(\delta T_0)^{d-N}\right).
\]
Indeed the Fourier transform of the truncated indicator is bounded by
the volume of $\mathcal B$, and outside the frequency box we use the
bound $O_N((1+\delta\norm{\xi}_\infty)^{-N})$ for the transformed
kernel. Choose $\eta$ with $(2d+2)\eta<c_1$ in addition to the
earlier restrictions, and fix $N>2d+2$. Since $H\le Z/\log Z$ and
$\delta T_0=\delta^{-1}$, the last display is $O_g(\delta)$.
Thus each smooth bound has exceptional contribution $O_g(\delta)$
before we remove the smoothing.

It follows that under $\mathbb P_Q$ the probability of
$\cL(\mathbf V_y(\chi))\ge w$ equals
$\mathbb P(\log Y_*\ge w)+O_g(\delta)$ uniformly in $w$, using
\eqref{randomtruncate} and \eqref{logconcentration} once more.
Shifting $w=\log V$ by $O_g(\delta)$ in \eqref{arithtruncate} now
proves \eqref{quantlaw} when $X\le Z^2$, since primes outside
$\mathcal Q$ contribute nothing for $V>0$.

\subsection{Extension to all lengths}\label{sec:alllengths}

Put
\[
 x_0=\exp(Z^2),\qquad y_0=\exp(2Z)=(\log Q)^2,\qquad
 T=\exp((\log Q)^2).
\]
Throughout $x\ge x_0$ we have $H=Z/\log Z$ and
$\delta=\exp(-\eta Z/\log Z)$. We first strengthen \eqref{pblock}
of Lemma~\ref{primetail} to
\[
 \abs{\sum_{p\in I}\frac{\chi^j(p)}p}\ll_g\delta^2(\log z)^{-10}
\]
for all $z=2^r y_0\le T$, $r\ge0$, and all subintervals
$I\subseteq(z,2z]$. This holds outside $O_g(Q^{1-\nu})$ primes
$q\in(Q,2Q]$ for some $\nu=\nu(g)>0$, simultaneously for every
character of exact order $g$ and every $j\in\mathcal J$.

In the proof in Section~\ref{sec:primefreq} use grid spacing
$\delta^2 z/(\log z)^{12}$. The rounding cost is
$O(\delta^2(\log z)^{-12}+1/z)$, which suffices since $z\ge y_0$.
The total number of tests is $O(\delta^{-4}(\log Q)^{50})=Q^{o(1)}$.
For $z\le Q^3$ the additional factor in Markov's inequality is
$\delta^{-4k}=Q^{o(1)}$ uniformly, since the moment orders there
satisfy $k\ll_g(\log Q)/Z$ and $kH\ll_g(\log Q)/\log Z$.
For $Q^3<z\le T$ the multiplicative large sieve
\cite[Ch.~19]{MV} with $k=1$ bounds the sum of squares for each
interval over the primitive characters of conductor at most $2Q$ by
\[
 \ll (Q^2+2z)\sum_{z<p\le2z}p^{-2}\ll1 .
\]
Here $\delta^{-4}(\log z)^{20}\le\delta^{-4}(\log Q)^{40}=Q^{o(1)}$,
so taking the union preserves a fixed power saving throughout.

Off this exceptional set, adding the blocks gives
$\sum_{y_0<p\le t}\chi^j(p)/p\ll_g\delta^2 Z^{-9}$ for $y_0\le t\le T$.
To continue beyond $T$, apply \cite[Theorem~1.4]{TZ} to
$\mathbb Q(\zeta_q)/\mathbb Q$ with $\mathfrak A=q$. For $t\ge T$
we have $\log t/\log q\gg\sqrt{\log t}$. Weighting the counts of
the reduced residue classes by $\chi^j$ annihilates both the ordinary
main term and any real exceptional term, since $\chi^j$ has exact
order $g\ge3$. The errors sum against nonnegative main terms of total
size $O(t/\log t)$, giving
\[
 \sum_{p\le t}\chi^j(p)\ll
 \frac{t}{\log t}\exp(-c\sqrt{\log t})\qquad(t\ge T).
\]
Partial summation bounds the reciprocal prime sum from $T$ to any
$t\ge T$ by $O(\exp(-c'\sqrt{\log T}))$ with $c'>0$, so the preceding
bound $O_g(\delta^2 Z^{-9})$ holds for all $t\ge y_0$. By the prime
number theorem the error in replacing $\sum_{x_0<p\le x}1/p$ by
$\log(X/Z^2)$ is $O(\ee^{-c Z})$. Hence uniformly for $x\ge x_0$,
\[
 \log(X\ee^{-D_{\chi^j}(x)})-
 \log(Z^2\ee^{-D_{\chi^j}(x_0)})\ll_g\delta^2 Z^{-9}.
\]

In particular we obtain the following comparison for use in
Section~\ref{sec:orderstats}. Apply this bound at $x$ and at $Q^3$
and use $\delta^2 Z^{-9}\ll_g Z^{-12}$. For the harmonic sum,
periodicity and partial summation give an error $O(q/Q^3)$. Thus
outside the same $O_g(Q^{1-\nu})$ exceptional primes we have,
simultaneously for every $x\ge Q^3$ and every $j\in\mathcal J$,
\begin{equation}\label{longcomparison}
 \begin{aligned}
 H_{\chi^j}(x)&=H_{\chi^j}(Q^3)+O(Q^{-2}),\\
 X\ee^{-D_{\chi^j}(x)}
   &=(3\log Q)\ee^{-D_{\chi^j}(Q^3)}\big(1+O_g(Z^{-12})\big).
 \end{aligned}
\end{equation}
Adding one to both positive quantities in the second comparison
preserves the relative error bound.

For $x_0\le t\le Q^3$, the largest prime factor decomposition of
\eqref{tailcompare} gives
\[
 |H_{\chi^j}(t)-H_{\chi^j}(t,y_0)|
 \ll_g\delta^2\sum_{r\ge0}(\log y_0+r\log2)^{-9}
 \ll_g\delta^2 Z^{-8}.
\]
Rankin's bound replaces the smooth sum by its full Euler product with
error $O(Z\ee^{-Z/2})$ throughout this range. Together with the first
line of \eqref{longcomparison} this gives, for every $x\ge x_0$,
\[
 |H_{\chi^j}(x)-H_{\chi^j}(x_0)|\ll_g\delta^2 Z^{-8}.
\]
At $x_0$ the lower bound in \eqref{arithtruncate}, with $y=\ee^H$,
gives $\min_j|H_{\chi^j}(x_0)|\gg 1/H$ outside a further set of
probability $O_g(\delta^2)$. The exceptional primes from the block
estimates also have probability $O_g(\delta^2)$ by
\eqref{admissibleprimes}. For every remaining prime the estimates
for the numerator and denominator give
\[
 |\log B_q(x)-\log B_q(x_0)|
 \ll_g H\delta^2 Z^{-8}+\delta^2 Z^{-9}\ll_g\delta .
\]
Applying the result at $x_0$ to the two shifted logarithmic thresholds
and using \eqref{logconcentration} proves \eqref{quantlaw} in the full
range with $c_g=\eta$.

The error in \eqref{quantlaw} is additive and does not yield a relative
estimate for arbitrarily rare upper tails. For every fixed $0<V<C$,
the support result gives $0<\mathbb P(Y_*\ge V)<1$. Combining
\eqref{quantlaw} with \eqref{admissibleprimes} proves
\eqref{positivecount} and completes the proof of
Theorem~\ref{plateaucount}.

\clearpage
\phantomsection
\end{document}